\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[hmargin=23mm,vmargin=22.5mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathptmx,microtype}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={Shaving Solitaire II: Maximum Excess and Threshold Asymptotics},
 pdfauthor={Muhamad Wakid},pdfsubject={Integer partitions and finite dynamical systems},
 pdfkeywords={Bulgarian solitaire, integer partitions, finite dynamical systems, recurrent partitions, maximum excess, stabilization threshold}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Bcal}{\mathcal{B}}
\newcommand{\Em}{E_{\max}}

\newcommand{\ind}{\mathbf{1}}
\setlist[enumerate]{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[2]
\hypersetup{bookmarksdepth=2,linktoc=all}
\newcommand{\OutlineGroup}[2]{%
  \par\addvspace{12pt}%
  {\large\bfseries #1\par}\nobreak
  \vspace{2pt}{\small #2\par}\nobreak\vspace{4pt}%
}
\makeatletter
\newcommand{\PaperOutline}{%
  \clearpage
  \pdfbookmark[1]{Outline}{outline}
  \begingroup
    \renewcommand{\contentsname}{Outline}%
    \c@tocdepth=1\relax
    \setlength{\parindent}{0pt}
    \renewcommand{\l@section}{\vspace{2.5pt}\@dottedtocline{1}{0em}{2em}}%
    \tableofcontents
  \endgroup
  \clearpage
}
\makeatother

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt minus 2pt}

\begin{center}
 {\LARGE Shaving Solitaire II\\[3pt] Maximum Excess and Threshold Asymptotics\par}
 \vspace{12pt}
 {\large Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}\par}
 \vspace{6pt}
 {\normalsize December 2026\par}
\end{center}

\begin{abstract}
In $d$-shaving solitaire, every pile within $d$ cards of the largest
contributes one card to a new pile. We determine the greatest number
of cards outside the first row and column of a recurrent partition
for every even cutoff $d\ge2$. It is $d^2/2$, attained on a two-cycle.
For arbitrary $d$ we give a finite determinant formula. The least
deck size $n_1(d)$ from which the short returns stabilize is
$d^2/2+2d+3$ for all sufficiently large even $d$. After subtracting
the triangular number $T_{d+1}$ and dividing by $d$, the threshold
has an isolated limit point at $1/2$. All its other limit points
lie in $[1/10,1/2-10^{-16}]$. We reduce a proposed classification
of the odd cutoffs to three inequalities for eligible cycles of
period $P$ with at least one of $d,P$ odd. We prove all three
through depth two and two through depth three. At depth three the
remaining case has mean strictly below $1/4$. Parts of the proofs
use finite integer calculations.
\end{abstract}

\noindent\textbf{Keywords}\quad Bulgarian solitaire, integer partitions, finite dynamical systems, recurrent partitions.\\
\textbf{2020MSC}\quad 05A17, 37E15.

\section{Introduction}\label{intro}
In Bulgarian solitaire each pile contributes one card to a new pile.
The move turns a column of the Ferrers diagram into a row.
For the classical cycles see Brandt~\cite{Brandt} and the survey
of Drensky~\cite{Drensky}. Hopkins and Jones~\cite{HJ} study
related maps on partitions and compositions. In shaving solitaire
a pile can retain its top card even when a larger pile loses one.
This change makes it possible to study cycles at a fixed cutoff
while the number of cards varies.

Let $\lambda$ be a partition of $n$ into $\ell$ positive parts,
with largest part $L$. Fix an integer $d\ge1$. One move $\tau_d$
removes one card from each pile of size at least $\max(1,L-d)$,
deletes empty piles and collects the removed cards into one new
pile. A partition is \emph{recurrent} if it lies on a cycle.
The excess is the size of the diagram left after deleting its
first row and first column. Write
\begin{equation}\label{intro:E}
 E(\lambda)=n-L-\ell+1,\qquad
 \Em(d)=\max_{\substack{n\ge1,\ \lambda\vdash n\\
                         \lambda\ {\rm recurrent}}} E(\lambda),
 \qquad T_j=\frac{j(j+1)}2 .
\end{equation}
For $d=4$ the two states in Figure~\ref{intro:fig} both have
excess eight. The difficulty in proving optimality is that the
excess can vary along other cycles. A bound on its average need
not bound the largest value seen during a period.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.6mm,y=-4.6mm,>=Stealth,line width=.45pt]
\foreach \off/\rows in {0/{5,5,3,3,1,1},11/{6,4,4,2,2}}{
 \begin{scope}[shift={(\off,0)}]
 \foreach \len [count=\k from 0] in \rows{
  \foreach \i in {1,...,\len}{
   \pgfmathtruncatemacro{\inside}{min(1,\k)*min(1,\i-1)}
   \ifnum\inside=1 \fill[black!24] (\i-1,\k) rectangle (\i,\k+1);\fi
   \draw (\i-1,\k) rectangle (\i,\k+1);
  }
 }
 \end{scope}
}
\draw[->] (5.8,1.65) -- node[above,font=\small] {$m=6$} (10.2,1.65);
\draw[->] (10.2,3.35) -- node[below,font=\small] {$m=5$} (5.8,3.35);
\end{tikzpicture}
\caption{A cycle on 18 cards at cutoff four. Each gray cell contributes
one to the excess. The labels give the sizes of the new piles.}\label{intro:fig}
\end{figure}

\subsection{The stabilization threshold}
Call an input \emph{short} if $L\le d+1$ and \emph{tall}
otherwise. A short move selects every pile. The core of a partition
is obtained by deleting all its singletons. For a core $C$ of
mass $|C|\le n$ let $C[n]$ denote its completion by singletons to
mass $n$. Let $\Bcal_d$ consist of the cores with parts in
$\{2,\ldots,d+1\}$ and at most $d+2$ parts, including the empty core.
For $C\in\Bcal_d$ and $|C|\le n$ define $F_{d,n}(C)$ to be the core
at the next short input starting at $C[n]$. Every cycle visits a
short input and all its short cores belong to $\Bcal_d$~\cite[\S5]{I}.

For clarity we recall the limiting map $F_d$ of Paper~I~\cite{I}.
Subtract one from each part of $C$ and discard parts below two,
calling the result $\kappa$. If it is empty, set $F_d(C)=(d+1)$.
Otherwise adjoin to $\kappa$ a part of size $d+\kappa_1$ and
iterate the move, deleting singletons after each step, until the
first short core. This is $F_d(C)$. Singletons play no role during
a tall move. As shown in \cite[\S5]{I}, $F_{d,n}$ and $F_d$
eventually have the same periodic orbits. We write $n_1(d)$ for
the least positive $t$ for which this holds for every $n\ge t$.
Equality here is equality of the cyclic sequences of cores,
including their order.

The two extremal questions are linked by \cite[Theorem~5.14]{I}.
With the normalizations
\begin{equation}\label{intro:link}
 \Delta_d=\frac{n_1(d)-T_{d+1}}d,\qquad
 R_d=\frac{\Em(d)-T_{d-1}}d
\end{equation}
we have $\Delta_d-R_d=O(d^{-1/2})$. Thus the two sequences have the same limit points on each parity.

\subsection{Results and organization}
We address Questions 3 and 1 of \cite[\S7]{I}, in that order.
Theorem~\ref{even:th:main} gives $\Em(d)=d^2/2$ for every even
$d\ge2$, with no period restriction. We count the interior rows shared
by two intervals of moves separated by $d$ steps. A finite calculation
treats the possible ends of an interval. For arbitrary~$d$,
Proposition~\ref{even:prop:det} expresses $\Em(d)$ by a determinant
of the one-step map, though its size limits practical use.

The same intervals give a mean displacement $\mu$ on each cycle.
For a cycle of positive mean with peak excess at least $T_{d-1}$, Theorem~\ref{gap:th:uniform} gives the deck size
$T_{d+1}+d\mu+O(1)$. The sharp half bound and its equality case
give, for all sufficiently large even $d$,
\[
 n_1(d)=d^2/2+2d+3,\qquad \Delta_d=1/2+2/d
\]
by Corollary~\ref{even:cor:main}. For odd $d$ we compare nearly alternating
intervals with their translates to obtain a uniform gap below $1/2$.
An explicit family of cycles gives the lower bound in
\begin{equation}\label{intro:odd}
 \frac1{10}\le\liminf_{\substack{d\to\infty\\d\ {\rm odd}}}\Delta_d
 \le\limsup_{\substack{d\to\infty\\d\ {\rm odd}}}\Delta_d
 \le\frac12-10^{-16}.
\end{equation}
The odd limsup is at least $2/5$. Neither sequence in \eqref{intro:link}
converges or has a subsequence tending to zero.

The odd limit points remain to be classified. Theorem~\ref{gap:th:progression}
and Corollary~\ref{gap:cor:test} reduce the proposed formula on odd progressions
to a bound depending only on $\gcd(d,P,15)$ for eligible cycles of
period $P$ with $d$ or $P$ odd. For the signed crossing counts $p_i$, the
\emph{depth} is $\max_i\max(0,-p_i)$. Through depth two we prove
all three bounds, including $1/10$ when $\gcd(d,P,30)=1$. At depth
three we prove the $2/5$ and $1/3$ bounds and a strict $1/4$ bound
in the remaining case.

Periods count individual moves unless stated otherwise.
Theorem~\ref{even:th:main} and the main bounds in
Sections~\ref{two:base}--\ref{remaining} use computer-assisted proofs.
The even threshold, the parity gap and Corollary~\ref{gap:cor:test}
have analytic proofs. The proof of Proposition~\ref{gap:pr:sharp} includes a $273$-case check.
The verification programs and data are supplied separately.
The SHA-256 digest of the archive's {\fontfamily{pcr}\selectfont SHA256SUMS} file is\par
\noindent\makebox[\linewidth][c]{{\small\fontfamily{pcr}\selectfont 877dd257adbc51d852b37cf7bb6a0d114a5bb40b403057d20a72dcc1a414e159}.}\par

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Topic & Result & Pages\\
\midrule
Maximum excess at even cutoffs & Theorem~\ref{even:th:main} & \pageref{even:th:main}\\
Formula for arbitrary cutoffs & Proposition~\ref{even:prop:det} & \pageref{even:prop:det}\\
Even stabilization threshold & Corollary~\ref{even:cor:main} & \pageref{even:cor:main}\\
Odd lower bound and linear gap & Theorems~\ref{gap:thm:oddbound}, \ref{gap:th:linear} & \pageref{gap:thm:oddbound}, \pageref{gap:th:linear}\\
Limit points and finite-cycle criterion & Corollaries~\ref{gap:cor:limits}, \ref{gap:cor:test} & \pageref{gap:cor:limits}, \pageref{gap:cor:test}\\
Bounds through depth two & Theorems~\ref{two:th:twosignal}, \ref{two:main} & \pageref{two:th:twosignal}, \pageref{two:main}\\
Bounds at depth three & Theorems~\ref{thm:twofifths}, \ref{thm:depththreebound}, \ref{main} & \pageref{thm:twofifths}, \pageref{thm:depththreebound}, \pageref{main}\\
Remaining cases at arbitrary depth & Corollary~\ref{end:reduction} & \pageref{end:reduction}\\
\bottomrule
\end{tabular}
\end{center}

\PaperOutline

\addtocontents{toc}{\protect\OutlineGroup{Question 3. Maximum excess}%
  {Translated intervals bound the excess at every even cutoff. A determinant gives a formula for all cutoffs.}}
\section{The maximum excess at even cutoffs}\label{even:sec:prelim}
\begin{theorem}[Maximum excess, computer-assisted]\label{even:th:main}
For every even $d\ge2$, the maximum over every deck size and
every recurrent partition is
\begin{equation}\label{even:eq:main}
                         E_{\max}(d)=d^2/2.
\end{equation}
There is no restriction on the least period $P$ in individual moves.
\end{theorem}

For $d=2k$ take two copies of each of $1,3,\ldots,2k+1$.
One move leaves a pile of size $2k+2$ and two copies of each
of $2,4,\ldots,2k$. The next move returns to the starting state.
The second of these two states has excess $2k^2$.
It remains to prove the upper bound.

At each short input we look back exactly $d$ moves, allowing
repetitions when $P<d$. Inside this interval we permute the moves in
each complete round. This lets us count the overlaps of interior
rows that the round requires in the translated interval. The
unmatched part on the left is a suffix of a single round.

The resulting inequalities bound the excess plus an overlap count.
A first finite calculation reduces a possible violation to a cycle
on which the least short height is three. A second calculation shows
that a round ending at height three must start there. This forces
every short height to be three, an impossibility. The calculations
apply uniformly for $d\ge20$, with the first one valid from $12$.
A separate check finishes the smaller cutoffs.
Subsection~\ref{even:sec:det} gives a finite formula at arbitrary cutoffs
using only one-step transitions.

The integer calculations use \textit{suffix.py},
\textit{certificate.py} and \textit{small.cpp}. An independent
enumeration of whole runs checks $14,148$ entries from $2,448$
tables. We specify the recursions and the finite ranges below.

\Needspace{8\baselineskip}
\subsection{Moves, heights and interior rows}
Fix a cutoff $d\ge2$ and a cycle on $n$ cards. At input $i$ let
$L_i$ be the largest pile, $\ell_i$ the number of piles and $c_i$
the number of piles of size at least two. Shave one card from
each pile of size at least $L_i-d$, remove empty piles, and form
a new pile of the $m_i$ cards removed. Indices extend periodically
in both directions. Write $x_+=\max(x,0)$ and put
\[
 E_i=n-L_i-\ell_i+1,\qquad
 z_i=L_i+\ell_i-2d-2,\qquad C=n-d^2/2-2d-1.
\]
Then $E_i-d^2/2=C-z_i$. Thus a peak $E_*=\max_i E_i$ occurs
where $z_i$ is minimal, say $Z=\min_i z_i$.
An input is \emph{short} for $L_i\le d+1$ and \emph{tall}
otherwise. It is \emph{marked} if the preceding input was short.
Define the level, the size of the inserted interior row, and its
signed displacement by
\[
 r_i=(L_i-d-1)_+,\qquad w_i=(\min(L_i-1,m_i)-1)_+,
 \qquad q_i=w_i-d+1.
\]

\Needspace{6\baselineskip}
\begin{lemma}[Moves and returns]\label{even:lem:moves}
A tall move increases length by one, loses
$\delta_i=(m_i-d-r_i)_+$ units of excess and sends the level
to $r_i-1+\delta_i$. It has $q_i=\min(r_i,m_i-d)$.
Every cycle meets a short input. At a short input $q_i\le0$,
$\ell_{i+1}=c_i+1$, and $c_i\le d+2$.
\end{lemma}
\begin{proof}
At any input $L_{i+1}=\max(L_i-1,m_i)$. A tall move preserves
all the old piles, so the formulas follow by substitution.
The length cannot grow indefinitely. A short move selects all
piles, leaving exactly $c_i$ old ones. To check the bound on $c_i$,
a short predecessor creates a pile equal to its length, hence
has length at most $d+1$. A tall predecessor must have largest
pile $d+2$, so it selects every nonsingleton, at most $d+1$
of them since its successor is short. In either case the new
pile adds at most one further nonsingleton.
\end{proof}

A \emph{round} goes from a short input up to but excluding the
next short input. Write $y_i=\ell_i-d-1$ at short inputs.
A \emph{launch} is a short input with $y_i>0$. Other short inputs are called \emph{nonlaunches}.
A launch has $L_i=d+1$, since its predecessor has length
at least $d+1$ and either inserts a pile of at least this size or
retains one. At a launch $a$ write $y=y_a$, $\gamma=d-c_a\ge-2$.
Then $q_a=0$, $z_a=y$ and $z_{a+1}=y-\gamma$. It starts a run of
tall inputs with initial level $y$. If their total loss is $R$,
the level recursion and length changes give
\begin{equation}\label{even:eq:roundlength}
 T=y+R,\qquad \ell_{a+j}=d+j-\gamma\quad(1\le j\le T+1),
 \qquad Y:=y_{a+T+1}=T-\gamma .
\end{equation}
In particular $Y$ can be nonpositive. The first short input after
the tall run has largest pile $d+1$. A short input which does not
launch is followed immediately by another short input.

\Needspace{6\baselineskip}
\begin{lemma}[Age formula]\label{even:lem:age}
Delete a largest pile and one card from every other pile, discarding
zeros, to obtain the interior rows. Their sum is $E_i$.
At a short or marked input $t$, these rows are precisely the
positive terms of
\[
                       d-j+q_{t-j}\qquad (j\ge1).
\]
\end{lemma}
\begin{proof}
The update decrements each interior row of size at least
$\max(1,r_i)$, discards zeros and inserts $w_i$ if positive.
Indeed the old leader after shaving and the newborn have sizes
$L_i-1$ and $m_i$. One can be taken as the new leader and the
other gives the inserted row. At a short or marked input $t$
one has $r_{t-j}\le j$ for all $j\ge1$, since the level drops
by at most one per step and a marked input has a short predecessor.
For any integer $v\ge1$ trace the count of rows of size at least
$v$ backwards. At step $t-j$ a row meeting the current requirement
$v+j-1$ would have been decremented, so an old row must have
had size at least $v+j$ before that move. The insertion contributes
exactly when $w_{t-j}\ge v+j-1$. Eventually the requirement
exceeds $n$, so the count is precisely the number of the indicated
terms of size at least $v$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Counting overlaps}
Set $a_i=(-q_i)_+$ and use the counts
\begin{align}
 b_i&=\#\{j\le i:j+q_j>i\},\qquad o_i=(b_i-1)_+,\qquad
 O_t=\sum_{t-d\le i<t}o_i, \label{even:eq:overlap}\\
 \eta_i&=\#\{j<i:j+d+q_j\le i<j+d\},\qquad
 \psi_i=b_{i-d}-\eta_i . \label{even:eq:missing}
\end{align}
Call $j$ with $q_j>0$ a donor. It covers the $q_j$ positions
beginning at $j$, all in its own tall run since $q_j\le r_j$.
Thus $b$ vanishes at every short input. At a short or marked input
with $L_i\ge2$, the age formula counts $d-1-\eta_i+b_{i-d}$
interior rows, so $c_i-d=\psi_i$.

At any short or marked input $t$ put $s=t-d$. Then
\begin{equation}\label{even:eq:window}
 2(C-z_t)=2E_t-d^2=\sum_{s\le i<t}(2b_i-1-2\min(i-s,a_i)).
\end{equation}
Indeed, the baseline rows $d-j$ for $1\le j\le d$ sum to
$d(d-1)/2$. Negative displacements subtract the displayed minima.
Each positive one adds the part of its covered interval in $[s,t)$,
including the part of any older interval reaching past $s$.
No donor from before $t$ covers $t$, since $t$ is short or its
predecessor is short. Also
\begin{equation}\label{even:eq:clipped}
 \sum_{s\le i<t}\mathbf1_{\{a_i>i-s\}}=\eta_{t-1}
\end{equation}
because $a_i\le d-1$.

\Needspace{6\baselineskip}
\begin{lemma}[Counts on a tall suffix]\label{even:lem:surplus}
Consider a tall run or any nonempty suffix of it through its end.
Let $R$ be its total loss, and write
\[
 S'=\sum(b_i-\mathbf1_{\{q_i>0\}}).
\]
For a full run $S'=S:=\sum(q_i-1)_+$. Classify the indices
with $q_i>0$ into four disjoint types, using the letters as counts.
\[
 \begin{array}{ll}
 B:\ m>d+r, & U:\ d+1\le m<d+r,\\
 I:\ m=d+r,\ r\ge2, & J_0:\ m=d+1,\ r=1 .
 \end{array}
\]
Then
\begin{equation}\label{even:eq:counts}
 S'+B\le R,\quad S'+U\le R,\quad B+I\le R,\quad I\le B,
 \quad J_0\le1,\quad \sum b_i\le2R+1 .
\end{equation}
\end{lemma}
\begin{proof}
Within the suffix, assign a unit from each donor to the first
subsequent visit to each of the levels $1,\ldots,q_i-1$.
If the suffix starts at $v$, assign the $(i+q_i-v)_+$ units from
each older donor $i<v$ to the first visits after $i$ to levels
$1,\ldots,(i+q_i-v)_+$. All are within the suffix because the level
drops by at most one at a time. These assignments total $S'$.

At a recipient at level $a$ with $h>0$ assignments, at least
$d+a+1$ original piles selected at the earliest donor and all $h$
newborns of the donors still qualify. Until this visit the thresholds
are at least $a+2$. The loss is at least $h+1$. Counting every
remaining loss at least once proves the first inequality.
Add an assignment from each $U$ inside the suffix to the first
subsequent visit to level $q_i$. The earliest donor now guarantees
at least $d+a$ original piles, so the loss is at least the enlarged
number of assignments. This gives the second inequality.
An $I$ is immediately followed by a loss of at least two since
all its selected piles and its newborn qualify at the next step.
A $J_0$ ends the run. The final bound follows by adding
$S'+U$, $B+I$ and $J_0$.
\end{proof}

A short move changes excess by $\min(\ell,L-1)-c$. Thus a cycle
of varying excess enters a peak by a positive short gain. On a
constant-excess cycle every tall run has zero loss, so by
\eqref{even:eq:counts} it has at most one covered position. Covered
positions are separated by short moves. For even $d$ there are at
most $d/2$ in a window of length $d$, and \eqref{even:eq:window}
at a short input gives the desired upper bound.

To prove the upper bound, suppose that a counterexample exists
for an even $d$.
In particular $C\ge Z+1$ and $n>d^2/2$. Every state has $L\ge2$,
as a move producing all ones would require a predecessor with at
most two cards.

\Needspace{8\baselineskip}
\section{Translated windows of length \texorpdfstring{$d$}{d}}\label{even:sec:windows}
Take $d\ge12$. For a short input $t$ fix $s=t-d$ and let $u$ be
the first short input strictly after $s$. For $s\le i<t$ put
$h_i=\min(i-s,a_i)$ and $\epsilon_i=\mathbf1_{\{a_i>i-s\}}$.
At each short input $x\in[u,t]$ define two quantities associated with
the fixed left endpoint $s$.
\begin{align}
 P_1(x)&=X_x+\sum_{s\le i<x}(2b_i-1+2o_i-2h_i+\epsilon_i),
 \qquad X_x=C+O_x, \label{even:eq:p1}\\
 P_2(x)&=2O_x+\sum_{s\le i<x}(2b_i-1+2o_i-2h_i).\label{even:eq:p2}
\end{align}
Equations \eqref{even:eq:window} and \eqref{even:eq:clipped} give
\begin{equation}\label{even:eq:end}
 3X_t=P_1(t)+2z_t-\eta_{t-1},\qquad
 4O_t=P_2(t)+2z_t-2C .
\end{equation}
We first bound $X_t$ using $P_1$. The resulting restriction on
$O_t$ gives an initial bound for $P_2$. Iterating the second
identity then forces $O_t=0$ at height three.

The interval $[s,u)$ need not be a whole round. Every subsequent
piece from one short input to the next, through $t$, is a whole
round. We use $y$ and $Y$ for the nonnegative parts of the short
heights at the start and end of a piece, retaining the signed
height explicitly when necessary. For $x\in[u,t]$ short write
$Y_x=(\ell_x-d-1)_+$.

\Needspace{6\baselineskip}
\subsection{A window beginning inside a tall run}
Let $u$ be the first short input strictly after $s$,
$l=u-s\le d$ and $Y=(\ell_u-d-1)_+$. Recall that
$a_i=(-q_i)_+$ and $b_i=\#\{j\le i:j+q_j>i\}$.
We bound
\[
 L(s,u)=\sum_{i=s}^{u-1}\left(2b_i-1+2(b_i-1)_+
             -2\min(i-s,a_i)+\mathbf1_{\{a_i>i-s\}}\right).
\]
The following bounds allow the first input to be short.
\Needspace{6\baselineskip}
\begin{lemma}\label{even:lem:suffix}
If $Y=0$ then $L(s,u)\le1-l$. For $Y\ge1$ one has
\[
 L(s,u)\le \left\lfloor(11Y-7)/3\right\rfloor-(l-Y-1)_+ .
\]
For $1\le Y\le12$ and $d\ge12$, put $k=\min(l,Y)$.
Then
\[
 L(s,u)\le L_{Y,k}-(l-Y-1)_+,\qquad
 L_{Y,k}=
 \begin{cases}
 1 & k=1\text{ or }Y=2,\\
 k & k\ge2,\quad 3\le Y\le4,\\
 \min(3k-4,2Y+k-8) & k\ge2,\quad 5\le Y\le12 .
 \end{cases}
\]
In particular the maxima of these upper bounds over $l$ are
$1,1,3$ for $Y=1,2,3$ and $3Y-8$ for $4\le Y\le12$.
\end{lemma}
\begin{proof}
At a tall input $u-t$ in this interval the length is $\ell_u-t$.
For $t>Y$ it is at most $d$, so $b_{u-t}=0$. Indeed any donor
covering a tall input lies in the same run, has length greater
than $d$, and lengths increase during the run. At a short input
$b$ is always zero. The last two terms of each summand are
nonpositive except possibly at the very first index, where they
are at most one. This proves the assertion for $Y=0$. For $l>Y>0$
delete the first $l-Y$ positions, contributing at most $1-(l-Y)$.
Moving $s$ forward only increases the last two terms on the
remaining positions. Thus we may work with $l\le Y$. A launch
at $s$ contributes exactly $-1$ and no donor can cross it.
If $s$ is short and does not launch, $l=1$ and $L(s,u)\le0$.

First consider a purely tall interval $[v,u)$ of length $T\le Y$.
Write $N$ for the number of its moves with $q\le0$,
$S'=\sum_{v\le i<u}(b_i-\mathbf1_{\{q_i>0\}})$ and
$R=T-r_v$ for the total loss. Lemma~\ref{even:lem:surplus} gives $S'+B\le R$ and $S'+U\le R$
even for a partial run.
As $I\le B$ and $J_0\le1$,
\[
 T=N+B+U+I+J_0\le N+3(R-S')+1 .
\]
The sum of the first three terms in $L$ is at most $T+4S'-2N$.
The last two terms together contribute at most
$\mathbf1_{\{N>0\}}$. Consequently
\[
 L(v,u)\le (11T-8-2N)/3+\mathbf1_{\{N>0\}}\le(11T-7)/3,
\]
which proves the general bound.

For the sharper bound we give the finite recursion implemented in
\textit{suffix.py}. Extend backwards from $u$ through at most $Y$
consecutive tall inputs. This covers all possible earlier donors
by the length argument. At distance $t=1,\ldots,Y$ store the
level $r$ and an upper bound $M$ for $\mu=m-d$.
If the next level is $h$ (initially zero), try every
$1\le r\le h+1$. Always $r\le t\le12$ and $\mu\le Y+1-t$.
\begin{itemize}
\item When $r=h+1$ there is no loss. Set $M=\min(r,Y+1-t)$.
If $h>0$ also impose $M\le\max(0,M_{\rm next}-1)$.
Indeed if $\mu>0$ all selected piles and the newborn qualify
at the next step since the threshold falls and $r\le d$.
\item Otherwise there is a loss and $\mu=h+1$.
Set $M=h+1$, rejecting values above $Y+1-t$.
If $r\ge2$, let the first subsequent visit to level $r-1$
be $j$ moves later. The upper bound at this visit must be at
least $M+1$, improved to $M+j$ when $r=2$.
Indeed all selected piles remain of size at least $r$ until
the visit, as the intervening thresholds are at least $r+1$.
The newborn also has this property. For $r=2$ the original
leader and the newborn both have size at least $d+2$ just
after the loss and lose at most one card per step. They
qualify in every intervening move, whose threshold is at most
its distance from $u$ plus one. Thus every intervening birth
has size at least two and still qualifies at the visit.
\end{itemize}
For each resulting word, replace $q$ by $\widehat q=\min(r,M)$,
which is nonnegative, and compute $\widehat b$ using all donors
in the word. For each suffix of this word sum
$2\widehat b-1+2(\widehat b-1)_+$ over the suffix, adding one
if its first $\widehat q$ vanishes. This bounds the actual score.
If the first $q$ is negative but its upper bound is positive,
the additional donor at that position already raises the first
summand by at least two, covering the possible extra unit.
Every actual tall suffix is covered by taking the word back
to its launch or to distance $Y$, whichever comes first.
Finally allow a launch by taking the larger of the bound for
length $k$ and the bound for length $k-1$ minus one, with empty
score zero. The recursion visits respectively
\[
 1,2,5,9,19,34,69,130,264,516,1050,2098
\]
nonempty words for $Y=1,\ldots,12$. Its outputs are the stated
$L_{Y,k}$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Matching a round to the translated interval}
\Needspace{6\baselineskip}
\begin{lemma}[Reindexing a tall run]\label{even:lem:perm}
Let $a$ be a launch followed by $T$ tall inputs. Write $r_j$ and
$m_j$ locally for the level and selected count at $a+j$, and put
$r_0=r_{T+1}=0$. For $1\le j\le T$ define
\[
 p_j=\max\{0\le i<j:r_i\le r_j\},\qquad
 k_j=p_j+r_j,\qquad v_j=m_j-d+k_j-j .
\]
Put $k_0=0$ and $v_0=c_a-d$. Then $j\mapsto k_j$ permutes
$\{0,\ldots,T\}$, and
\[
                 v_j\le b_{a+k_j-d}\qquad(0\le j\le T)
\]
provided $T\le d$. In particular,
$\sum_{j=0}^T(v_j-1)_+\le\sum_{j=0}^T(b_{a+j-d}-1)_+$.
\end{lemma}
\begin{proof}
Since $i+r_i$ is nondecreasing, $1\le k_j<j+r_j\le T+1$ for
$j\ge1$. If $1\le i<j$ and $p_j\ge i$, then
$k_j\ge p_j+r_{p_j}\ge i+r_i>k_i$. If $p_j<i$ then
$r_i>r_j$ and $p_i\ge p_j$, so $k_i>k_j$. This proves bijectivity.

At the launch the inequality follows from
$c_a-d=\psi_a=b_{a-d}-\eta_a$. For a tall input $j$ trace
the minimum size $r_j+1$ for selection backwards to the marked
input $a+1$, considering piles already present there.
At an earlier shaving step a required size $x$ stays the same
when the threshold exceeds $x$ and increases by one otherwise.
The steps $j-1,\ldots,p_j+1$ therefore leave the requirement
unchanged. The steps $p_j,\ldots,1$ all increase it by one since
$r_i\le r_{p_j}+p_j-i\le r_j+p_j-i$ for $1\le i\le p_j$.
The size required at $a+1$ is exactly $k_j+1$.

At most one old leader, the old interior rows of size at least
$k_j$, and $j-1$ subsequent births can consequently qualify.
By the age formula at $a+1$, at most $d-k_j$ such rows have
age at most $d-k_j$. Every older contributing row has donor
index $w\le a+k_j-d$ with $w+q_w>a+k_j-d$.
Thus $m_j\le j+d-k_j+b_{a+k_j-d}$, as claimed.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Selection at the next lower level]\label{even:lem:lower}
Suppose $d\ge2$, $n\ge d^2/2$, and a complete run of $T\le d-1$
tall moves follows a launch. Number the tall inputs $1,\ldots,T$
locally. If $r_i\ge2$ and $j$ is the first later input at level
$r_i-1$, then
\[
 m_j\ge m_i+j-i\qquad\text{if } m_i\ge r_i.
\]
If $m_i<r_i$ then $j=i+1$ and $m_j\ge m_i$.
\end{lemma}
\begin{proof}
Every pile selected at $i$ still has size at least $r_i$ at $j$,
since every intervening threshold is at least $r_i+1$.
The same holds for every newborn in $[i,j)$ of size at least $r_i$.
The second assertion follows since $m_i<r_i$ precludes a loss.
Suppose $m_i\ge r_i$. If $j=i+1$ we are done. Otherwise $i$ is
a loss. At any loss the old leader and the newborn both have size
at least $d+1$ immediately afterwards. They qualify at all subsequent
steps of this run since at step $k$ the threshold is at most $T+2-k$
and each pile loses at most one card per move. Thus every later birth
has size at least two. This proves the result for $r_i=2$.

Suppose now that $r_i\ge3$ and some $i<k<j$ has $m_k<r_i$.
Let $p$ be the last loss in $[i,k)$, of size $\delta$ at level
$r\ge r_i$. At the first later visit to level $r-1$, all selected
piles from $p$ and its newborn qualify. The loss there is therefore
at least $\delta+2$. This visit cannot precede $k$ by the choice
of $p$, or equal $k$ by the small value of $m_k$.
Consequently $v=r_k$ satisfies
\[
                   r\le v\le r+\delta-1 .
\]
At successive first visits to lower levels the loss increases
by at least two. Moreover if the loss at level two is $u$, at least
$1+u$ steps elapse before the first visit to level one. Every birth
in these steps has size at least two and still qualifies there.
This improves the last loss bound from $u+2$ to $2u+2$.
All these first visits lie strictly after $k$, hence the total
loss after $k$ is at least
\[
 \sum_{a=1}^{r-1}(\delta+2a)+\delta+2(r-2)
       =r\delta+r^2+r-4.
\]
The level recursion gives
$T\ge k-1+v+r\delta+r^2+r-4\ge r^2+3r-3$.
In particular $d\ge r^2+3r-2\ge4r$.
By \eqref{even:eq:roundlength} and $\gamma\ge-2$, $\ell_1\le d+3$. Using
$\delta\ge v-r+1$ now gives
\[
 \ell_k\le d+k+2\le2d+6-v-r\delta-r^2-r
                \le 2d+6-(r+1)v-2r.
\]
At input $k$ the unselected piles have size at most $v$ and the
selected piles have size at most $d+1+v$. Thus
\begin{align*}
 n&\le (d+1)(r-1)+(2d+6-2r)v-(r+1)v^2\\
  &\le(d+1)(r-1)+\frac{(d+3-r)^2}{r+1}
  \le(d+1)(d/4-1)+d^2/4<d^2/2.
\end{align*}
This contradiction proves the first assertion.
\end{proof}

\medskip\noindent
\textit{Periods between $d$ and $2d$.}
For $T\le d$ and $P=d+h$ with $1\le h\le d$, the translated index in
Lemma~\ref{even:lem:perm} equals $a+k_j+h$ modulo $P$. Thus
\begin{equation}\label{even:eq:band}
  \sum_{j=0}^T(v_j-1)_+\le\sum_{j=0}^T o_{a+j+h}.
\end{equation}
The shift is forward by exactly $h$. No matching of the launch
positions themselves is needed. The bound uses all slots of a
translated round once each, even when the two intervals overlap
on the cycle. We retain the index shifted by $-d$ in the proof
so that the same calculation works for arbitrary $P$.
\Needspace{6\baselineskip}
\subsection{The change over a whole round}
Write $\beta=1$ or $2$ for the choice in
\eqref{even:eq:p1}--\eqref{even:eq:p2}. If a short input $a\ge u$ begins
a round ending by $t$, then
\[
 O_{a+T+1}-O_a=\sum_{j=0}^T(o_{a+j}-o_{a+j-d}),
\]
where $T=0$ if $a$ does not launch. In the nonlaunch case
the new height is zero or one and $P_\beta$ increases by at most
$-1$, since $b_a=0$ and $a-s\ge1$.

For a launch write $w=a-s\ge1$. Then $w+T+1\le d$.
Use the local notation in Lemma~\ref{even:lem:perm}, including
$q_0=0$ and $a_j=(-q_j)_+$ in local indices.
Put $\lambda=2+\beta$. An upper bound for the increase of
$P_\beta$ is
\begin{equation}\label{even:eq:price}
 V_\beta=\sum_{j=0}^T\left[
 2q_j-1+\lambda(q_j-1)_+-\beta(v_j-1)_+
 +2(a_j-w-j)_+ +(2-\beta)\mathbf1_{\{a_j>w+j\}}\right].
\end{equation}
Indeed $\sum b=\sum q^+$ on the round,
$\sum o\le\sum(q-1)_+$, and the permutation bounds the
subtracted overlaps from below. The coefficient $\lambda$ is
three for $P_1$ and four for $P_2$. In a window with $O_t=0$,
all $o_i$ vanish on $[s,t)$. In that case one may also use
$\lambda=0$ in \eqref{even:eq:price} for $P_2$.

If $Y=0$ after a launch, then $\gamma\ge T$ and
$m_j-d\le j-T$ on the tall part. Hence $y=T$ and there is no
loss. A bound for $V_1$ is
\begin{equation}\label{even:eq:tozero}
 -1-T+\sum_{j=1}^T\max\{2(j-T),\,1-2(w+j)\}.
\end{equation}
Otherwise $Y=T-\gamma$ with $\gamma\ge-2$.

\Needspace{6\baselineskip}
\subsection{Bounds for large parameters}\label{even:sec:large}
If $Y=0$, use $\gamma=T$ as a lower bound on the actual $\gamma$
in this paragraph. Write $g=\max(\gamma,0)$, and set
\[
 G_\beta(g)=2\lfloor g^2/4\rfloor-(2-\beta)\lfloor g/2\rfloor .
\]
For $1\le j<g$, $q_j\le j-g$. Its contribution beyond the
constant $-1$ is at most
$-2\min(j,g-j)+(2-\beta)\mathbf1_{\{2j\le g\}}$.
Indeed an actual clipped term contributes at most
$2-\beta-2(w+j)$, and when $2j>g$ even this is at most
$-2(g-j)$. These debits sum to at least $G_\beta(g)$.
Using $\sum q^+\le2R+1$, $S\le R$ and $R=T-y$ gives
\begin{align}
 V_1&\le6T-7y+1-G_1(g),\label{even:eq:large1}\\
 V_2&\le7T-8y+1-G_2(g).\label{even:eq:large2}
\end{align}
These estimates apply to the actual increase even if a finite
computation below uses a weaker bound. In particular
\[
 7y+V_1\le 6Y+22,
\]
since the maximum of $6\gamma+1-G_1(g)$ for integers
$\gamma\ge-2$ is $22$ (at six and seven).
For the two finite tables we may use
\begin{align}
 7y+2+V_1&\le -40 &&(Y<26,\ \gamma\ge28),\label{even:eq:tail1}\\
 10y+V_2&\le -40 &&(Y<23,\ \gamma\ge34).\label{even:eq:tail2}
\end{align}
For the second bound use $y\le T$ to get
$9Y+9\gamma+1-G_2(g)$. Both bounds follow by substitution
at the endpoints and decrease thereafter, as is seen on each
parity class.

\Needspace{6\baselineskip}
\subsection{Computing a bound for a single transition}\label{even:sec:price}
Here $Y>0$. We describe \textit{round\_prices} in
\textit{certificate.py}. All scores are integer upper bounds.
Inputs to this computation are $Y,T$, a lower bound $w$ on the
offset and the choice of coefficients in \eqref{even:eq:price}.
An earlier offset can only increase the upper bound. We build a
level sequence backwards from level zero. In the following,
$h=T+1-j$ is distance from the end.

If the level immediately to the right is $r'$, try $1\le r\le r'+1$.
An upper bound on $m_j-d$ from length is $Y+1-h$.
For $r\ge2$, let $j'$ be the first later visit to level $r-1$.
If the bound already stored there is $M_{j'}$, impose also
\[
                     M_j\le M_{j'}-(j'-j).
\]
This bound is conditional on $m_j\ge r$. In that case
Lemma~\ref{even:lem:lower} ensures $m_{j'}\ge r-1$, so the conditional
bound at $j'$ applies. On a descent $r=r'+1$ take the minimum
of the indicated bounds and $r$. In the other case there is a
loss, so $M_j=m_j-d=r'+1$ is forced. Reject that trial if it
violates either bound. The actual levels cannot be rejected.
In particular a small selection $m_j<r$ is always a descent and
obeys $q_j\le -w-j-1$ since $r\le T+1-j\le d-w-j$.

Put $Q=\min(r,M_j)$ and $D_j=(M_j+k_j-j-1)_+$.
Besides $-1+\lambda(Q-1)_+$ use the upper score
\begin{equation}\label{even:eq:score}
 \begin{cases}
 2Q-\beta D_j,&\text{loss},\\
 \max\{2Q-\beta D_j,\ 2-\beta-2(w+j)\},&\text{descent}.
 \end{cases}
\end{equation}
On an unclipped descent this follows because
$2e-\beta(e+k_j-j-1)_+$ is nondecreasing in $e=m_j-d$.
The other alternative covers all clipped and small selections.
The launch contributes $-1-\beta(Y-T-1)_+$. Take the maximum
over the words starting at each $y$.

\medskip\noindent
\textit{Implementation of the maximum.}
The scan needs only the nearest pending visit at each level
$l=1,\ldots,r'$ of the already constructed suffix. A pending
visit at index $i$ stores $c_l=M_i+T+1-i$ and a cap on its
deduction in units of $\beta$. The length ceiling plays the role
of $c_0=Y+1$. At $j$, the bound from the next lower level is
$c_{r-1}-h$, which also respects the length ceiling. Inserting
level $r$ determines $p_i=j$ for exactly the pending levels
$l\ge r$. Their deductions before capping are
$(c_l+l-h-1)_+$. Remove these entries, then append $M_j+h$ at
level $r$. Any entries left at the launch are settled using
$h=T+1$.

For a loss the cap is $(M_j+r-2)_+$ since $p_j\le j-1$.
For a descent reduce this cap to the smaller of it and
\[
 \max\{0,\lfloor(2Q-(2-\beta)+2(w+j))/\beta\rfloor\}.
\]
One first adds the larger of $2Q$ and the clipping alternative
on a descent and later subtracts the capped deduction times $\beta$.
This gives \eqref{even:eq:score} exactly, since for $\beta=2$ both
alternatives are even. Equal stacks have identical continuations,
so it suffices to keep their largest accumulated score.
The separate \textit{crosscheck.py} also computes scores directly
on whole words for a subset of the table.

\Needspace{8\baselineskip}
\section{The two bounds on translated windows}\label{even:sec:tables}
\Needspace{6\baselineskip}
\subsection{Finite table rule}
We now specify the two finite tables. Write $k=\min(x-s,D)$ at a short input $x\in[u,t]$ and
$Y=Y_x$. The letter $D$ is a cap on elapsed time. Thus $k=D$
represents every length at least $D$. The ranges are
\[
\begin{array}{c|rrrr}
 \beta&D&\text{heights stored}&\text{first omitted height }H&
                   \text{first omitted }\gamma\\\hline
 1&12&0,\ldots,25&26&28\\
 2&20&3,\ldots,22&23&34
\end{array}
\]
We use the second table only when $d\ge20$, all short heights
are at least three and $Z\ge2$.

The first interval $[s,u)$ has upper bound $L_\beta(Y,k)$ for
the sum in \eqref{even:eq:p1} or \eqref{even:eq:p2}. For $Y=0$ take $1-k$.
For $Y>0$ set $j=\min(k,Y)$ if $k<D$ and $j=Y$ otherwise,
and $e=(k-Y-1)_+$. Use
\begin{equation}\label{even:eq:seed}
 L_\beta(Y,k)=
 \begin{cases}
 L_{Y,j}&Y\le12,\\
 \lfloor(11j-7)/3\rfloor&Y>12
 \end{cases}
 \quad -e-2(\beta-1)\lfloor e^2/4\rfloor .
\end{equation}
For $\beta=1$ this follows from Lemma~\ref{even:lem:suffix}, using
its estimate in terms of the actual tall suffix length when
that length is smaller than $Y$. For $\beta=2$ there is no
indicator bonus. If $f=(u-s-Y)_+>0$, the first $f$ positions
have $b_i=0$. At offset $j'<f$ from $s$ a tall move has
$a_i\ge f-1-j'$ by length. A launch at offset zero makes no
difference to the minimum. Thus these positions contribute at most
\[
 -f-2\sum_{j'=0}^{f-1}\min(j',f-1-j')
       =-f-2\lfloor(f-1)^2/4\rfloor .
\]
The slightly weaker bound in \eqref{even:eq:seed} follows. For the
capped class we use that the small-height rows are nondecreasing
in their length index, and that the penalty is nondecreasing.

Let $f_\beta(Y)$ be the proposed input bounds for $X$ or $O$,
respectively. Write $B(k,Y)$ for entries of the table under
construction, distinct from the loss count $B$ in
\eqref{even:eq:counts}. Initialize them by
\[
              \max\{-40,\ \beta f_\beta(Y)+L_\beta(Y,k)\}.
\]
For each possible transition from a stored height $y$ require
\begin{equation}\label{even:eq:table}
 B(\min(D,k+T+1),Y)\ \ge\ B(k,y)+V
\end{equation}
where $V$ is the computed upper bound for the increase.
For $y\ge H$ substitute the incoming bound specified below
for $B(k,y)$. Only target heights in the stored range need an
entry. The floor $-40$ handles arbitrary omitted values of
$\gamma$ by \eqref{even:eq:tail1}--\eqref{even:eq:tail2} and the incoming
estimates below.

For each stored $Y$ try all $T\ge\max(1,Y-2)$ up to but excluding
$Y$ plus the first omitted $\gamma$ in the table. For $Y=0$ this cutoff applies
to $T$ even if the actual deficit exceeds $T$. In the second
calculation discard $y<3$ and $y-(T-Y)<2$, impossible at the
launch and marked input. In the first calculation include the two
nonlaunch transitions from height zero with $T=0$ and bound $-1$.
Use \eqref{even:eq:tozero} for a launch ending at height zero.
For $\beta=1$ take $w=\min(k,5)$ if $Y\le10$ and $w=1$
otherwise. For $\beta=2$ take $w=\min(k,5)$ when $T-Y<20$
and $w=1$ otherwise. All these offsets are lower bounds.
Using transitions too long to fit an actual window can only
weaken the estimate. Lemma~\ref{even:lem:lower} is needed only for
actual complete rounds, for which $T\le d-2$.

Process $k$ in increasing order by taking maxima in
\eqref{even:eq:table}. At $k=D$ repeat until there is no increase.
The program checks that this happens within $H+1$ passes and
rechecks every initialization and transition inequality.
An induction on the \emph{actual} number of rounds proves the
upper bound even if many transitions take place at $k=D$.

\Needspace{6\baselineskip}
\subsection{First calculation, valid for every even \texorpdfstring{$d\ge12$}{d >= 12}}
Define $F(y)=3y+1$ for $y\ge26$ and use the following values
below that height.
\[
\begin{array}{c|rrrrrrrrrrrrr}
 y&0&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
 F(y)&0&1&2&4&5&8&9&11&14&17&20&23&26\\[2pt]
 y&13&14&15&16&17&18&19&20&21&22&23&24&25\\\hline
 F(y)&35&38&41&44&47&49&52&55&58&61&64&66&69
\end{array}
\]
In particular $F(y)\le3y+1$ everywhere.

\Needspace{6\baselineskip}
\begin{proposition}\label{even:prop:first}
Suppose an even $d\ge12$ admits a cycle violating \eqref{even:eq:main}.
At every short input $t$ of this cycle one has $X_t\le F(Y_t)$. For every
prefix ending at a short $x\in[u,t]$ one has
$P_1(x)\le7Y_x+2$. At a terminal height $Y_t=0$ the sharper
bound is $P_1(t)\le1$.
\end{proposition}
\begin{proof}
For $f_1=F$ use the incoming bound $7y+1$ at $y\ge26$.
The integer calculation gives
\begin{equation}\label{even:eq:bfirst}
 B(k,y)\le7y+1,\qquad B(12,y)+2y\le3F(y)+2 .
\end{equation}
For instance the first six entries at $k=12$ are
$1,3,3,7,7,15$. There are 12,843 distinct transition inequalities
after retaining the largest bound for a given pair of table positions.

Here is the justification for the incoming bound and for using a
proposed bound without assuming the conclusion. On the cycle put
$A=\max(0,\max_{x\ {\rm short}}(X_x-F(Y_x)))$.
Inductively $P_1(x)$ is bounded by the table entry plus $A$ at
stored heights and by $7Y_x+1+A$ at larger heights. At $u$
this follows by initialization, or for $Y\ge26$ by
$F(Y)+(11Y-7)/3\le7Y+1$. For a transition into $Y\ge26$,
\eqref{even:eq:large1} gives $7y+V_1\le6Y+22\le7Y$.
Transitions to the stored range follow from \eqref{even:eq:table}
or \eqref{even:eq:tail1}. The inequalities in \eqref{even:eq:bfirst}
now imply $3X_t\le3F(Y_t)+2+A$ by \eqref{even:eq:end}, since
$z_t\le Y_t$. The same conclusion at high terminal heights follows
from $7Y_t+1+2Y_t\le3F(Y_t)$. Hence $3A\le2+A$ and $A\le1$.

This proves the claimed prefix bound. To remove the possible
extra unit at finite heights, start with $f_1=F+1$ and use the
now established high incoming bound $7y+2$. Twice perform the
table calculation and replace $f_1(y)$ by
\[
        \min\{f_1(y),\lfloor(B(12,y)+2y)/3\rfloor\}.
\]
Each replacement follows from \eqref{even:eq:end}. After the first
pass only heights one and six exceed $F$, by one each. After the
second none do. For $Y_t\ge26$, $3X_t\le9Y_t+2$ already suffices.
Recomputing the table with $f_1=F$ and incoming bound $7y+2$
gives $B(12,0)=1$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Excluding the lowest peaks}
If $Z\le1$, some short input attains $Z$. Indeed, if a minimum is
tall, the first tall input of its run also attains the minimum
because the excess cannot increase on tall moves. Then
$y-\gamma\le1$. At every offset $1\le j\le y$ the length
$d+j-\gamma$ is at most $d+1$, precluding loss. The next
short input has the same $z$. For $Z=1$ this gives a launch
with $X_t\ge C\ge2>F(1)$.

Suppose $Z\le0$ and let $t$ be such a short minimum. Put
$\alpha=d+1-L_t$, $\rho=d+1-\ell_t$ and $p=\alpha+\rho=-Z$.
Both deficits are nonnegative since $t$ is not a launch.
We claim
\begin{equation}\label{even:eq:terminal}
                  P_1(t)-\eta_{t-1}\le 2-p.
\end{equation}
If the predecessor is short, $c_{t-1}=d-\rho$ gives
$\eta_{t-1}\ge\rho$. This predecessor does not launch and
$\ell_{t-1}\le L_t$ gives $a_{t-1}\ge(\alpha-1)_+$.
Its transition bound $-1$ can therefore be decreased by
$2(\alpha-1)_+$, since the last index is at offset $d-1$
and cannot be clipped. The table value $1$ for the complete
window includes that last transition as an upper bound, so
$P_1(t)\le1-2(\alpha-1)_+$.

If the predecessor is tall then $\alpha=0$ and the last tall
selection is at most $d-\rho$ by length. On a complete last
round the term for $j=T$ in \eqref{even:eq:tozero} has upper
contribution zero before its constant $-1$ is included.
It can be decreased by $2\rho$, again without clipping.
For an omitted $T\ge28$, the same improvement holds in
\eqref{even:eq:tail1}, whose debit sum stops at $j=T-1$.
If $u=t$ the whole window has $b_i=0$ by length, and the
bound $1-d$ for its initial sum also admits that decrease at
the last index. The same decrease applies with the weaker capped
bound. In either case \eqref{even:eq:terminal} follows.
Here the terminal transition remains valid even when several
different lengths entered one table entry, since each individual
upper bound is dominated by that entry.

Consequently \eqref{even:eq:end} gives the contradiction
\[
 3-3p\le3C\le3X_t\le2-3p .
\]
We have proved that $Z\ge2$ and $C\ge3$. Every short input
must launch, and height two is impossible by $F(2)=2$.

\Needspace{6\baselineskip}
\subsection{An upper bound on the least short height}
\Needspace{6\baselineskip}
\begin{lemma}\label{even:lem:minlaunch}
Suppose $d\ge 12$ is even. On a cycle with $2E_*>d^2$ there
is a short input with $\ell-d-1\le 3$.
\end{lemma}
\begin{proof}
Suppose every short input is a launch of height at least $m\ge4$.
Constant excess has already been excluded.
Index the moves so a positive short gain at $d-1$ attains the peak
at time $d$. Write $g_*=d-c_{d-1}$ for that gain.
Put $a_i=(-q_i)_+$, $b_i=\#\{j\le i:j+q_j>i\}$,
$h_i=\min(i,a_i)$ for $0\le i<d$, and $H=\sum_{i=0}^{d-1}h_i$.
The age formula gives
\[
                 2E_*-d^2=2\sum_{i=0}^{d-1}b_i-d-2H .
\]
Call $i$ clipped if $a_i>i$, and denote this by $\epsilon_i=1$,
with $\epsilon_i=0$ otherwise. The missing age terms at $d-1$
number at least $g_*$, since $c_{d-1}=d-g_*$. These terms have
indices $i\ge0$ with $i+q_i\le -1$, so $\sum\epsilon_i\ge g_*$.
Every clipped term has $h_i=i$.

Split $[0,d)$ into an initial segment of $k$ tall moves, $A$
complete rounds, and the final launch at $d-1$. Allow $k=0$.
Each complete round starting at $p$ has height $y_p$, tall loss
$R_p$, and $y_p+R_p$ tall moves. If $k>0$, write $r_0$ for
the initial level and $R_0^{\rm seg}$ for the initial segment's
loss, so $k=r_0+R_0^{\rm seg}$. Let $R$ be the entire window's
tall loss and $g_p=(d-c_p)_+$ at the complete launches.
By maximality,
\[
 R\le g_*+\sum_{p>0}g_p ,
\]
where the sum runs only over complete launches. Indeed for $k=0$
compare the peak with time $1$ to omit the gain at time zero.
More generally, if $A\ge1$ and the initial segment has no loss,
the gain at the first complete launch may always be omitted by
comparing the peak with time $k+1$.

On each tall segment of loss $R'$ we have
$\sum b_i=B+I+U+J_0+S'\le2R'+1$, since $B+I\le R'$,
$S'+U\le R'$ and $J_0\le1$ by Lemma~\ref{even:lem:surplus}.
Every launch has $q_i=b_i=0$.
Consequently
\[
 2E_*-d^2\le
  \mathcal B+\sum_p\left(3g_p\mathbf1_{\{p>0\}}-(y_p-1)
      +\sum_{j=1}^{y_p+R_p}(3\epsilon_{p+j}-2h_{p+j})\right),
\]
where $p$ ranges over complete launches,
\[
  \mathcal B=-1+\sum_{i=0}^{k-1}(2b_i-1+3\epsilon_i-2h_i)
                 -3R_0^{\rm seg}
\]
and the segment loss is taken as zero if $k=0$.
To see the substitution, the tall losses initially have coefficient
three. Replace $3R$ by its upper bound from peak maximality
and use $3g_*\le3\sum_i\epsilon_i$.
The final launch cannot be clipped.
When $A\ge1$ and $R_0^{\rm seg}=0$, one may omit the gain at the first complete launch.
Indeed each complete round contributes at most
$4R_p+2-(y_p+R_p+1)=3R_p-(y_p-1)$ before the terms in
$h_i$ are subtracted. The final launch contributes $-1$.

Consider a complete round. At its $j$th tall input the length is
$d+j-(d-c_p)$, so $a_{p+j}\ge(g_p-j)_+$. Hence
\[
         3\epsilon_{p+j}-2h_{p+j}
       \le \max\{-2(g_p-j)_+,\,3-2(p+j)\}.
\]
If $p=0$, the sum over $j$ is at most one.
For $p\ge1$, put $g=g_p$. We have $g\le y_p+R_p$ since the
next short height is positive. For $g=0$ the sum is at most zero.
For $g\ge1$ the upper bounds vanish for $j\ge g$.
For $p\ge2$ we may replace $p$ by two on the right.
Summing for $1\le j<g$ gives $1-g(g+1)/2$, by splitting at
$j=\lfloor(g-1)/2\rfloor$. Adding $3g$ gives at most four.
For $p=1$ the gain can be omitted because $k=1$ and the
initial segment has no loss. The displayed maximum is then
nonpositive at every offset, as it is for $p\ge2$ when the gain
can be omitted.

If $k=0$, then $\mathcal B=-1$. If $k=1$, its tall move has
level one and no loss, so $b_0=\mathbf1_{\{q_0>0\}}$ and
$\mathcal B\le1$, including when zero is clipped.
For $k\ge2$ the segment estimate gives
\[
            \mathcal B\le1-r_0+3\epsilon_0+\epsilon_1.
\]
A clipped tall move cannot incur a loss. Thus $\epsilon_0=1$
requires $r_0\ge2$, and if both initial moves are clipped and
$k\ge3$ then $r_0\ge3$. If $k=2$ and both are clipped, the
segment has no loss and $b_0=b_1=0$, giving $\mathcal B=1$
directly. Hence $\mathcal B\le2$ for every $k\ge2$.

We claim that $\mathcal B=2$ requires $R_0^{\rm seg}=0$.
Equality in the initial segment estimate is necessary, and the
only possibilities are $r_0=2$ with position zero clipped, or
$r_0=3$ with both zero and one clipped. In either case all
moves before the first visit to level one are clipped.
Equality in $B+I\le R_0^{\rm seg}$ requires every loss of size
at least two to be immediately preceded within the segment by an
$I$ move. At the first visit to level one this is impossible,
since its predecessor is clipped. Thus this visit either ends
the run or leaves the level at one. The same argument then applies
at each subsequent step, so every loss has size one and $U=0$.

No older donor $j<0$ can have $j+q_j>0$ in this situation.
Indeed $q_j\ge1-j\ge2$, and every level from $j$ through $-1$
is at least two. The $d+2$ or more piles selected at $j$ and the
new pile therefore all remain of size at least two until the
first visit to level one, forcing a loss of at least two there.
Consequently $S'=0$ in the initial segment, since its positive
$q$ values are all one. Equality in $S'+U\le R_0^{\rm seg}$
proves the claim.

We can now bound the complete rounds at $p\ge2$ by zero.
Indeed $1-g(g+1)/2+3g\le4$ for $g\ge1$, with equality
only at $g=2,3$. Thus the only possible positive bound is one,
when $y_p=4$ and $g=2$ or $3$. For $g=3$, the length $d+j-3$
on the initial descent precludes any loss, so the next short
height is one, a contradiction. For $g=2$, the initial levels
are $4,3,2,1$, with respective lengths $d-1,d,d+1,d+2$.
No loss or $I$ move is possible before level one.
Equality in $B+I\le R_p$ would therefore require all remaining
moves to have level one, by the preceding argument about the
first loss of size at least two. Then $S'=0$ and $U\le1$.
But the next short height $4+R_p-2$ is at least four, so
$R_p\ge2$. Equality in $S'+U\le R_p$ is impossible.
The strict improvement in the segment bound reduces the
contribution by at least two, proving the stated bound.

Suppose $A\ge1$. If $k=0$ or $k=1$, the first complete round
contributes at most $2-m$ or $1-m$, respectively, and
$\mathcal B\le1$. If $k\ge2$ the only remaining case is
$\mathcal B=2$. Then the first gain can be omitted by the claim,
so the first complete round contributes at most $1-m$.
In every case $2E_*-d^2\le1$.

If $A=0$ then $R\le g_*$ and
$2H\ge g_*(g_*-1)$ from the distinct clipped positions. Thus
\[
         2E_*-d^2\le4g_*+2-d-g_*(g_*-1)\le8-d.
\]
In every case evenness gives a contradiction.
\end{proof}

Consequently every hypothetical violation for even $d\ge12$
has a short input of height exactly three, and all short inputs
have height at least three.

\Needspace{8\baselineskip}
\section{Eliminating height three for \texorpdfstring{$d\ge20$}{d >= 20}}\label{even:sec:heightthree}
For every short $x\in[u,t]$ at height $y$ we have
\begin{align}
 P_2(x)&\le P_1(x)+O_x-C\le 7y+2+F(y)-2C\le 10y .
 \label{even:eq:secondhigh}
\end{align}
There is also a bound $P_2(x)\le6y+4k$ if $k=x-s<20$.
Indeed $2O_x\le2(F(y)-3)\le6y$. On each tall suffix or run
of length $l$ the sum of $2b_i-1+2o_i$ is at most $4l$ by
the length estimate in the proof of Lemma~\ref{even:lem:suffix}.
Short moves contribute $-1$. This also proves the bound if the
first interval consists entirely of tall moves.
We can therefore enter the second table from any $y\ge23$ with
the bound
\[
            \begin{cases}
            \min(10y,6y+4k)&k<20,\\
            10y&k=20 .
            \end{cases}
\]
In particular the second estimate in \eqref{even:eq:tail2} is applicable
regardless of the incoming height. If a trajectory exits the table,
\eqref{even:eq:secondhigh} remains valid when it returns.

Begin with $f_2(y)=F(y)-3$ on $3\le y\le22$. With $\lambda=4$
there are 21,820 distinct transition inequalities. Five times use
the second table and replace each bound by
\begin{equation}\label{even:eq:iterate}
 f_2(y)\ \longleftarrow\
 \min\{ f_2(y),\lfloor(B(20,y)+2y-6)/4\rfloor\} .
\end{equation}
This is valid by \eqref{even:eq:end}, since $C\ge3$.
The entries needed at height three are
\[
\begin{array}{c|rrrrr}
 \text{pass}&1&2&3&4&5\\\hline
 B(20,3)&16&6&4&2&2\\
 f_2(3)\text{ after the pass}&1&1&1&0&0 .
\end{array}
\]
The bounds after the fifth pass, in increasing order of height, are
\[
 (0,1,3,4,4,5,7,9,11,12,20,27,32,37,42,46,49,52,55,58).
\]

Fix a short $t$ of height three. We now know $O_t=0$.
Use the same input bounds and run the second table once more,
this time with $\lambda=0$ as permitted in \eqref{even:eq:price}.
The initial upper bounds are unchanged. Consider a last round
entering height three from a height different from three. Take
the maximum of the following numbers.
\begin{itemize}
\item $-40$ and $2f_2(3)+L_2(3,20)$, covering the omitted
tail and a window with no complete round after $u$,
\item each right side of \eqref{even:eq:table} with target $(20,3)$
and $y\ne3$, including the high incoming substitutions.
\end{itemize}
The result is $-1$. The restriction is imposed only on the last
round. All earlier transitions, including those from three to
three, are allowed. If the preceding short height were different
from three, this would imply
\[
           0\le2(C-3)=P_2(t)\le-1.
\]
Thus every short input of height three has an immediately preceding
short input of height three. Periodicity forces all short heights
to be three.

For completeness, in this case $T=3+\gamma$ and
$3-\gamma\ge2$ imply $3\le T\le4$. A full round has length four
or five. Its increment in the last table is at most $-1$ in
either case, directly from \eqref{even:eq:score}. For $T=3$ the levels
are $3,2,1$ with no loss, so the ceilings are at most $-1,0,1$.
For $T=4$ the sole unit loss must be at level one by
\eqref{even:eq:counts} and the first-lower-level argument. The levels
are $3,2,1,1$, with ceilings $0,1,2,1$. The first ceiling incurs
a deduction of two, giving the bound $-1$ for the round.
The first interval has length at most five. Its bound is at most
three, or at most two at length five. If its length is at most four,
there are at least four complete rounds left since $d\ge20$.
At length five there are at least three. Since $O_u=0$, again
$P_2(t)\le-1$. This contradiction finishes the proof for $d\ge20$.

\Needspace{8\baselineskip}
\section{Small even cutoffs and a formula for arbitrary cutoffs}\label{even:sec:small}
\Needspace{6\baselineskip}
\subsection{A finite deck bound}
For any $d\ge1$ the maximum is attained on a deck of at most
\begin{equation}\label{even:eq:mass}
                         M=d^2+4d+1
\end{equation}
cards. To see this, consider a cycle. If some short length is
at most $2d+1$, then $n\le (2d+1)+d(d+2)$ by
Lemma~\ref{even:lem:moves}, whose proof of $c\le d+2$ applies
unchanged at $d=1$. Otherwise reduce the number of singletons
at each short input by the same amount $a$, chosen to make the
least short length $2d+1$. There are enough singletons since
$c\le d+2$.

To verify the shortened cycle, after such a short move the
leader is the newborn of size equal to the original short length
minus $a$. Every follower has size at most $d$. Until the leader
reaches $2d$, it alone is shaved and each move creates one
singleton. Thus at leader size $2d$ the shortened orbit differs
only by $a$ fewer singletons. At subsequent tall moves the
singletons are never selected, so the difference persists up to
the next short input. This proves compatibility around the cycle.
The excesses at short inputs and immediately after them are
unchanged, and all omitted moves were tall. The maximum is
therefore preserved. The finite set of partitions through mass
$M$ suffices.

\Needspace{6\baselineskip}
\subsection{The direct checks}
For $d=2,4,6,8,10$ use \eqref{even:eq:mass}. Immediately before a
positive gain to a peak, the nonsingletons have count $c$ with
$1\le c<L-1$, $L\le d+1$ and $\ell>c$. Generate all these
weakly decreasing lists with parts at least two, and append
singletons for every length allowed by \eqref{even:eq:mass}.
Test only those for which the proposed next excess
$n-\max(L-1,\ell)-c$ exceeds $d^2/2$. A later state exceeding
the proposed peak disqualifies that candidate.

For $d=12,14,16,18$ the first calculation and
Lemma~\ref{even:lem:minlaunch} give a short input $t$ of height
three. Here $L_t=d+1$, $\ell_t=d+4$, and
\[
               3\le C\le X_t\le4,\qquad O_t\le4-C .
\]
There are only two deck sizes to test.
Let $v_h$ be the height of column $h$ in the interior diagram.
These heights decrease weakly and satisfy
\begin{equation}\label{even:eq:columns}
 \sum_{h=1}^d v_h=E_t=d^2/2+C-3,\qquad
 \sum_{h=1}^d(v_h-(d+1-h))_+\le4-C,\qquad v_1\ge d-2 .
\end{equation}
Indeed, at most $d-h$ of the first $d-h$ ages can qualify for
column $h$. An older qualifying row has donor $i\le t-d+h-1$
with $i+q_i>t-d+h-1$. Hence $v_h\le d-h+b_{t-d+h-1}$,
proving the overlap bound. Finally $3-\gamma\ge2$ at the marked
input gives $v_1=c_t-1\ge d-2$.
Generate all lists satisfying \eqref{even:eq:columns}, with
$0\le v_h\le d+3$. Start the $d+3$ nonleaders at size one and
add one to the first $v_h$ of them for each $h$. This recovers
the unique candidate state. Reject it if $z$ ever falls below two
or a short input has height below three.

In both checks \textit{small.cpp} follows the move directly at
speeds one and two, starting both copies at the candidate.
If it lies on a cycle of least period $P$, the first positive
meeting is at time $P$ and is a return to the candidate. The
slower copy checks the necessary conditions on every step.
No upper limit on $P$ is imposed.
\begin{center}
\begin{tabular}{rr@{\qquad\quad}rrr}
\toprule
$d$&Peak predecessors&$d$&Height three, $C=3$&Height three, $C=4$\\
\midrule
2&0&12&15,710&1,297\\
4&18&14&90,155&6,072\\
6&854&16&508,243&28,821\\
8&25,737&18&2,828,340&138,238\\
10&644,182&&&\\
\bottomrule
\end{tabular}
\end{center}
An independent count in \textit{counts.py} reproduces all thirteen
entries. Of the $4,287,667$ candidates, none returned while satisfying
the necessary conditions. Together with the preceding argument
and the two-cycle this proves Theorem~\ref{even:th:main}.

\Needspace{8\baselineskip}
\subsection{A direct expression for general cutoffs}\label{even:sec:det}
The reduction to \eqref{even:eq:mass} uses no parity assumption.
It gives a formula in terms of the one-step map, at the cost of
a matrix indexed by all partitions through mass $M$.

\begin{proposition}\label{even:prop:det}
For $d\ge1$ index
a matrix $A$ by the partitions of masses $1,\ldots,M$ and set
$A_{\mu,\nu}=\mathbf1_{\{\mu=\tau_d(\nu)\}}$, where $\tau_d$
is one shaving move. Let $D(z)$ be diagonal with entries
$z^{E(\nu)}$. Then
\begin{equation}\label{even:eq:det}
 E_{\max}(d)=\deg_z\left(-[u]\det(2I-A(I+uD(z)))\right).
\end{equation}
Here $[u]$ takes the coefficient of the first power of $u$.
\end{proposition}
\begin{proof}
The matrix $2I-A$ is invertible since $A$ has column sums one and
nonnegative entries. Differentiation at $u=0$ gives the polynomial
inside the degree as
\[
 \det(2I-A)\sum_{\nu} z^{E(\nu)}
        \sum_{j\ge1}2^{-j}(A^j)_{\nu,\nu}.
\]
Here $(2I-A)^{-1}A=\sum_{j\ge1}2^{-j}A^j$ by the convergent
geometric series. The inner series is positive precisely at recurrent states,
and the common determinant is nonzero. Thus no represented
excess can cancel. By \eqref{even:eq:mass} the largest represented
excess is the global maximum.
\end{proof}

For $d=0$ a short input consists
only of ones, and its successor also has zero excess. Tall moves
cannot raise the excess, so $E_{\max}(0)=0$.

\Needspace{9\baselineskip}
\addtocontents{toc}{\protect\OutlineGroup{Question 1. The linear term of the threshold}%
  {The even and odd subsequences separate. Lifting reduces the proposed odd formula to a test on finite cycles.}}
\section{High cycles and the even stabilization threshold}\label{even:sec:high}
We now let $d$ tend to infinity through both parities. Write
$T_j=j(j+1)/2$ and call a cycle \emph{high} if $E_*\ge T_{d-1}$.
The length-$d$ windows used above also relate the peak to the
mean displacement over an entire period. We first prove that
the error is $O(\sqrt d)$. To recover the constant term in the
threshold we then estimate the mean excess, keeping track of the
positions where the cycle differs from the alternating pattern.

\subsection{From a peak to a period average}
Write $g=(\min(\ell,L-1)-c)_+$ for the positive part of the change
of excess on a short move. Set $\delta=0$ on short moves and $g=0$
on tall moves. For a periodic quantity $v$ write
$\overline v=P^{-1}\sum_{i=0}^{P-1}v_i$, and put $\mu=\overline q$.

\begin{theorem}[Peak and mean displacement]\label{even:th:high}
On a cycle with peak $E_*\ge T_{d-1}$, uniformly as $d$ grows,
\[
 E_* = T_{d-1}+d\mu+O(\sqrt d),
 \qquad \mu=\frac1P\sum_{i=0}^{P-1} q_i,
\]
where $P$ is the period. In fact $|q|$, $|L-d|$ and $|\ell-d|$
are uniformly $O(\sqrt d)$. All marked times have excess at least
$E_*-O(\sqrt d)$, and gaps between successive marked times are
$O(\sqrt d)$.
\end{theorem}

\begin{proof}
Take a marked time $t$ with $E_t\ge E_*-d$.
Temporarily reindex its preceding window as $0,\ldots,d-1$ with
$t=d$. For each $i<d$ write $v_i=(i+q_i)_+$. By
Lemma~\ref{even:lem:age} the positive $v_i$ are the interior rows at $t$.
Set
\[
 D_i=((i+1)_+-v_i)_+,\qquad S_i=(v_i-(i+1)_+)_+,\qquad
 D=\sum_{i<d}D_i,\quad S=\sum_{i<d}S_i.
\]
Thus $D-S=T_d-E_t\le 2d$. With $R=\sum_{i=0}^{d-1}\delta_i$
and $G=\sum_{i=1}^{d-1}g_i$ one has
\[
 S\le R,\qquad R\le G+E_*-E_t,\qquad D\ge2G-4.
\]
Indeed, each $i\ge0$ with $q_i>0$ contributes $q_i-1$ to
$S$, and the older donors contribute $(i+q_i)_+$. These are
precisely the terms of $S'$ in Lemma~\ref{even:lem:surplus}, summed
over the tall runs or suffixes in the window, which ends with a
short move. This gives $S\le R$. For the second inequality compare
with the input at index zero, or at index one if move zero is short.

For the third inequality we use a potential.
At any state set $h=d+1-\ell$ and
\[
 \Phi=2h_+-\mathbf1_{\{h\ge1,\ L\ge d+1\}} .
\]
For every $1\le i<d$ we claim
\begin{equation}\label{even:eq:phid}
 \min(D_i,2)\ge 2g_i+\Phi_i-\Phi_{i+1}.
\end{equation}
Indeed $D_i=\min(i+1,(d-w_i)_+)$, and $w_i\le\ell_i-1$.
For a tall move $h'=h-1$. When $h\le0$ the potential vanishes,
when $h=1$ it drops by one, and when $h\ge2$ it drops by at most two.
This proves the claim for a tall move.

For a short move $D_i\ge1$. If $h\le0$ and $g>0$ then
$h'=d-c\ge g$, giving $\Phi'\ge2g-1$. If $h\le0$ and $g=0$
the claim is immediate. If $h\ge1$, then $L'=\max(L-1,\ell)\le d$
and $h'\ge h-1+g$. Thus $\Phi'=2h'\ge2h-2+2g$.
The right side of \eqref{even:eq:phid} is at most one for $L=d+1$,
and at most two for $L\le d$. In the latter case $w\le d-2$
for $d\ge2$, as required.

Let $z$ count the zero terms $v_i$ for $0\le i<d$. The marked input has at least
$d-z$ interior rows, so $\Phi_d\le2z$. Summation gives
\[
 D\ge 2G-2z+D_0+\sum_{i=1}^{d-1}(D_i-2)_+.
\]
Each zero contributes $D_i=i+1$. Its unused contribution in the
last two terms is $1$ at index zero and $i-1$ at index $i\ge1$.
The smallest possible costs in increasing order are taken from
$0,1,1,2,3,\ldots$. Their sum is at least $2z-4$,
since the total shortfall below two in this list is four.
This proves $D\ge 2G-4$.
Consequently $G\le3d+4$ and $D+S=O(d)$. In particular, $z$
is $O(\sqrt d)$ since $T_z\le D$.

Choose a marked peak, possible since tall moves cannot increase
excess. At this peak the interior has at least $d-O(\sqrt d)$
rows, so $\ell\ge d-O(\sqrt d)$. The preceding short input had
$\ell-1$ nonsingletons and inserted a pile at least that large.
It follows that $n\ge E_*+2d-O(\sqrt d)$.

\medskip\noindent
\textit{A preliminary bound on levels.}
Every level in this window is $O(d^{2/3})$. To prove this, start at
any level $a\ge16$. Since levels fall by at most one per move and the
window ends in a short move, $a\le d$. Proceed to the first subsequent
level less than $a/4$. Prior to this crossing there are $O(d/a)$
losses on this segment, since at a loss $q_i=r_i$ and
$S_i=r_i-1\ge a/4-1$. The levels from $\lceil a/4\rceil$ through
$\lfloor a/2\rfloor$ must all be visited, as the level can drop
by at most one. In this band consider any consecutive loss-free
descent. The selected count $m$ is nondecreasing because all
selected piles remain eligible at the next lower threshold.
For any integer $1\le b\le d/4$, if $|m-d-1|<b$ then the newborn
also qualifies on the next step, since $r_i\le d/2$. Thus $m$
increases strictly whenever the descent continues from such a move.
At most $2b$ positions on a descent satisfy this inequality.
There are $O(1+d/a)$ descents in the band, since each loss-free string crosses the band
at most once.
At every other loss-free position in the band with $i+1\ge b$,
$D_i+S_i\ge b$, since $q_i=m_i-d$ there. Discarding also the first
$b$ indices and counting these positions by the bound on $D+S$ gives
\[
 a\ll 1+d/a+b(1+d/a)+b+d/b.
\]
Taking $b=\lfloor\sqrt a\rfloor$ proves $a\ll d^{2/3}$.

\medskip\noindent
\textit{Propagation around the cycle.}
At any marked time $s$ inside the window the length is at most
$d+3$, since its short predecessor has at most $d+2$ nonsingletons
by Lemma~\ref{even:lem:moves}. The level bound gives
$L_s\le d+1+O(d^{2/3})$. Thus
\[
 E_s=n-L_s-\ell_s+1\ge E_*-C d^{2/3}
\]
for one absolute $C$. Call this stronger condition good. For large
$d$ every good marked time satisfies $E_t\ge E_*-d$, so its
window admits the same estimates.

Starting at a marked peak, we show that every good marked
time has a preceding marked time in its window. If no such time lies there, the first
$d-1$ moves are tall. The gain $g_{d-1}$ is $O(\sqrt d)$, because
a positive gain leaves at most $d+1-g_{d-1}$ piles and hence
forces at least $g_{d-1}$ zero terms among the $d$ age terms.
Each zero costs $i+1$ in $D$, so their number is $O(\sqrt d)$.
Now $R\le G+C d^{2/3}=O(d^{2/3})$. But then
$d-1=r_0+R=O(d^{2/3})$, an impossibility for large $d$.
The preceding marked time lies in the window and is good by the
preceding paragraph. Continuing backwards proves goodness at
every marked time. Between consecutive marked times $s<t$ all
moves before the final short move are tall, so their losses sum
to at most $E_s-E_t+g_{t-1}=O(d^{2/3})$. Hence
$t-s=1+r_s+\sum_{i=s}^{t-2}\delta_i=O(d^{2/3})$.

\medskip\noindent
\textit{Sharpening the bounds.}
At a marked time the number $\rho_j$ of interior rows of size at least
$j$, $1\le j\le d$, is at most $d+1-j+O(\sqrt d)$. Indeed, $k$
additional rows beyond the staircase require at least
$1+2+\cdots+k$ surplus units if $k<j$ and at least
$1+2+\cdots+j+(k-j)j$ otherwise. When $k\ge j$ one also has
$k\le j+1$ from the length bound $d+3$. Thus the claim follows
from $S=O(d)$.

Let $a=r_s$ at a marked time $s$. In the first $\lfloor a/4\rfloor$
tall moves, at offset $i$ we have $r_{s+i}\ge a-i$. At most $i$
new interior rows and at most $\rho_{a-i}$ initial interior rows can
qualify. Thus
\[
 m_{s+i}\le 1+i+\rho_{a-i}\le d+2-a+2i+O(\sqrt d).
\]
If $a$ exceeds a sufficiently large constant times $\sqrt d$,
each such move has $m\le d-a/3$ and contributes at least $a/3$
to the deficit in the window ending at the next marked time.
Indeed the gap is $O(d^{2/3})$, so truncation cannot intervene at
this scale. Since $D=O(d)$, it follows that $a=O(\sqrt d)$ in all
cases. The deck and length bounds now give $E_s\ge E_*-O(\sqrt d)$
at every marked time. Repeating the gap estimate gives
$t-s=O(\sqrt d)$ and every level is $O(\sqrt d)$.

\medskip\noindent
\textit{Removing the truncation in the mean.}
At every input $|q_i|=O(\sqrt d)$. The upper bound follows from
$q_i\le r_i$. For the lower bound take the most recent marked time.
At that time at least $d-O(\sqrt d)$ interior rows have size
$\ge K\sqrt d$ for any fixed $K$. Indeed, discard the
$\lceil(K+1)\sqrt d\rceil$ smallest staircase rows and use $D=O(d)$
to bound the number of other rows falling by more than $\sqrt d$.
Choose $K$ larger than the constants in the level and gap bounds
combined, plus two. Since each pile loses at most one card per move,
all these piles qualify at the given input. Also at least one interior
row at the marked time has size $d-O(\sqrt d)$, by applying $D=O(d)$
to the largest $\lceil\sqrt d\rceil$ staircase rows. Thus both $m_i$
and $L_i$ are at least $d-O(\sqrt d)$. This also bounds
$\ell_i$ from below. Its upper bound follows from marked length
at most $d+3$ and the gap bound.

Choose an integer $h=O(\sqrt d)$ bounding all gaps and $|q_i|$.
For an arbitrary time $t$, let $s\le t$ be its latest marked time.
Compare the age formula at $s$ to the staircase with rows $j_+$,
where $j=d+i-s$ for $i<s$. Writing $q^\pm=\max(\pm q,0)$ gives
\[
 E_s-T_{d-1}=Q_s^+-Q_s^-,
 \qquad Q_s^\pm=\sum_{i<s}
 \bigl(\pm[(j+q_i)_+-j_+]\bigr)_+ .
\]
Both $Q_s^\pm$ are $O(d)$ by $D+S=O(d)$ and the unit change in
the reference staircase. For either sign,
\[
 \sum_{t-d+h\le i<t-h} q_i^\pm
 \le Q_s^\pm
 \le \sum_{t-d-2h\le i<t} q_i^\pm .
\]
On the inner interval $i<s$ and $j\ge h$ so there is no truncation.
Outside the outer interval no contribution is possible.
Average over $t$ on a period. The two bounding sums average to
$(d-2h)\overline{q^\pm}$ and $(d+2h)\overline{q^\pm}$,
respectively, including when the period is shorter than the window.
Thus $\overline{q^\pm}=O(1)$ and the average of $Q_s^\pm$
is $d\overline{q^\pm}+O(h)$. Since $E_s=E_*+O(\sqrt d)$,
subtraction gives the theorem.
\end{proof}
\Needspace{9\baselineskip}
\subsection{An exact half bound for the mean}\label{even:sec:half}

The coefficients in the window bounds will no longer be needed.
For the rest of this section all counts, unless qualified,
refer to one period. We use the sums
\[
 Q=\sum_iq_i,\quad \beta=P-2Q,\quad
 R=\sum_i\delta_i,\quad G=\sum_i g_i,\quad
 H=\sum_i(-q_i)_+,\quad S=\sum_i(q_i-1)_+ .
\]
Denote by $A_0$ the number of launches, equivalently the number
of tall runs. Let $D_0$ count the positions with $q\le0$.
For $q>0$ there are four disjoint possibilities, with counts
\[
 \begin{array}{ll}
 B:\ m>d+r, & U:\ d+1\le m<d+r,\\
 I:\ m=d+r,\ r\ge2, & J_0:\ m=d+1,\ r=1 .
 \end{array}
\]
In particular $Q=B+U+I+J_0+S-H$. A $J_0$ move ends a run.

\begin{lemma}\label{even:lem:charge}
For $d\ge2$ one has
\[
 H\ge G\ge R,\qquad S+B\le R,\quad S+U\le R,\quad
 B+I\le R,\quad I\le B,\quad J_0\le A_0,\quad D_0\ge G+A_0 .
\]
\end{lemma}
\begin{proof}
At a short input with $L\ge2$ the age formula of
Lemma~\ref{even:lem:age} has $c-1$ positive terms.
As $g\le(d-c)_+$, every unit of gain can be assigned to a missing
term among ages $1,\ldots,d-1$. For each index $i$ this can happen
at most $(-q_i)_+$ times, counting ages even when several correspond
to the same position modulo $P$. If $L=1$ there is no gain.
Thus $H\ge G$. Periodicity gives $G-R$ equal to the total decrease
of excess on short moves.

Summing \eqref{even:eq:counts} over the full tall runs gives the
bounds on $S+B$, $S+U$, $B+I$, $I$ and $J_0$.

Finally use the potential $f=(d+1-\ell)_+$. On a tall move it drops
by at most one, and a drop requires $\ell\le d$, hence $q\le0$.
On a short move $\ell'=c+1$. If $\ell\le d$, then
$f'-f=\ell-c-1\ge g-1$. For $\ell\ge d+1$ one has $f'\ge g$.
Every short input has $q\le0$. Summing the inequalities gives
$D_0\ge G+\#\{\text{short inputs with }\ell\ge d+1\}\ge G+A_0$.
\end{proof}

\begin{theorem}[The half bound]\label{even:th:half}
Every cycle at $d\ge2$ satisfies
\begin{equation}\label{even:eq:half}
 \overline q\le\tfrac12,\qquad
 B\le\beta,\quad H\le2\beta,\quad 0\le P-2J_0\le5\beta .
\end{equation}
\end{theorem}
\begin{proof}
Using Lemma~\ref{even:lem:charge} we get
\begin{align}
 \beta&=D_0-(U+I+B+J_0)+2(H-S)\notag\\
 &\ge (A_0-J_0)+(R-I-B)+(R-S)+(R-S-U)\notag\\
 &\hspace{23mm}{}+3(G-R)+2(H-G).\label{even:eq:decomp}
\end{align}
All terms on the right are nonnegative. Since $R-S\ge B$, the
right side is at least $B$ and at least $R-I+2(H-R)\ge H/2$,
using $2I\le R$. Also $Q\le J_0+B+I\le J_0+R$.
Each $J_0$ and its short successor form a disjoint pair, so
$0\le P-2J_0\le\beta+2R\le5\beta$.
\end{proof}
\Needspace{9\baselineskip}
\subsection{The deck size and the even threshold}\label{even:sec:deck}
\begin{theorem}[Mean excess and deck size]\label{even:th:deck}
Uniformly for cycles with $E_*\ge T_{d-1}$ as $d\to\infty$,
\begin{align}
 \overline E&=\frac{d^2}{2}-\frac{d\beta}{2P}
                  +O\left(\frac{\sqrt d\,\beta}{P}\right),\label{even:eq:avE}\\
 n&=\frac{d^2}{2}+2d+2-\frac{d\beta}{2P}
                  +O\left(\frac{\sqrt d\,\beta}{P}\right).\label{even:eq:nav}
\end{align}
For all sufficiently large $d$, equality $n=d^2/2+2d+2$ is possible
in this class only for even $d$ and the two-cycle of Section~\ref{even:sec:prelim}.
\end{theorem}
\begin{proof}
By the proof of Theorem~\ref{even:th:high}, choose $h=O(\sqrt d)$
bounding the gaps between marked times, $|q|$, $|L-d|$ and
$|\ell-d|$. For the length use $\ell\ge m$, the bound $d+3$ just
after a short move, and the increase of one per tall move.
Consider the formal sum
\[
 W_t=\sum_{j\ge1}(d-j+q_{t-j})_+ .
\]
It equals $E_t$ at marked and short inputs by Lemma~\ref{even:lem:age}.
When we sum over the period, the insertion of size $w_i$ contributes $T_{w_i}$
to that sum. Thus
\[
 \overline W=T_{d-1}+\frac{dQ}{P}+
             \frac{1}{2P}\sum_i q_i(q_i-1)
           =\frac{d^2}{2}-\frac{d\beta}{2P}
             +O\left(\frac{h\beta}{P}\right),
\]
since the last sum is at most $(h+1)(S+H)$ and $S+H\le4\beta$.

Call a pair regular if it consists of a $J_0$ move immediately
preceded by a short move, with $\ell=d+1$ at the $J_0$ move,
and its short successor. At these two inputs $(L,\ell)$ is
$(d+2,d+1)$ and $(d+1,d+2)$ respectively, so that
$W=E$ and $z:=L+\ell-2d-2=1$ throughout the pair.
A $J_0$ later in a run has a tall predecessor outside all $J_0$ and
short-successor pairs. The number of such moves is at most $P-2J_0$.
A $J_0$ starting a run needs $\ell\ge d+1$. If $\ell>d+1$, the
launching short move has $c>d$, costing at least one unit of
short decrease. There are at most $G-R$ of these.
By \eqref{even:eq:half}, the set $\mathcal X$ outside regular pairs has
size $O(\beta)$. In particular $\overline z=1+O(h\beta/P)$.

To compare $E$ and $W$ on $\mathcal X$, write
\[
 W_{i+1}-W_i=q_i-\psi_i,\qquad
 \psi_i=\#\{j\ge1:d-j+q_{i-j}\ge1\}-(d-1).
\]
This $\psi_i$ agrees with \eqref{even:eq:missing} by counting the
gains and losses of positive rows relative to $q=0$.
There are nonnegative sequences $\alpha_i,\xi_i$ with
$|q_i|\le1+\alpha_i$, $|\psi_i|\le1+\xi_i$ and
$\sum_i \alpha_i=\sum_i \xi_i=S+H$. Take
$\alpha_i=(-q_i)_++(q_i-1)_+$. Against the baseline $q=0$, an index with
$q>0$ adds one at ages $d,\ldots,d+q-1$, and one with $q<0$ removes
one at ages $d+q,\ldots,d-1$. Count all these changes at the receiving
index in $\xi_i$ except additions at age $d$, of which there is at most
one per index.

For $t\in\mathcal X$ take the latest marked time $s\le t$.
Then $E_s=W_s$, $|E_t-E_s|=O(h)$ by the bounds on $L,\ell$, and
\[
 |W_t-W_s|\le 2h+\sum_{s\le i<t}(\alpha_i+\xi_i).
\]
Summing over these $t$ counts each index at most $h$ times, with
multiplicity on the periodic extension. Thus
$\sum_t|E_t-W_t|=O(h\beta)$. This proves \eqref{even:eq:avE}.
Since $n=E_t+2d+1+z_t$, it gives \eqref{even:eq:nav} as well.

For large $d$ the main deficit in \eqref{even:eq:nav} dominates the error
unless $\beta=0$. In that case every position belongs to a regular
pair and $q$ alternates between one and zero, since $H=0$.
Integrality forces even $d$. The two interior partitions are fixed by
Lemma~\ref{even:lem:age} and each $L,\ell$ is fixed too, giving uniqueness.
The cycle of Section~\ref{even:sec:prelim} realizes equality.
\end{proof}

\begin{corollary}[Stabilization at even cutoffs]\label{even:cor:main}
For all sufficiently large $d$,
\begin{equation}\label{even:eq:cut}
 n_1(d)\le\left\lfloor\frac{d^2}{2}\right\rfloor+2d+3,
 \qquad
 n_1(d)=\frac{d^2}{2}+2d+3\quad(d\text{ even}).
\end{equation}
In particular, for $\Delta_d=(n_1(d)-T_{d+1})/d$,
\[
 \limsup_{d\to\infty}\Delta_d
 =\lim_{k\to\infty}\Delta_{2k}=\frac12,\qquad
 E_{\max}(d)\le\frac{d^2}{2}+O(\sqrt d).
\]
\end{corollary}
\begin{proof}
If the bound failed, $n=n_1(d)-1$ would exceed $d^2/2+2d+2$.
By the proof of \cite[Theorem~5.14]{I}, every limiting orbit already
occurs on this deck with its cyclic order of cores unchanged. Failure
of stabilization therefore gives an additional orbit with peak at least
$T_{d-1}-d$.
By \cite[Lemma~5.13]{I} one has $n\le E_*+2d+O(1)$ there, hence
$E_*\ge T_{d-1}$ for sufficiently large $d$. This contradicts
\eqref{even:eq:nav}. The even lower bound follows from \cite[Corollary~5.8]{I}.
Subtract $T_{d+1}$ and divide by $d$ to obtain the limits.
The last assertion follows from Theorems~\ref{even:th:high}
and~\ref{even:th:half}.
\end{proof}

\noindent\textit{Remark.}
The proof gives no explicit cutoff beyond which the equality
in~\eqref{even:eq:cut} holds for every even~$d$. By
\cite[Table~1]{I}, it holds for $d=4,6,8$ but fails at $d=2$ and $d=10$.
The respective thresholds are $8$ and $74$, whereas the formula gives
$9$ and $73$.

\section{Cycle identities and the cost of irregular moves}\label{gap:base}

\subsection{Incoming and outgoing counts}
We now turn to Question~1. We shall compare cycles at different cutoffs
and use a signed count at each cut of the periodic sequence.
Recall that a cycle is \emph{high} if $E_*\ge T_{d-1}$.
On the periodic extension with period $P$ in individual moves, set
\[
 x_i=L_i-d-1,\quad y_i=\ell_i-d-1,\quad r_i=(x_i)_+,\quad
 u_i=m_i-d,\quad q_i=\min(x_i,u_i),\quad
 \overline q=\frac1P\sum_{i=0}^{P-1} q_i ,
\]
where $v_+=\max(v,0)$. Call $y_i$ the height, $r_i$ the level and
$q_i$ the displacement. For $L_i\ge2$ this is the earlier
$w_i-d+1$. At $L_i=1$ the convention here is $q_i=-d$.
The two conventions agree throughout high cycles for large $d$
by Theorem~\ref{even:th:high}. Define the output $f_i$, the input
$p_i$ and the mean $\mu$ by
\begin{align*}
 f_i&=\#\{j\le i:j+q_j>i\}-\#\{j>i:j+q_j\le i\},\\
 p_i&=f_{i-d},\qquad \mu=\overline q=\overline f=\overline p .
\end{align*}
A bar denotes the average over a period. We call $j$ a positive or
negative donor according to the sign of $q_j$. Its interval consists
of the integer sites between $j$ and $j+q_j$, including the left
endpoint and excluding the right. Each displacement contributes
its signed length to the sum of the outputs. Since
$f_i-f_{i-1}=1-\#\{j:j+q_j=i\}$, both counts increase by at most
one in a step. A positive displacement cannot cover a short input
since $q_i\le x_i$ and $x$ drops by at most one per move. Hence
$f_i\le0$ at every short input. Write $a=\max_i(-p_i)_+$ for the
\emph{depth} of the cycle.

Until we discuss lifting, the cycle identities below are used
for high cycles with $d$ sufficiently large. In this range $p_i$
is the $\psi_i$ of~\eqref{even:eq:missing}, since all negative
displacements have length less than $d$. Put
\[
 \Gamma=P(1-2\mu),\qquad
 N=\sum_{i=0}^{P-1}(-q_i)_+,\qquad S=\sum_{i=0}^{P-1}(q_i-1)_+.
\]
Here $\Gamma$ is the earlier $\beta$. We will use
Theorems~\ref{even:th:high} and~\ref{even:th:half} and
\eqref{even:eq:decomp} in the form
\begin{equation}\label{gap:eq:given}
 S\le N\le 2\Gamma,\qquad E_*=T_{d-1}+d\mu+O(\sqrt d),
 \qquad |x_i|+|y_i|+|q_i|=O(\sqrt d).
\end{equation}
The bounds are independent of $P$. A tall run has length
$O(\sqrt d)$ since the height increases by one at each tall move.
Heights increase by at most one at any move.

\Needspace{8\baselineskip}
\begin{lemma}\label{gap:lem:cuts}
For all sufficiently large $d$ and every high cycle, we have the
following formulas. At every move
$x_{i+1}=\max(x_i,u_i)-1$. At a short input $u_i=y_i+1$ and
$y_{i+1}=p_i$. At a launch $x_i=0$. At a tall input
$y_{i+1}=y_i+1$, and in global indices
\begin{equation}\label{gap:eq:run}
 K_j=r_j+\max\{t<j:r_t\le r_j\},\qquad u_j=j-K_j+p_{K_j}.
\end{equation}
Within each run of tall inputs, the indices $K_j$ permute its
sites. If $s<v$ are consecutive short inputs, then
\[
 y_v=p_s+v-s-1,\qquad v-s-1=(y_s)_++\sum_{s<j<v}(u_j-r_j)_+.
\]
Set
\begin{align*}
 R_i&=\sum_{k<i}(k+q_k-i)_++\sum_{k\ge i}(i-k-q_k)_+,\\
 U_i&=n-2d-1-T_{d-1}-\sum_{i-d\le k<i}f_k,\qquad
 H_i=U_i-R_i .
\end{align*}
The age formula gives $H_i\ge x_i+y_i$ with equality at short
inputs and at their immediate successors. Also
$U_{i+1}-U_i=p_i-f_i$.
At each short input one has
\begin{equation}\label{gap:eq:unclip}
 U_i=\max(y_i,-1)+\sum_{w>i}(i-w-u_w)_+ .
\end{equation}
\end{lemma}
\begin{proof}
The leader after a move has size $\max(L_i-1,m_i)$, proving
the first recursion. At a launch the preceding move either is
tall or starts at a short input where $y\ge0$. In both cases
$x_i\ge0$, hence $x_i=0$. The duration formula follows by
summing the recursion for the level after the launch.

By the age formula of Lemma~\ref{even:lem:age} the interior
sum at input $i$ is at least
\[
                V_i=\sum_{j\ge1}(d-j+q_{i-j})_+ .
\]
Each row decreases by at most one per step. At a short input
or its immediate successor the rows are exactly these positive
terms. For $1\le a=O(\sqrt d)$ the number
of rows there of size at least $a$ is $d-a+p_{i+a-1}$. Indeed
the difference from the unshifted count $d-a$ consists of the
positive and negative crossings of the cut $i+a-1-d$. The possible
donors all precede $i$ by~\eqref{gap:eq:given}. At a short input the
nonsingletons, including the leader, thus number $d+p_i$. This
proves the reset and hence the return height formula.

For~\eqref{gap:eq:run} take local tall indices $1,\ldots,T$ after
a launch at zero. Lemma~\ref{even:lem:perm} gives the permutation
property and shows that a pile present at the first tall input
qualifies at $j$ exactly when its initial size is at least $K_j+1$.
There are $1+d-K_j+p_{K_j}$ such piles by the row count above.
All $j-1$ subsequent births qualify, since $T=O(\sqrt d)$ and
$m_i\ge d+q_i$. This proves equality in the selection formula.

Moreover
\[
 R_{i+1}-R_i=q_i-f_i,\qquad
 V_i=T_{d-1}+\sum_{i-d\le j<i}q_j+R_{i-d}.
\]
Moving the cut one place eliminates one unit of area
for each positive interval crossing it and adds one for each
negative interval. The donor at the cut itself accounts for
the additional $q_i$ in the first identity. In the second,
the two parts of $R_{i-d}$ count older rows and truncations
of negative terms, respectively. These identities give
$H_i=n-2d-1-V_i$, and $E_i=n-2d-1-x_i-y_i$ yields the
stated comparison.

To obtain the short-cut identity, use the multiset identity
\[
 \{j+q_j,j+1+x_{j+1}\}=\{j+x_j,j+u_j\}.
\]
Apply $v\mapsto(i-v)_+$ and sum over $j\ge i$. The terms in
$x$ telescope. There is no positive crossing from the left
at this short cut, $H_i=x_i+y_i$, $x_i\le0$, and
$u_i=y_i+1$. This proves \eqref{gap:eq:unclip}.
\end{proof}

Choose a periodic primitive $Z$ with $Z_{i+1}-Z_i=f_i-\mu$.
We shall use the intercept $J$ and the translation formula
\begin{equation}\label{gap:eq:J}
 J=\overline U=n-T_{d+1}-d\mu,\qquad Z_{i-d}-Z_i=U_i-J.
\end{equation}
Both follow directly from the definition of $U_i$. We shall also
use a two-step implication. If $A(i)$ means that $i$ is short with $y_i\le1$, then
\[
                 A(i-d),\ A(i)\ \Longrightarrow\ A(i+2).
\]
Indeed $p_i\le0$ and $p_{i+1}\le1$. If $i$ is a nonlaunch, then $i+1$ is short with
height $p_i\le0$, so $i+2$ is short with height $p_{i+1}\le1$. A launch makes one tall move at
level one with $u_{i+1}=p_{i+1}$ and then returns to height at
most one.

\subsection{Counting irregular moves}
A pulse starts at a short input of height one with
$p=f=q=01$ over two moves and returns to a short
input of height one. It covers its two sites. Such pairs are
disjoint and $U=1$ at their starts. Indeed the positive
unit on the second move is the only one that can cover its site.
No later negative interval reaches it, so $R=0$ at the start. Put
\begin{align*}
 W_i={}&\ind_{\{i\text{ outside pulses}\}}
       +(-f_i)_++(f_i-1)_++(-q_i)_++(-p_i)_+\\
    &+\sum_{h\ge2}h\,\ind_{\{i\text{ in a tall run of length }h\}} .
\end{align*}

\Needspace{6\baselineskip}
\begin{lemma}\label{gap:lem:weight}
The total weight in one period is at most $3000\Gamma$.
If $q_w=-v<0$ then
$\sum_{i=w-3v}^{w+3v}W_i\ge v^2/100$.
\end{lemma}
\begin{proof}
The regular pairs in the proof of Theorem~\ref{even:th:deck}
have states $(x,y)=(1,0),(0,1)$. We record an explicit count.
The $J_0$ tall inputs with $u=r=1$ each form a disjoint pair
with their short successor. By~\eqref{even:eq:half},
$P-2J_0\le5\Gamma$. A member of this class occurring after
another tall input has a predecessor outside all these pairs,
so there are at most $5\Gamma$ such members. A first tall input
of this class with $\ell>d+1$ costs at least one unit of short
decrease at its launch. By~\eqref{even:eq:decomp} the total
short decrease is at most $\Gamma/3$. Thus at most
$5\Gamma+2(5\Gamma+\Gamma/3)\le16\Gamma$ sites are outside
the regular pairs.

Call $i$ clean if $i-1,i,i+1$ belong to regular pairs
and $R_i=R_{i+1}=0$. At most $56\Gamma$ sites are unclean,
since at most $N+S$ cuts have $R_i>0$. At clean sites
$q_i=f_i=p_i$ by the cut identities. Indeed
$R_{i+1}-R_i=q_i-f_i$ and $U_i=U_{i+1}=1$ by the age
formula at short inputs and their immediate successors.
Three consecutive clean sites beginning at a short input give
a pulse. It follows that at most $280\Gamma$ sites are outside
pulses, by testing the five sites centered at each position.

Each negative donor contributes its length to the count before
cancellation, and a positive donor contributes at most one
unit at its own site. Thus the sums of $(-f)_+$ and
$(f-1)_+$ are bounded by $N$ and $S$, respectively.
The same applies to the shifted counts $p$.

For a launch of height $y\ge3$ at $s$, the first
$\lfloor y/2\rfloor$ tall positions give, by the round formula,
\[
 (-q_{s+j})_++(p_{K_{s+j}}-1)_+\ge y-2j .
\]
Indeed $K_{s+j}\ge s+y-j+1$. The sum of the right sides is
at least $y^2/10$, and the indices used within each sum are
distinct over all rounds modulo $P$. A launch of height two
has a nonregular first tall site. Hence the sum of squared
launch heights at least two is at most $104\Gamma$.

There are at most $16\Gamma$ tall runs of length $T\ge2$,
by their second tall sites. Put $g=-p_s$ at the launch.
The next short height is $Y=T-g$. If $g\le T/2$, charge
$T^2\le4Y^2$ to the next launch, allowing four per run
when $Y=1$. Otherwise $q_{s+j}\le j-g$ by the length bound
$m\le\ell$, so $\sum_{j=1}^T(g-j)_+\ge T^2/9$ is charged to
the negative displacements. These estimates give
$\sum_{T\ge2}T^2\le(416+64+18)\Gamma$, proving the total
weight bound with room to spare.

For the local assertion $v\le100$ is covered by the donor
itself. For larger $v$, a short donor has $y_w\le1-v$.
Indeed $q_w=\min(x_w,y_w+1)$, and if $x_w=-v$ the preceding
input was short with height at most $-v$.
Heights increase by at most one, so the next $\lfloor v/4\rfloor$
sites have $q\le y+1\le-v/2$. For a tall donor in a run
of length $T\ge v/4$, at least $\lfloor v/4\rfloor$ sites of
the run lie within distance $v$ and each has weight $T$.
Otherwise the round formula gives $p_{K_w}\le-3v/4$
within $v/4$ sites of $w$. The next $\lfloor v/4\rfloor$
incoming counts remain at most $-v/2$. This proves the claim.
\end{proof}

\subsection{Monotonicity of past maxima}
For a periodic quantity $V_i$ write $V_l(k)=V_{k+ld}$, allowing
all integer rows $l$ and columns $k$. The input on row $l$ is
the output on row $l-1$. Define
\[
 G_l(k)=Z_{k+ld}+\mu k+(1-J)l.
\]
By~\eqref{gap:eq:J} its increments satisfy
\begin{equation}\label{gap:eq:past}
 G_l(k+1)-G_l(k)=f_l(k),\qquad G_l(k)-G_{l-1}(k)=1-U_l(k).
\end{equation}

\Needspace{8\baselineskip}
\begin{proposition}\label{gap:J}
For a high cycle at sufficiently large $d$ with $\mu>0$,
the maxima $M_l(k)=\max_{j\le k}G_l(j)$ exist and satisfy
$M_l(k)\le M_{l-1}(k)$. In particular $J\ge1$, with strict
inequality if $d$ is odd.
\end{proposition}
\begin{proof}
Existence follows from $G_l(k+P)=G_l(k)+P\mu$.
At the earliest maximizing $j$ the output at $j-1$ is positive.
A donor of a positive displacement is tall with nonnegative
height, and every site covered by it is tall. Thus at $j$ we
have $x\ge0$ and $y\ge1$, so $U_l(j)\ge1$. Equation~\eqref{gap:eq:past}
gives $M_l(k)\le M_{l-1}(k)$.
The difference $M_l-G_l$ is a horizontal translate of
$M_0-G_0$ and is periodic. Averaging $M_{l-1}-M_l$ therefore
gives $J-1\ge0$.

Suppose $J=1$. Then all rows have the same past maxima.
Choose a column $k$ where these increase strictly, which exists
by positive drift. Every row attains its maximum at $k$, hence
$U_l(k)=1$ by~\eqref{gap:eq:past}. The preceding positive output
forces $x=0,y=1$ there. Thus $A$ holds in this whole column.
By the two-step implication, it holds in every column $k+2j$,
$j\ge0$. For odd $d$ these columns visit every residue modulo
$d$, hence every time on the periodic extension. This excludes
tall inputs, contrary to $\mu>0$.
\end{proof}

\section{Lower bounds on the odd subsequence}\label{gap:oddconstruction}

\subsection{Periods three and five}
We recall the two odd-period constructions of
\cite[Theorems~4.4 and~5.12]{I}. For $d$ divisible by three
take $L=d+3$, $\ell=d+1$ and interior rows
$d-t+\ind_{\{t\equiv2\pmod3\}}$ for $1\le t<d$. The selected
counts are $d,d+1,d+3$ and the displacements are $0,1,0$.
For $d$ divisible by five take $L=d+4$, $\ell=d$ and interior
rows $d-t+z_t$ for $1\le t<d$, where $z_t$ repeats the word
$(0,1,1,1,-1)$ starting at $t=1$. The selected counts are
$d-1,d+1,d+2,d+1,d+4$, giving displacements $-1,1,1,1,0$.
Each cycle has one short input. Padding its core to compute
$F_d$ gives a smaller returning excess in the ranges below.
Thus
\begin{equation}\label{gap:eq:35}
\begin{aligned}
 \Em(d)&\ge T_{d-1}+d/3,& n_1(d)&\ge T_{d+1}+d/3+3
 &&(3\mid d,\ d\ge6),\\
 \Em(d)&\ge T_{d-1}+2d/5+1,& n_1(d)&\ge T_{d+1}+2d/5+4
 &&(5\mid d,\ d\ge5).
\end{aligned}
\end{equation}

\subsection{A construction for all sufficiently large odd cutoffs}
The next construction also applies when $d$ is coprime to both
three and five. Its period can grow with $d$.

\Needspace{7\baselineskip}
\begin{theorem}\label{gap:thm:oddbound}
For nonnegative integers $k,h$ with $k+h>0$, set
\[
 d=10k+6h+3,\qquad n=T_{d-1}+2d+3+k .
\]
There is a cycle on $n$ cards with peak and least period in
individual moves given by
\[
 E_*=T_{d-1}+k+1+\ind_{\{h>0\}},\qquad
 P=\begin{cases}10&h=0,\\2d+4&h>0.\end{cases}
\]
The short core transitions on this cycle do not all agree with
$F_d$. In particular $n_1(d)\ge T_{d+1}+k+3$.
\end{theorem}

\begin{proof}
We verify the construction directly, including at small cutoffs.
All its inputs have $L\ge2$. Each move inserts an interior row of
size $d-1+q$ and decrements the old rows of size at least
$\max(1,r)$, discarding zeros.

\medskip\noindent
\textit{A prescribed sequence of insertions.}
Use concatenation of words and let powers denote repetition. Set
\[
 A=(0,0,1),\quad D=(0,-1,1),\quad B=(-1,0,1),\quad
 S=A\,0^4D,\quad W=B\,A\,0^4.
\]
Our target word of $q$ values in chronological order is
\begin{equation}\label{gap:eq:oddword}
           S^k A\,0^{6h+4} D\, S^k D^{2h}.
\end{equation}
It has length $P_0=2d+4$. Extend it periodically, starting at
index zero. At every integer $i$ form the multiset
\[
 \mathcal R_i=\{d-j+q_{i-j}:1\le j\le d,\ d-j+q_{i-j}>0\}.
\]
Let $f_i=\ind_{\{q_i=1\}}-\ind_{\{q_{i+1}=-1\}}$
and $p_i=f_{i-d}$. For $a=1,2$ direct counting gives
\begin{equation}\label{gap:eq:twoheights}
 \#\{v\in\mathcal R_i:v\ge a\}
          =d-a+p_{i+a-1}.
\end{equation}
Indeed, relative to the baseline $d-j$, position $d-a+1$
may add one qualifying row and position $d-a$ may remove one.
Decrementing every positive entry of $\mathcal R_i$, discarding
zeros, and inserting $d-1+q_i$ gives $\mathcal R_{i+1}$.

In the $f$ word each $D$ is replaced by $B$ and all other
symbols are unchanged. Rotating its last $d$ symbols
$B(A\,0^4B)^k B^{2h}$ to the front therefore gives
\begin{equation}\label{gap:eq:oddpsi}
             p=W^k B^{2h+1} A\,0^4 W^k 0^{6h}.
\end{equation}
Take an initial short state with $L=d+1$, $y=2$ and interior
$\mathcal R_0$. By \eqref{gap:eq:twoheights} it has $d-2$ interior
rows, each at most $d$, so it exists with four singleton piles.
The last $d$ letters of \eqref{gap:eq:oddword} are $D S^kD^{2h}$.
Their sum is $k$ and their first letter is zero, so the interior
has sum $T_{d-1}+k$. This gives the stated $n$.

\medskip\noindent
\textit{Verification of the word.}
The following blocks start and end at $L=d+1$. Each row of
the table takes the indicated segment of $p$ as input and
produces the displayed $q$ segment. The level list gives $r$
at each move, excluding the terminal state.
\[
\begin{array}{c|c|c|c|c|c}
 \text{block}& y_{\rm in}& p &r&q& y_{\rm out}\\ \hline
 U&2&B&(0,2,1)& A &1\\
 V&1&(0,0)&(0,1)&(0,0)&1\\
 X&1&(1,0)&(0,1)&(0,0)&2\\
 Y&2&(0,0,0)&(0,2,1)&D&2\\
 Z&1&B&(0,1,0)&(0,0,0)&1
\end{array}
\]
To check the table, assume the initial interior is $\mathcal R_i$.
A short move with $L=d+1$ and $y\ge0$ inserts $q=0$, sends
$r$ to $y$ and sends $y$ to $p_i$, since the nonsingleton
count is $d+p_i$. A tall move increases $y$ by one.
At level one the selection count is $d+p_i$ whenever the
current interior is $\mathcal R_i$. For a block beginning at $i$
with $y=2$, the first tall move has level two and selects
$d-1+p_{i+2}$ by \eqref{gap:eq:twoheights}. It leaves all
previously positive interior rows positive, so at the next
level-one move the selection count is $d+1+p_{i+1}$.
In each block the tall selections are at most $d+r$, hence the
level drops by one. The sole discrepancy with decrementing every
positive row is that the level-two move skips rows of size one.
These disappear at the immediately following level-one move.
Thus the terminal interior is exactly the prescribed multiset,
and the table is justified by induction.

The chronological sequence of blocks is
\[
               (UVXY)^k\,U Z^{2h}VXY\,(UVXY)^k\,Y^{2h}.
\]
Its input word is \eqref{gap:eq:oddpsi}, its displacement word is
\eqref{gap:eq:oddword}, and it returns to height two and interior
$\mathcal R_0$. The peak follows from the table.
Block $U$ increases excess by one, $X$ decreases it by one,
and $V,Y$ leave it unchanged. Within each $Z$ the excess
rises by one and then falls back. For $h>0$ the $q$ word
has a unique longest zero run and hence least period $P_0$.
When $h=0$ the blocks repeat every ten positions, with the
same height and interior after ten moves. Exactly one negative
letter occurs in each copy of $S$, so the least period is ten.

\medskip\noindent
\textit{The stabilization threshold.}
The initial $U$ starts at a short core with $d-1$ nonsingletons
and no twos. The latter follows since the first level-two move
selects all $d$ piles. The actual next short state has excess
one greater than the starting excess. In computing $F_d$ pad
the same core to length $2d$, as in \cite[Lemma~5.5]{I}. The short gain
is again one, and the new state has $d$ nonsingletons including
piles of sizes $2d$ and $d$. At the next two moves the thresholds
are $d$ and $d-1$. Both large piles qualify and the selected
counts are at most $d$ and $d+1$, respectively. Each move
adds one nonsingleton without losing any. Until the first
threshold two the nonsingleton count cannot decrease.
At that threshold the $d+2$ or more selected piles force a
strict loss of excess. Thus the next short core differs from
the actual one, since removing singletons preserves excess.
Stabilization fails at $n$, as claimed.
\end{proof}

\Needspace{6\baselineskip}
\begin{corollary}\label{gap:cor:oddliminf}
For every odd $d\ge19$,
\[
 \Em(d)\ge T_{d-1}+\frac{d-7}{10},
 \qquad
 \Delta_d=\frac{n_1(d)-T_{d+1}}d\ge
                  \frac1{10}+\frac{3}{10d}.
\]
In particular both $\liminf_{d\to\infty}\Delta_d$ and
$\liminf_{d\to\infty}(\Em(d)-T_{d-1})/d$
are at least $1/10$.
\end{corollary}
\begin{proof}
Choose $0\le h\le4$ with $d-3-6h$ divisible by ten.
The difference is at least $-8$ and hence nonnegative.
Apply Theorem~\ref{gap:thm:oddbound} with $k=(d-3-6h)/10$.
Indeed $k+3\ge(d+3)/10$ and
$k+1+\ind_{\{h>0\}}\ge(d-7)/10$.
For even cutoffs the two-cycle and Corollary~\ref{even:cor:main}
give the stronger asymptotic lower bound $1/2$.
\end{proof}

\section{A linear gap from complete strings of pulses}
\label{gap:linear}

\Needspace{7\baselineskip}
\begin{theorem}\label{gap:th:linear}
For every high cycle and every sufficiently large odd $d$,
\[
                         \mu\le\tfrac12-10^{-16}.
\]
\end{theorem}
\begin{proof}
Suppose $\mu>0$. We continue to use unrestricted integer
coordinates $(k,l)$ with time $k+ld$, writing $W_l(k)$ for
the weight there. Set
\[
 \eta=10^{-10},\qquad \rho=1/2000,\qquad\beta_0=1/200 .
\]
The proof uses maximal vertical strings of pulse starts.
If the weights are sparse near a string, the loss of its pulse
at the terminal row forces $U$ there to fall from one to zero.
Monotonicity of the past maxima then bounds how many such
strings can occur. We first isolate the strings with sparse
weights.

\medskip\noindent
\textit{A covering argument.}
Mark every site belonging to an axis-parallel lattice square
of average weight at least $\eta$. The proportion of marked
sites is at most $9\overline W/\eta$, where
$\overline W\le3000\Gamma/P$ by Lemma~\ref{gap:lem:weight}.
Indeed, first bound the side lengths by $N_0$. For all
witnessing squares meeting a large box, greedily take disjoint
ones in decreasing order of side length. Their triple
expansions cover every marked site in the box for this bound
$N_0$. The sum of their original areas is at most $1/\eta$
times the weight of the box enlarged by $N_0$ on each side.
Let the box grow and then let $N_0\to\infty$.
The weights and marks are periodic with period $P$ in each
coordinate.

In each column take maximal strings of consecutive rows having
a pulse start in that column. They are finite. Indeed a permanent
pulse would give $A$ in that whole column. The two-row implication
then gives $A$ in every column obtained by repeatedly advancing
two places. As $d$ is odd, this covers all times and contradicts
the existence of tall inputs.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{A string containing an unmarked site.}
Translate coordinates so that the string occupies column zero
in rows $0,\ldots,L-1$, with the pulse failing in row $L$.
Here $L$ denotes the length of the string. If at least one site
in this string is unmarked, then
\begin{equation}\label{gap:eq:boxcharge}
 \sum_{0\le l,k\le L} W_l(k)<\eta(L+1)^2 .
\end{equation}
The terminal site at column zero in row $L$ is outside pulses.
Its incoming count is zero, so it cannot be the second site of
a pulse. Thus $L\ge10^5$.

In rows $0$ through $L$, every tall run meeting $[0,L]$ has
length less than $\rho L$. Also every negative donor $q_w=-v$
whose interval $[w-v,w]$ meets $[0,L]$ has $v<\rho L$.
Otherwise for length $v\ge\rho L$ there is weight at least
$v^2/100$ within a square containing the unmarked site of side
at most $L+10v\le2010v$, by Lemma~\ref{gap:lem:weight} or the
weight of the tall run itself. Indeed the horizontal interval
$[w-3v,w+3v]$ is contained in $[-3v,L+4v]$ when
$[w-v,w]$ meets $[0,L]$, and the tall-run case uses a shorter
interval. The average would exceed $\eta$.

Put $\omega_l=\sum_{k=0}^L W_l(k)$. By \eqref{gap:eq:boxcharge}
there exist rows $r\in[0,L/4]$ and
$s\in[(1-\beta_0)L,L-1]$ such that
\[
                         \omega_r,\omega_s\le2\cdot10^{-7} L .
\]

\Needspace{4\baselineskip}
\medskip\noindent
\textit{An interval of height-one pairs.}
We claim that for some even $e\in[L/2,3L/4]$, row $s$ on
$[0,e)$ consists of height-one rounds of length two with
$q=f=00$ or $01$. At most $\omega_s$ of these pairs have
word $00$. 
For $r\le l\le s$ and $0\le k\le b=2\lfloor L/2\rfloor$ put
\[
 F_l(k)=\sum_{0\le j<k}(f_l(j)-1/2).
\]
Deleting complete pulses shows $|F_l(k)|\le 2\omega_l+1$.
Since $U_l(0)=1$, telescoping horizontally gives
\begin{equation}\label{gap:eq:transfer}
          F_l(k)-F_{l-1}(k)=1-U_l(k)\qquad (r<l\le s).
\end{equation}
Starting at column zero, scan even columns $i=0,2,\ldots,b-2$,
keeping a suffix of rows with $A$ at $i$. If
$f_s(i+1)\le0$, discard the earliest retained row and
advance by two using the two-row implication. This step costs
one row and happens at most $\omega_s$ times, since $i$ is short
and cannot belong to a pulse in row $s$.

If $f_s(i+1)>0$, then in every retained row $i$ is a
height-one launch, $f_l(i),f_l(i+1)=0,1$ and
$U_l(i)=1$. Indeed a positive output after a short input with
$A$ requires the level-one move at $i+1$, with displacement
one and $u_{i+1}=p_{i+1}\ge1$. This traces positivity
backward to the earliest retained row. A negative donor cannot
reach either site, since it would cancel the sole positive unit
at $i+1$. Now $\xi=F_l(i)$ is common to all retained rows.

For $H_l^*(i)=\max_{i\le k\le b}F_l(k)$ we have, on consecutive
retained rows,
\begin{equation}\label{gap:eq:drop}
              H_l^*(i)\le\max\{\xi,H_{l-1}^*(i)-1\}.
\end{equation}
If $H_l^*(i)>\xi$, take the first maximizing $w$. Then
$w\ge i+2$ and $f_l(w-1)>0$. The positive donor was
tall with height at least zero and no short input intervened,
so $x_w\ge0$, $y_w\ge1$. If $U_l(w)=1$, then $x_w=0,y_w=1$,
and the preceding move was tall with height zero. Earlier tall
moves of that run have negative height. Thus
$f_l(w-2)\le0$, $f_l(w-1)\le1$, contradicting
first attainment since $F_l(w-2)\ge F_l(w)$. Hence $U_l(w)\ge2$,
giving \eqref{gap:eq:drop} by \eqref{gap:eq:transfer}.

At the start of a consecutive run of positive second outputs
in row $s$, let $r'$ be the earliest retained row. Discard
$\lceil H_{r'}^*(i)-\xi\rceil$ rows, then one more for comparison.
Every remaining row and its preceding row have maximum at most
$\xi$ on $[i,b]$. In the remaining rows $F_l(i+2)=\xi$, so
\eqref{gap:eq:transfer} gives $U_l(i+2)\le1$. The positive output
forces $x_{i+2}\ge0$ and $y_{i+2}\ge1$, hence $A$ holds there.
If the next pair also has positive second output the same
bound works, with the same comparison row and no further
discard.

The costs telescope. To see that the scan cannot exhaust
the rows it suffices to bound its total cost up to and including
the last requested discard. The first maximum is at most $2\omega_r+1$
by the bound on $F_r$ and the fixed pulse at column zero.
Every later starting maximum is at most the preceding $\xi$,
since the retained rows and horizontal intervals only shrink.
The last $\xi$ is at least $-2\omega_s-1$. There are at most $\omega_s+1$
positive runs. The unrounded drops cost at most $2\omega_r+2\omega_s+2$,
rounding and comparison at most $2(\omega_s+1)$, and the other pairs at
most $\omega_s$. Thus even including the last requested discard of a partial
scan, the cost is at most $2\omega_r+5\omega_s+4\le100(1+\omega_r+\omega_s)$.
This is less than $(s-r)/2$. Thus the last half of
the rows have $A$ throughout the even columns.

Choose even $e\in[L/2,3L/4]$ with $f_s(e+1)>0$,
possible by the bound on $\omega_s$. Tracing back gives
$U_l(e)=1$ and short height one at $e$ on those last rows.
On $[0,e)$ the positive output positions are nested decreasing,
each being a unit at a second site requiring a positive input
there. Since $F_l(e)$ is constant, the sizes of these sets lie
between $e/2+F_s(e)$ and $e/2$. There are at most $2\omega_s+1$
strict decreases. Hence three consecutive rows have the same
positive set. Otherwise the number of rows would be
at most $2(2\omega_s+2)$.

In the last two of these three rows a nonpositive height at a first site
cannot recover to one by $e$ without using a positive input
on a second site after a nonlaunch. Such a site would lose
its positive output. Thus every first site launches and has
incoming count zero, since the heights return to one after
one tall move. In the middle row the first outputs are therefore
zero, excluding negative displacements at the second sites.
This gives pure $00,01$ pairs in the middle row. All later
rows up to $s$ copy them from the fixed left pulse, with no
interference from beyond the right cut where $U_l(e)=1$
and $R_l(e)=0$. Indeed, the incoming zero at each first
site restores height one after the single tall move, which copies
the second input. The right cut excludes any cancellation by a later
negative donor. This proves the claim.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{Transport during the last rows.}
The short property $A$ at even columns persists on $[0,e)$
through row $L-1$, by induction first on the row and then on
the pair using the pulse at zero and the two-row implication.
All later positive outputs must be inherited on second sites.
Thus $f_l(k)\le f_s(k)$ on this rectangle. Write
\[
 D_l(i)=\sum_{0\le k<i}(f_s(k)-f_l(k)),
             \qquad s\le l<L,\quad 0\le i\le e .
\]
These functions are nonnegative and nondecreasing in $i$.
A pair covered by pulses in row $l$ contributes zero because
its first site is short, and a pulse cannot start at the
second site since the next first site is short as well.
All other contributions are bounded
by twice the weight of that pair. Thus
\begin{equation}\label{gap:eq:integrated}
 \sum_{l=s}^{L-1}D_l(e)\le 2\eta(L+1)^2 .
\end{equation}
At every even cut $i<e$,
\begin{equation}\label{gap:eq:acttransfer}
  D_l(i)-D_{l-1}(i)=U_l(i)-1\ge-2\qquad (s<l<L)
\end{equation}
by the same telescoping as in \eqref{gap:eq:transfer}, now using
$U_l(0)=1$ through row $L-1$, and \eqref{gap:eq:unclip}.

Let $\pi_0=2\lfloor L/8\rfloor$. We claim $D_{L-1}(\pi_0)=0$.
Otherwise take steps backward starting at this positive cut.
At a general step consider an even cut $i$ with $D_l(i)>0$, $s<l<L$.
If the sum in \eqref{gap:eq:unclip} is zero then
$D_l(i)\le D_{l-1}(i)$, so move back one row without changing
columns. Otherwise take the largest $w>i$ with $w+u_w<i$
and write $v=w-i$. If $2v\ge e-i$, stop at this row.
There is a negative displacement $q_w\le u_w<-v$ which
reaches the cut, and the remaining distance $e-i$ is at most
$2v$. Thus $e-i\le 2\rho L$.

If $2v<e-i$, put $z=i+2v$. It is another first site in
the interval. We claim
\begin{equation}\label{gap:eq:action}
           D_l(i)\le D_{l-1}(z)-(z-i)^2/8 .
\end{equation}
For $i<j\le w$ write
\[
                     u_j=j-K_j+p_j^{\,*},
              \qquad p_j^{\,*}:=p_{K_j}.
\]
Here $K_j$ is the preceding short index if $j$ is short,
and $K_j=j$ at a tall second site. The former identity
follows by counting length increases after the reset, and
the latter from the single tall move. Thus $i\le K_j\le j$
and the $K_j$ are distinct. Indeed between two consecutive
short inputs the tall move, if present, uses its own index,
and the ending short move uses the preceding short index.
Consequently
\[
 v+\sum_{j>i}(i-j-u_j)_+
      \le \sum_{k=i}^w(-p_k)_+
      \le D_{l-1}(w+1)-D_{l-1}(i).
\]
The extra $v$ on the left is saved at $j=w$, where
$i-w-u_w=-p_{K_w}-v-(w-K_w)>0$.
The final contributor satisfies
$p_{K_w}\le-v-1-(w-K_w)$. Since $p$ increases by
at most one, $p_{w+r}\le-v-1+r$ for $1\le r<v$.
These $v-1$ sites contribute at least $v(v-1)/2$
to $D_{l-1}(z)-D_{l-1}(w+1)$. As $y_i\le1$,
\eqref{gap:eq:acttransfer} and \eqref{gap:eq:unclip} prove
\eqref{gap:eq:action}.

We must stop before row $s$, where all deficits vanish.
Suppose $n$ backward steps lead to a stopping cut $\pi_0'$ in
row $L-1-n$. Cauchy--Schwarz and \eqref{gap:eq:action} show that
\[
 (\pi_0'-\pi_0)^2\le8n D_{L-1-n}(\pi_0')
       \le8\sum_{l=s}^{L-1}D_l(e)+8n(n+1).
\]
For the second inequality use \eqref{gap:eq:acttransfer} at the
\emph{fixed} cut $\pi_0'$ in each of the following $n$ rows.
The left side is at least $L^2/25$, since $e-\pi_0'\le2\rho L$.
The right side is at most $16\eta(L+1)^2+8\beta_0 L(\beta_0 L+1)$
by \eqref{gap:eq:integrated} and $n\le L-1-s\le\beta_0 L$.
This is a contradiction. Thus $f_{L-1}$ on $[0,\pi_0)$
agrees pointwise with $f_s$. The same dense word is the
incoming count in the terminal row.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{The terminal move.}
In row $L$, call a short height-one launch at an even column
an alignment. An alignment before $\pi_0$ forces alignment at all
later even columns up to $\pi_0$, by the incoming word. There
must be such an alignment before $\pi_0$. To see this, suppose
otherwise. An initial or final incomplete tall run costs at most
$2+\rho L$ sites each. Nonlaunches can pass at most one
positive pair before alignment because a positive second input
at a short move resets the next height to one. Misaligned
height-one launches can encounter at most one positive second
bit before reaching height two. Their other launch sites use
distinct blank pairs.

At heights $y\ge2$ the next short height $Y$ on a return
inside the interval satisfies $T\le Y\le T+1$, where $T\ge y$
is the tall duration. If $y=Y=2$, the launch and first tall
position both have incoming zero. Indeed $T=2$, the launch
has incoming zero, and the second tall position has $u=1+p_1$
in local coordinates and no loss. One of these two zeros uses
the second site of a distinct blank pair. There is at most
one transition from two to a higher height.

From height $y\ge3$, at the first visit $j\ge y$ to level one
we have $u_j=j-1+p_1$ by the round formula. This gives
$Y\ge T\ge2y-2\ge4y/3$. Hence the sum of terminal heights
over the complete rounds of this type is at most
$4(1+\rho L)$ by geometric growth. Their total length is
at most twice this. Allow $2(2+\rho L)$ for the two incomplete ends,
$2\omega_s+2$ each for the nonlaunch prefix and the misaligned height-one
launches, $3\omega_s$ for the returns from two to two, and $2+\rho L$ for
the possible transition from two to a higher height. Including the
geometric sum gives $\pi_0\le18+7\omega_s+11\rho L\le200(1+\rho L+\omega_s)$,
contrary to $\pi_0=2\lfloor L/8\rfloor$.
This proves the existence of an alignment.

If alignment starts at zero, the first pair remains a pulse.
Indeed the incoming pair is $01$ and no negative donor beyond
the aligned interval can reach it, since that would require
size at least $\pi_0-1$. This contradicts termination. Moreover
$p_L(-1)\ge0$, since the preceding row has a pulse with
$q=0$ at zero and no later negative donor reaches zero.
If $v$ is the first short input at or after zero and $a<0$
is the preceding short input, the bound on count increments gives
\[
             y_v=p_L(a)+v-a-1\ge v .
\]
For $v>0$ this precludes later alignment. A height of at least
two cannot decrease inside the interval, and a height-one
launch on a second site stays on second sites or reaches height
at least two. The same argument excludes height at least two
at zero. Thus $v=0$, $y_0=0$ in row $L$. The next input has
$x_1=y_1=0$ and alignment begins at two. No negative donor
can reach zero. Consequently \eqref{gap:eq:unclip} gives $U_L(0)=0$.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{Charging the entire string.}
Use the functions $G_l$ and their past maxima $M_l$ from
Proposition~\ref{gap:J} and increments~\eqref{gap:eq:past}.
Because $U_l(0)=1$ on the string and $U_L(0)=0$,
\[
             M_l(0)\ge M_L(0)\ge G_L(0)=G_l(0)+1
                          \qquad (0\le l<L).
\]
Thus every site of this string has positive $M_l-G_l$.
This difference is horizontally periodic and nonnegative, and takes integer values since horizontal increments are integral.
Each pulse beginning with a positive difference reduces it by
one over its two sites, and increases are at most $(-f)_+$.
Periodic summation bounds the proportion of such starts by
$N/P\le2\Gamma/P$.

Every pulse start is either marked or has positive difference.
Averaging over a $P$ by $P$ box, the fraction of starts
is at least $(1-280\Gamma/P)/2$ by
the proof of Lemma~\ref{gap:lem:weight}. We conclude
\[
              \frac12\le
       \left(142+\frac{9\cdot3000}{\eta}\right)\frac{\Gamma}{P}.
\]
Since $\Gamma/P=1-2\mu$ and $\eta=10^{-10}$, this implies
$\tfrac12-\mu\ge10^{-16}$.
\end{proof}

\Needspace{11\baselineskip}
\section{A uniform error term for the deck}
The next result allows the remaining question about limit
points to be stated in terms of means with a uniform error
in the deck size. It does not require a lower bound on
individual displacements.

\Needspace{7\baselineskip}
\begin{theorem}\label{gap:th:uniform}
For every sufficiently large cutoff and every high cycle with
$\mu>0$,
\[
 n=T_{d+1}+d\mu+O(1),\qquad
 \frac1P\sum_{i=0}^{P-1}q_i^2=O(1).
\]
The constants are absolute.
\end{theorem}
\begin{proof}
Put $v(i)=\min\{k\ge i:k\text{ is short}\}$ and
$h_i=\max(1,|y_i|,|y_{v(i)}|)$. Then $v(i)-i\le2h_i$
by the height increments at tall inputs. Our aim is to find a
short cut $v$ where both the crossing area and the value of the
primitive above a suitable lower bound are controlled. The
translation by $d$ will then bound the mean of $U$.

First we claim
\begin{equation}\label{gap:eq:positive}
                         (f_i)_+\ll h_i^{1/2}.
\end{equation}
If a donor of positive displacement $m$ covers $i$, its tall run
continues at least through $i$, and its own height is
nonnegative. Its terminal height is at least $m(m-1)/2$.
Indeed at the first subsequent visits to levels
$m-1,m-2,\ldots,1$ the original $d+m$ or more selected
piles still qualify. Until the visit to level $a$, all thresholds
since the donor have been at least $a+2$, so even a decremented
qualifying pile retains size at least $a+1$. The loss at that
visit is at least $m-a$, and each loss adds moves before the
return. This proves the assertion about the terminal height.
There are at most as many positions covering $i$ as the largest
covering displacement, giving \eqref{gap:eq:positive}.

With $Z$ as in~\eqref{gap:eq:J}, put
\[
 b=\min_i(Z_i-h_i^{7/4}),\qquad \Lambda_i=Z_i-b\ge h_i^{7/4}.
\]
By \eqref{gap:eq:positive}, $\Lambda_{i+1}\le \Lambda_i+C \Lambda_i^{2/7}$.
Concavity of $t^{5/7}$ now gives
\begin{equation}\label{gap:eq:growth}
 \Lambda_{i+j}^{5/7}\le \Lambda_i^{5/7}+C'j,\qquad
 h_{i+j}\ll \Lambda_i^{4/7}+j^{4/5}\qquad(j\ge0).
\end{equation}

At a short input $i$ we have
\begin{equation}\label{gap:eq:Ulocal}
                      U_i\ll \Lambda_i^{8/7}.
\end{equation}
To see this, at any future $w$ put $v=v(w)$. If $w$ is tall,
then $K_w<v$ and $p_v\le p_{K_w}+v-K_w$, so
$u_w\ge p_v-(v-w)=y_{v+1}-(v-w)$. At a short $w$,
$u_w=1+y_w$. Since $v-w\le2h_w\le2\Lambda_w^{4/7}$,
applying \eqref{gap:eq:growth} at offset $v+1-w$ gives
$|y_{v+1}|\le h_{v+1}\ll\Lambda_w^{4/7}$. Thus
$(-u_w)_+\ll\Lambda_w^{4/7}$ in both cases.
At $w=i+j$ this is $O(\Lambda_i^{4/7}+j^{4/5})$. Hence a contributor
to \eqref{gap:eq:unclip} must have $j=O(\Lambda_i^{4/7})$ and contributes
$O(\Lambda_i^{4/7})$. This proves \eqref{gap:eq:Ulocal}.

Take an index $i$ attaining $b$ and put $h=h_i$. We show $h=O(1)$.
Suppose to the contrary that $h$ tends to infinity along some
sequence of cycles. Here $\Lambda_i=h^{7/4}$. If $y_i=-h$, then for
the next $\lfloor h/4\rfloor$ moves we have $q\le y+1\le-h/2$.
No positive donor can cover a site of negative height. The
negative displacements in this segment alone give a total
output at most $-c_0h^2$ on the segment for an absolute $c_0>0$,
by counting all earlier sites within the segment reached by
each donor. This contradicts $\Lambda\ge1$.

In the remaining case $v=v(i)$ is a launch of height $h$.
By \eqref{gap:eq:growth}, $\Lambda_v=O(h^{7/4})$. Thus $U_v=O(h^2)$
by \eqref{gap:eq:Ulocal} and $U_v\ge h$ by \eqref{gap:eq:unclip}.
The cut identity gives
\begin{equation}\label{gap:eq:primitive}
                  \Lambda_{v-d}=\Lambda_v+U_v-J .
\end{equation}
By Proposition~\ref{gap:J} we have $J\ge1$. Thus
$\Lambda_{v-d}=O(h^2)$ and
\eqref{gap:eq:growth} and \eqref{gap:eq:positive} give
$(p_{v+j})_+\ll h^{4/7}$ for $0\le j\le h$.

For $1\le j\le h/4$, as long as the initial descent has no
loss, $K_{v+j}=v+h+1-j$. Hence
\[
 u_{v+j}=2j-h-1+p_{v+h+1-j}\le-h/3
\]
for large $h$. This itself excludes a loss, so induction gives
the inequality throughout. No positive displacement crosses
the short launch, and once again these negative donors give
total output at most $-c_1h^2$ between $v$ and
$v+\lfloor h/4\rfloor$, contradicting $\Lambda_v=O(h^{7/4})$
and $\Lambda\ge1$. Thus $h$ is bounded.

Consequently $\Lambda_v$ and $U_v$ are bounded at the first short
input at or after the minimizing index. Equation~\eqref{gap:eq:primitive}
gives $J=O(1)$, proving the deck formula by averaging
the definition of $U$. Finally $x_i\ge q_i$ and $y_i\ge u_i-1$. Summing
$q_i+x_{i+1}=x_i+u_i-1$ gives $\overline u=\mu+1$,
so $J\ge2\mu+\overline R$.
Counting the triangular sum of contributions of each displacement
gives $\overline R=\overline{q(q-1)}/2$, as required.
\end{proof}

\Needspace{11\baselineskip}
\section{A finite-cycle criterion for the limit points}\label{gap:finite}
\subsection{Lifting a cycle}
A positive mean at a single cutoff can obstruct a proposed
asymptotic bound even if the period is very large. The following
construction uses pile sizes directly and has no error term.

\Needspace{6\baselineskip}
\begin{lemma}[Lifting a cycle]\label{gap:lem:lift}
Suppose a cycle of period $P$ in individual moves at cutoff
$d$ has selection counts $m_i$ and thresholds
$\tau_i=\max(1,L_i-d)$. Assume
\[
                         \min_i m_i\ge\max_i\tau_i .
\]
For each positive multiple $h$ of $P$ there is a cycle at
cutoff $d+h$ with period $P$ and the same $x,y,u,q,f,p$ words.
The period need not be least. Its deck size $n'$
and peak $E_*'$ satisfy
\begin{align*}
 n'&=n+T_{d+h-1}-T_{d-1}+2h+h\mu,\\
 E_*'&=E_*+T_{d+h-1}-T_{d-1}+h\mu .
\end{align*}
\end{lemma}
\begin{proof}
At time $t$ keep the old partition and adjoin the $h$ piles
\[
                    m_{t-j}+h-j+1,\qquad 1\le j\le h .
\]
The largest part is $L_t+h$. Indeed
$L_{i+1}=\max(L_i-1,m_i)$ on the old orbit. Iterating $h$
times and using periodicity gives
$L_t=\max_{1\le j\le h}(m_{t-j}-j+1)$.
The threshold is therefore unchanged. Each added pile
qualifies, so the selected count becomes $m_t+h$.
After the move the oldest added pile has size $m_{t-h}=m_t$.
It takes the place of the old newborn. The new newborn and the
other $h-1$ decreased piles give precisely the next added list.
Thus the new partitions form a cycle and $x,y,u,q$ are unchanged.
It follows that $f$ is unchanged, and also $p$ since $P\mid h$.

The sum of the added piles is $h\overline m+T_h$, where
$\overline m=d+1+\mu$ by averaging
$q_i+x_{i+1}=x_i+m_i-d-1$. Both length and maximum increase
by $h$. This gives both formulas.
\end{proof}

Call a cycle \emph{eligible} if it satisfies the selection
hypothesis of Lemma~\ref{gap:lem:lift}. Let $B_d$ be the supremum
of the positive means of eligible cycles at $d$, with value
zero when there is no such cycle.

\Needspace{7\baselineskip}
\begin{theorem}\label{gap:th:finite}
At every cutoff an eligible cycle of positive mean satisfies
\[
 1\le n-T_{d+1}-d\mu\le C_0,\qquad
 E_*\ge T_{d-1}+d\mu
\]
for an absolute constant $C_0$. If either $d$ or $P$ is odd,
then $J>1$ and $\mu\le1/2-10^{-16}$. For all sufficiently large $d$,
$B_d$ is attained and
\[
          2\le n_1(d)-T_{d+1}-d B_d\le 1+C_0 .
\]
In particular $\Delta_d=B_d+O(1/d)$.
\end{theorem}
\begin{proof}
Lift to arbitrarily large $D=d+h$. The lifted peak is high
because $\mu>0$. Both $n-T_{d+1}-d\mu$ and
$E_*-T_{d-1}-d\mu$ are unchanged by lifting. At the large
cutoff the first quantity equals $\overline U$, which lies
between one and an absolute constant by the proof of
Theorem~\ref{gap:th:uniform}. The second is $\overline U-\min_i(x_i+y_i)$,
which is nonnegative since $U_i\ge x_i+y_i$. If $d$ or $P$
is odd one can make $D$ arbitrarily large and odd, so
Proposition~\ref{gap:J} and Theorem~\ref{gap:th:linear} apply. The upper bound on the deck
size and $\mu\le1/2$ on the lifted cycle also show that only
finitely many decks can contribute to $B_d$ at fixed $d$.

We use two facts from the proof of the normalized threshold
theorem in \cite[Theorem~5.14]{I}. For large $d$, every high cycle lies
below $n_1(d)$, since its peak exceeds every peak possible on
a stabilized core orbit. Moreover if $n_1(d)>T_{d+1}$, there
is a cycle on $n_1(d)-1$ with peak at least $T_{d-1}-d$.
By the near-peak deck estimate \cite[Lemma~5.13]{I}, this latter cycle
has $E_*\ge n_1(d)-1-2d-O(1)$. Corollaries~\ref{even:cor:main} and~\ref{gap:cor:oddliminf} give $n_1(d)\ge T_{d+1}+d/10-O(1)$.
Hence the latter cycle is high, and \eqref{gap:eq:given} gives it
positive mean for large $d$. It is eligible, since
$m_i\ge d+q_i\ge d-O(\sqrt d)$ and $\tau_i\le1+O(\sqrt d)$.
Applying the deck upper bound just proved to this cycle gives
the upper estimate for $n_1(d)$. Applying the lower bound to
a cycle attaining $B_d$, which is high by the first part and
thus lies below $n_1(d)$, gives the lower estimate.
\end{proof}

For the rest of the paper we may therefore use all the cycle identities
proved for high cycles at large cutoffs on any eligible cycle with
positive mean, by lifting first. In particular the input word, its
depth, $J$, the centered primitive up to an additive constant and
the $U$ word are preserved by lifting.

\subsection{Arithmetic progressions}
For any residue class $a\bmod m$, $m\ge1$, let $\mathcal C(a,m)$
be the collection of finite cycles at any positive cutoff $d$
satisfying the selection hypothesis of Lemma~\ref{gap:lem:lift}
and the compatibility condition
\[
                         d\equiv a\pmod{\gcd(P,m)} .
\]
\Needspace{7\baselineskip}
\begin{theorem}\label{gap:th:progression}
On every arithmetic progression the exact upper limit is
\[
 \limsup_{\substack{D\to\infty\\D\equiv a\pmod m}}\Delta_D
            =\sup_{\mathcal C(a,m)}\mu .
\]
\end{theorem}
\begin{proof}
For each cycle in the supremum there are arbitrarily large
positive multiples $h$ of $P$ with $d+h\equiv a\pmod m$.
The lifted cycle is eligible since its selection counts increase
and its thresholds stay fixed. Its mean is unchanged, so
Theorem~\ref{gap:th:finite} gives the lower bound. Conversely, for
each sufficiently large $D$ in the progression a cycle realizing
$B_D$ belongs to $\mathcal C(a,m)$. The same theorem therefore
gives the upper bound.
\end{proof}

In particular the odd upper limit equals the supremum of
the eligible means for which $d$ is odd or $P$ is odd.
If a proposed upper limit on a progression is too small,
one finite compatible cycle already disproves it. A finite
search failing to find such a cycle does not prove the bound.

\Needspace{11\baselineskip}
\subsection{A local estimate at slope two fifths}
\label{gap:sec:sharp}
We next isolate the obstruction at slope $2/5$.
The estimate will compare the total surplus of displacements over
one with the corresponding surplus of inputs. Let $C$ count the rounds of height one with a single tall
move and incoming pair $01$. This definition makes no requirement
on the outgoing pair.

\Needspace{8\baselineskip}
\begin{proposition}\label{gap:pr:sharp}
On every eligible cycle of positive mean,
\[
 5\sum_{i=0}^{P-1}q_i-2P
 \le C-5\left(\sum_{i=0}^{P-1}(q_i-1)_+
                     -\sum_{i=0}^{P-1}(p_i-1)_+\right)
 \le C .
\]
More precisely, one can subtract from the first upper bound two
units for every nonlaunch short input and one unit for every
launch of height at least eight.
\end{proposition}

\begin{proof}
After lifting, use the potential $\phi(y)=0$ for $y\le1$, with
$\phi(2)=1$, $\phi(3)=\phi(4)=3$, $\phi(5)=6$ and
$\phi(y)=8(y-6)+9$ for $y\ge6$. On one round from height $y$ to
$Y$, write $Q=\sum q_i$, $S=\sum(q_i-1)_+$,
$V=\sum(p_i-1)_+$ and $T$ for the number of tall moves.
We bound the integer
\[
       L=5(Q+S-V)-2(T+1)+\phi(y)-\phi(Y).
\]
On a nonlaunch $Q\le0$, $S=0$, $\phi(y)=0$, giving $L\le-2$.

For a launch use local indices starting at zero, and let
$R=T-y$ be the total loss in the run. We first claim
\[
 S\le s(R),\qquad
 s(0)=s(1)=0,\quad s(2)=s(3)=1,\quad
 s(R)=R-2\quad(R\ge4).
\]
Indeed the surplus assignment of Lemma~\ref{even:lem:surplus} gives
$S+b\le R$ where $b$ counts the moves of positive loss.
If $b=1$, the sole loss is at level one, since any loss above
that level forces another one at the next lower level. A move
with displacement at least two above level two forces a loss
at the first subsequent visit to level two, by following its
selected piles and the newborn. Consequently every contribution
to $S$ is a unit at level two. It must precede the sole loss
since it forces a later loss at level one. Before that loss
the levels descend strictly, proving $S\le1$ in this case.

Put $g=\min(T-1,(-p_0)_+)$ and
$a=\max(g,y-1-R)$. Then $Y=T+p_0\ge T-g$ unless
$Y\le0$, in which case $\phi(Y)=\phi(T-g)=0$. The round
permutation gives $Q=\sum_{j=1}^Tp_j-R$. Therefore
\[
 Q+S-V=y+S-(p_0-1)_+-F,
 \qquad F=\sum_{j=1}^T(1-p_j)_+ .
\]
Whenever $a>0$, we have $p_1\le1-a$. For positive $g$ this
uses the increment bound. For the other term, the first visit
to level one at offset $j\ge y$ has selection minus $d$ equal
to $j-1+p_1$, hence $R\ge y-2+p_1$. The increment bound
now gives $F\ge a(a+1)/2$, using $a\le T-1$. Thus
\[
 L\le M(y,R,g):=
 3y-2+5s(R)-2R-5a(a+1)/2+\phi(y)-\phi(y+R-g).
\]
Using $\phi(v)\ge8v-39$, $s(R)\le R$, and
$R\ge y-1-a$, we get, for $y\ge6$,
\[
 M\le3y-2-5R+8a-5a(a+1)/2
 \le 3-2y+(21a-5a^2)/2\le14-2y.
\]
For $1\le y\le6$ the same first two estimates give
$M\le37-5y+\phi(y)-5R+8a-5a(a+1)/2\le35-5R$.
Hence only $1\le y\le6$, $0\le R\le6$ need inspection.
Substitution for $0\le g\le y+R-1$ gives the following complete
list of positive entries among the $273$ triples. The accompanying
program \textit{sharp\_check.py} checks this table by substitution.
\[
\begin{array}{c|rrrrr}
(y,R,g)&(1,0,0)&(2,2,0)&(3,2,0)&(3,2,1)&(4,2,1)\\\hline
M&1&3&5&3&3
\end{array}
\]
In the cases $R=2$, necessarily $S=1$ for $L>0$. Then the
sole loss has size two at level one. The final level-one visit
at $T$ has selection minus $d$ equal to $1+p_{T-1}$, so
$p_{T-1}\le0$. This adds a unit to $F$ beyond its initial
$a$ terms, as $T-1>a$. Thus $L\le0$ in all four cases.
In the first entry $L>0$ requires both $F=0$ and $\phi(Y)=0$. Thus
$p_1\ge1$ and $p_0\le0$, forcing $p_0=0$, $p_1=1$
by the increment bound. These are precisely the rounds counted
by $C$, with $L=1$.

Sum over a period. The potentials cancel. Each positive donor
contributes at most a single unit at its own site, so the
total positive excess of $p$ over one is bounded by the
corresponding total for $q$. This proves both assertions.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Consequences for Question 1}

\Needspace{7\baselineskip}
\begin{corollary}\label{gap:cor:main}
For all sufficiently large odd $d$, one may take $c=10^{-17}$ in
\[
 \Em(d)\le d^2/2-cd,\qquad
 n_1(d)\le d^2/2+2d-cd .
\]
In particular $d^2/2-\Em(d)$ and $d^2/2+2d-n_1(d)$
are both of order $d$ on the odd subsequence.
\end{corollary}
\begin{proof}
Theorem~\ref{gap:th:linear} and \eqref{gap:eq:given} applied to a
maximizing cycle give the excess bound after absorbing the
$O(\sqrt d)$ error. For the threshold, Theorem~\ref{gap:th:finite}
gives the sharper estimate
\[
 n_1(d)\le d^2/2+2d-10^{-16}d+O(1).
\]
The matching order in the opposite direction follows
from Corollary~\ref{gap:cor:oddliminf}.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{gap:cor:limits}
Neither $\Delta_d$ nor $(\Em(d)-T_{d-1})/d$ converges.
They have the same limit points, forming a set
\[
       \{1/2\}\ \cup\ K,\qquad
       \varnothing\ne K\subseteq[1/10,\,1/2-10^{-16}]
\]
with $K$ compact and $\max K\ge2/5$.
\end{corollary}
\begin{proof}
The normalized quantities differ by $O(d^{-1/2})$ by
\cite[Theorem~5.14]{I}. For even
cutoffs Corollary~\ref{even:cor:main} gives limit $1/2$. The set $K$ consists of
the subsequential limits through odd cutoffs. The upper bound
uses Theorem~\ref{gap:th:linear} and \eqref{gap:eq:given} before
absorbing the error. Corollary~\ref{gap:cor:oddliminf} gives the lower bound
$1/10$ on the odd lower limit. The five-move construction for
odd multiples of five gives $\max K\ge2/5$. Compactness and
nonemptiness follow from boundedness.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{gap:cor:test}
For positive integers $d$ set
\[
 b_d=\begin{cases}
 2/5&5\mid d,\\
 1/3&5\nmid d,\ 3\mid d,\\
 1/10&\gcd(d,15)=1 .
 \end{cases}
\]
The following three assertions are equivalent.
\begin{enumerate}
\item $\Delta_d=b_d+o(1)$ on the odd cutoffs.
\item $n_1(d)=T_{d+1}+d b_d+O(1)$ on the odd cutoffs.
\item Every eligible cycle with $d$ or $P$ odd satisfies
\begin{equation}\label{gap:eq:test}
                       \mu\le b_{\gcd(d,P,15)} .
\end{equation}
\end{enumerate}
\end{corollary}
\begin{proof}
Suppose the first assertion holds. Given a cycle in the third,
choose arbitrarily large odd $D=d+kP$ with
$\gcd(D,15)=\gcd(d,P,15)$. Indeed for each of $3,5$ not
dividing $P$ avoid the single forbidden residue of $k$,
and when $P$ is odd prescribe its parity as well. The Chinese
remainder theorem permits these choices. Theorem~\ref{gap:th:progression}
on the resulting odd residue class modulo $30$ gives the
third assertion. Conversely the third assertion implies
$B_d\le b_d$ for odd $d$ since $\gcd(d,P,15)$ divides $d$.
Apply Theorem~\ref{gap:th:finite} and the lower bounds
\eqref{gap:eq:35} and Corollary~\ref{gap:cor:oddliminf}, which give
$n_1(d)\ge T_{d+1}+d b_d-O(1)$. This proves the second
assertion, which implies the first.
\end{proof}

If~\eqref{gap:eq:test} holds without a depth restriction, then the set
of limit points is exactly $\{1/10,1/3,2/5,1/2\}$, since each of
the corresponding classes of cutoffs is infinite.
Corollary~\ref{gap:cor:test} concerns the limits on those classes.
An assertion about the union of the limit sets alone would not
specify which cutoffs realize each value.

\addtocontents{toc}{\protect\OutlineGroup{The one-tenth bound through depth two}%
  {Matching moves at shifts of one and $d$ gives the three bounds, including $1/10$ in the coprime case.}}
\section{Cycle means at small depth}\label{two:base}

We consider the eligible cycles in Corollary~\ref{gap:cor:test}.
Throughout the proof we may assume $\mu>0$ and at least one of $d,P$
odd. Write
\[
 a=\max_i(-p_i)_+,\qquad Y_*=\max_{x_i\le0}y_i,\qquad
 J=\overline U=n-T_{d+1}-d\mu .
\]
We call $a$ the \emph{depth} and $J$ the \emph{intercept}.
All three are invariant under the lift of Lemma~\ref{gap:lem:lift}.
We take the lifted cutoff arbitrarily large and odd. By prescribing
the multiplier of $P$ modulo $2,3,5$ we may also avoid each of
$3,5$ that does not divide $\gcd(d,P)$. The lifted cycle is high.
In local arguments $d$ denotes this new cutoff. The assertions
about $\gcd(d,P)$ apply equally before and after lifting.

We first give the round bounds needed at depths two and three.
At depth two a finite graph and integer potentials will give
$2/5$ and $1/3$. The remaining bound requires keeping track of the
same walk at shifts by both $1$ and $d$.

\subsection{Rounds and columns}
Recall the formulas of Section~\ref{gap:base}. A round starts at a
short input and ends just before the next short input. Write its
offsets as $0,\ldots,T$, with starting pair $(x,y)$. Then
$u_0=y+1$, $q_0=\min(x,y+1)$, $p_0\le y+1$, and the next
short height is $p_0+T$. On a launch, $y>0$ and $x=0$. For
$r_j=(x_j)_+$ we have $r_1=y$ and, on the tall moves,
\begin{equation}\label{two:round}
 K_j=r_j+\max\{t<j:r_t\le r_j\},\quad
 u_j=j-K_j+p_{K_j},\quad r_{j+1}=r_j-1+\delta_j,\quad
 \delta_j=(u_j-r_j)_+.
\end{equation}
Here $q_j=\min(x_j,u_j)$ and the $K_j$ permute $1,\ldots,T$.
On a launch the total tall loss $\sum_{j=1}^T\delta_j$ is $T-y$. At a short cut $i$ we have
\begin{equation}\label{two:cut}
 U_i=x_i+y_i+\sum_{j\ge i}(i-j-q_j)_+ .
\end{equation}
For a periodic primitive $Z$ the two shifts give
\begin{equation}\label{two:walk}
 Z_{i+1}-Z_i=f_i-\mu,\qquad Z_{i-d}-Z_i=U_i-J,\qquad
 U_{i+1}-U_i=p_i-f_i .
\end{equation}
Thus $U$ has mean $J$ on every \emph{column}, an orbit of translation
by $d$ modulo $P$. The site $(s,t)$ based at $i$ represents time
$i+s+td$. All local tests permit the same time to appear at several
sites.

Write $D(i)$ for a short input of height at most one. Then
\begin{equation}\label{two:low}
 D(i-d),\ D(i)\quad\Longrightarrow\quad D(i+2).
\end{equation}
Indeed $f_{i-d}\le0$, since no positive interval covers a short
input. Hence $p_i\le0$ and $p_{i+1}\le1$. A nonlaunch is followed
by a nonlaunch and the next height is at most one. A launch has
just one tall move and returns to a height at most one.
A full column satisfying $D$ would propagate by two to all
columns since $d$ is odd, contradicting $\mu>0$.

\begin{lemma}\label{two:depth3}
Suppose an eligible cycle has $\mu>0$, $a\le3$ and at least one of
$d,P$ odd. Then $Y_*\le7$, losses occur only at level one,
$q_i\le2$, and $-a\le p_i,f_i\le2$. A displacement two can occur
only at level two. The twos in each of the three words $q,p,f$
are spaced at least five apart.
\end{lemma}
\begin{proof}
A launch exists since a cycle of short moves has $q_i\le0$
everywhere. At a launch of height $Y=Y_*$ the first visit to level one
has offset $j\ge Y$ and $u_j=j-1+p_1\ge Y-1-a$.
The next short height is at least $-a+Y+(Y-2-a)$, so
$Y\le2a+2\le8$.

A loss $e\ge1$ at level $r\ge2$ forces a loss at least
$2e+2$ at the first subsequent visit to $r-1$. Indeed the
$d+r+e$ selected piles still qualify, as do at least $e+1$
newborns including the one at this loss. In fact the level
immediately after the loss is $r+e-1$ and falls by at most one
at a time. The intervening thresholds are at least $r+1$, so the
selected piles retain at least $r$ cards. Birth sizes on the lift
exceed all round lengths and levels by an arbitrarily large amount. The height at the loss is at least $r+e-1$
since $u\le y+1$. The remaining tall moves, including that move,
number at least $r+e+2e+2$, giving $Y\ge2r+4e+1\ge9$.
Similarly a displacement at least three makes at least $d+3$
selected piles and the newborn qualify at the next visit to
level two, forcing a loss there. A displacement two above level two
would also force a loss at level two. Counting forward crossings
gives $f_i\le2$ and hence $p_i\le2$.

If $Y=8$, then $a=3$ and the height estimate forces equality
at every subsequent return. Thus every launch starts at eight with
$p_0=p_1=-3$ and a single loss of three on the first visit to
level one. By periodicity this holds in every round. The levels are
$8,7,6,5,4,3,2,1,3,2,1$. Using $p_4\le0$, the bound on twos
by level and \eqref{two:round}, we have
\[
 (q_1,\ldots,q_{11})\le(-5,-3,-1,1,1,1,2,1,0,2,1).
\]
Even this upper bound has sum zero, contradicting positive mean.

A displacement two at level two makes the $d+2$ selected piles
and the newborn qualify at level one. Hence it forces a loss of at
least two at the next step. No later
displacement two is possible in that run. Indeed the last loss
before such a second two must return to level at least two.
If its size is two, the next step has level two and
$K_j=j+1$, so $u_j\le1$. If its size is at least three,
starting with the first displacement two at height at least
one, the run still requires that move, its following loss,
at least one intermediate descent, the second two, its
following loss and at least two more moves. This gives
terminal height at least eight. Consequently displacements
two are at least five places apart, counting the intervening
short move between runs. An output two needs a displacement
two one step earlier, so the same spacing holds for both signals.
\end{proof}

\subsection{Two integer potentials}

\begin{theorem}[Computer-assisted]\label{two:th:twosignal}
Suppose a finite cycle is eligible, $\mu>0$, at least one of $d,P$ is
odd and $\min_i p_i\ge-2$. Put
$N_2=\#\{0\le i<P:|p_i|=2\}$. Then
\begin{align*}
       5P\mu+8N_2&\le 2P,\\
       3P\mu+2N_2&\le P\qquad\text{if }5\nmid\gcd(d,P).
\end{align*}
\end{theorem}
\begin{proof}
We use the odd lift specified above. Write $Y=Y_*$. Repeating the
first estimate of Lemma~\ref{two:depth3} with $a\le2$ gives
$Y\le6$, with equality forcing all subsequent short heights to be six.

For $Y=6$ every round has eight tall moves, a unique loss
of two at the first level-one visit, and
$p_0=p_1=-2$. Thus $p_2\le-1$, $p_3\le0$ and
$p_4\le1$. The levels are $6,5,4,3,2,1,2,1$.
At the last move the selection count minus $d$ is $1+p_7$,
so $p_7\le0$ and $p_8\le1$. The round formula gives
\[
(q_1,\dots,q_8)\le(-5+p_6,-3+p_5,0,1,2,1,0,1)
\]
coordinatewise. Thus the only possible displacement of two
is at offset five. An output of two needs a displacement of
two at the preceding move, so two successive outputs cannot
both be two. Therefore $p_5+p_6\le3$ and each round
has nonpositive sum, a contradiction. We conclude $Y\le5$.
Every tall run has length at most seven by the reset formula.

Heights are at least $-2$ by short resets and tall
increments, and the same holds for $x$ by the update at shorts
and the return $x=0$ from a tall run.
When $x=-r<0$ the previous input was short with height at most
$-r$, so the current height is at most $1-r$.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{The graph.}
The accompanying program \textit{two\_signal.py} uses integer
arithmetic throughout. For each permitted short pair $(x,y)$
enumerate round lengths $\nu=1$ for a nonlaunch and
$y+1\le \nu\le8$ otherwise. Enumerate all incoming words $p$ in
$[-2,2]^\nu$ with $p_0\le y+1$ and increments at most one.
Use the round formula to compute the displacements $q_j$ and
levels, requiring $q_j\le2$, the stated first return and
a permitted terminal pair.

At each boundary $i$ append to the short pair the sorted list,
with multiplicities, of the positive numbers
\[
                   i-j-q_j,\qquad j\ge i,\quad j+q_j<i.
\]
Their number is at most four. Indeed at the preceding position
at most two positive contributions are possible and
$f\ge-2$. If the terminal list is $u$, the initial list
consists of the positive $v-\nu$ for $v\in u$ and the positive
$-j-q_j$ within the round in local indices. Compute its output
word $f$ by adding the signed intervals of the internal
displacements and subtracting at offset $j$ the number of
$v\in u$ with $v\ge \nu-j$. No positive interval crosses a
short input.

Generate the lists backwards from empty lists at all possible
end pairs, discarding excessive list lengths and outputs outside
$[-2,2]$. This includes every true periodic path. Indeed start
arbitrarily far ahead on such a path with the empty list.
Omitting future negative contributions can only raise outputs,
which stay at most two by the positive count, and only shortens
the lists. After more than the maximum negative reach all lists
are exact. Trim dead ends in both directions. Then three times
discard any arc whose input word does not occur in the output
of a path in the current graph, and trim again. No periodic
path of interest is lost since $p$ is a translate of $f$.

Split arcs into single moves, using a new internal vertex for
each intermediate cut of each arc. Record $(p_j,f_j,h_j)$
where $h_j=y$ on the first move and $9$ on tall moves.
In twenty passes merge vertices having identical sets of
labeled outgoing edges with their targets, alternating with the
corresponding test on incoming edges and their sources, beginning
with outgoing edges. The old paths map to paths with the same
labels. Number the resulting edges from zero in the program's
order. The counts are
\[
\begin{array}{c|r}
\text{Round arcs after trimming}&19805\\
\text{After successive filters}&15855,\ 15519,\ 15519\\
\text{Compressed vertices and edges}&1316,\ 4134 .
\end{array}
\]

\Needspace{4\baselineskip}
\medskip\noindent
\textit{Exclusions.}
Put
\[
 C=(15,42),\quad B=(14,40),\quad
 A=(100,256,579,442,474).
\]
Here $C$ and $B$ are the unique two-edge loops with labels
$(0,0,1),(b,b,9)$ for $b=1,0$, respectively. For a word $w$
of edges recursively form all predecessor words, requiring output
equal to the current input and increments at most one in both
predecessor signals. These are paths in the compressed graph.
Taking the closure under this rule includes all translates of
an actual word by multiples of $d$, by periodicity.
The following counts include the starting word.
\[
\begin{array}{c|rrrrrr}
w&C^6&BC^5&CBC^4&C^4BC^2&BC^3BC^2&A^3\\ \hline
\text{Closure size}&1406&1406&1706&1460&1460&1564
\end{array}
\]
For each of the first five closures, all words have $h\le1$
at offset eight, numbered from zero. An occurrence on a cycle
would therefore give short inputs of height at most one along an
entire column at spacing $d$. Implication~\eqref{two:low} propagates the property to columns two places farther
right. Since $d$ is odd this precludes all tall moves, a
contradiction.

For $A^3$ assume in addition $5\nmid\gcd(d,P)$ and choose the
large odd lift so that $5\nmid d$ there. This is possible by
prescribing the multiplier of $P$ modulo two and five.
Trim a set of words vertically by repeatedly removing any word
whose input is not an output of the set, or whose output is
not an input of the set. Vertical periodicity preserves all
the actual translates. Applied to the last closure this leaves
three words, each with edge at offset ten in $\mathcal J=\{100,1489\}$.
Thus a column consists of edges in $\mathcal J$. Starting with the two
single letters of $\mathcal J$, five times extend each word by one
edge to the left in all possible ways respecting signal
increments, trimming vertically after each extension.
Six words remain and their first letters are all in $\mathcal J$.
Thus the same property holds five columns farther left.
Iteration covers every site since $5\nmid d$. But both edges
in $\mathcal J$ have output $-1$, impossible for positive mean.

Finally, the checker lists fifteen additional words, each
of which is excluded directly because no predecessor word
matches its input.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{Integer potentials.}
For the first bound exclude $C^6$ and $BC^5$. For the second
exclude all twenty-one words above. At each vertex remember
the longest suffix of the preceding edge word which is a
proper prefix of an excluded word, allowing the empty suffix.
Reject a completed excluded word. Start at all vertices with
empty histories and close under these updates. A periodic
path avoiding the exclusions has a periodic extension to this
graph since the memory has bounded length.

For an edge $e$ with input $p$ and output $f$ put
\[
 w(e)=\alpha f-\beta+v(p)-v(f)+\gamma\mathbf{1}_{\{|f|=2\}}.
\]
Starting with $H_0=0$ everywhere, put
\[
 H_{j+1}(b)=\max\bigl(\{H_j(b)\}\cup
          \{H_j(a)+w(e):e\text{ goes from }a\text{ to }b\}\bigr).
\]
The following are the parameters, graph sizes and results with
$v$ in order from $-2$ to $2$. The last two columns give an
index with $H_{j+1}=H_j$ and the maximum value attained there.
\[
\begin{array}{c|c|rr|rr}
(\alpha,\beta,\gamma)&v&\text{Vertices}&\text{Edges}&j&\max H_j\\ \hline
(5,2,8)&(-4,0,0,-5,-5)&1338&4336&31&32\\
(3,1,2)&(-4,0,0,-2,-5)&1426&4875&47&18
\end{array}
\]
The $v$ terms cancel by translation around the periodic path.

Since $f$ is a translate of $p$ and has mean $\mu$,
summing the edge inequalities proves both bounds.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}[Computer-assisted]\label{two:cor:signal30}
Under the hypotheses of Theorem~\ref{two:th:twosignal}, suppose
$\gcd(d,P,15)=1$. Then
\[
                   10P\mu+3N_2\le3P,\qquad \mu<3/10 .
\]
\end{corollary}
\begin{proof}
Lift to an odd cutoff coprime to $15$, prescribing the multiplier
modulo $2,3,5$ as in Section~\ref{two:base}. Use the
same compressed graph. In addition to the column obstructions
already proved, no column can consist entirely of edge $82$.
Indeed the same left extension and vertical trimming test,
now starting with $\{82\}$ and using three steps, leaves only
the first letter $82$. Its output is zero. Since the lifted
cutoff is coprime to three, this would force zero output
everywhere.

The program \textit{coprime\_signal.py} lists and checks $97$
excluded words. For eighty it forms the full predecessor closure
as above. For the other seventeen it uses successors, matching
input to the current output. Each closure is trimmed vertically.
The counts below classify the obstruction that remains, with
column sets referring to a common position in every remaining
word. An empty trimmed set also rules out an actual occurrence
by periodicity.
\[
\begin{array}{l|rrrr}
 &\text{Empty}&h\le1&\{100,1489\}&\{82\}\\\hline
\text{Predecessors}&68&9&3&0\\
\text{Successors}&10&0&0&7
\end{array}
\]
With these words excluded, attach the same suffix memory,
rejecting a step if any suffix completes an excluded word.
The augmented graph has $1762$ vertices and $7003$ edges.
Use $(\alpha,\beta,\gamma)=(20,6,6)$ and
$v=(-39,-17,0,2,-16)$ in the potential test.
The checker gives $H_{58}=H_{57}$ and $\max H_{57}=106$.
Summation and division by two prove the first claim.

Equality at $\mu=3/10$ requires $N_2=0$ and every edge
of the walk to be tight in the potential inequality. Retain only
tight edges with $|p|,|f|\le1$. Starting at width one, extend paths
one edge at a time on the right using the retained single edges.
At each width repeatedly remove paths missing a predecessor or
successor of that width under concatenation, or whose input is
missing as an output, or conversely. Shifts by the width and by $d$
supply all these neighbors on a true cycle. The successive counts
through width six are $246,266,281,245,149,92$. On all $92$ paths
the input equals the output. Thus $f$ has period $d$ and $d\mu$
is integral, impossible for odd $d$.
\end{proof}

\subsection{The output alphabet}

\begin{proposition}[Computer-assisted]\label{two:prop:no-two}
On every eligible cycle of positive mean with at least one of
$d,P$ odd and $\min_i p_i\ge-2$, one has
$\max_i p_i=\max_i f_i=1$.
\end{proposition}
\begin{proof}
Use the graph in the proof of Theorem~\ref{two:th:twosignal}
through the compression into $1316$ vertices and $4134$ edges.
The bounds needed here are short height at most five, round
length at most eight and $q,f,p\le2$, obtained there
under the present hypotheses. The script \textit{labels.py}
reproduces this part of the construction. In particular $p_i=f_{i-d}$.

For each $k=1,\ldots,7$, use windows of $k$ consecutive edges.
At width one, horizontal adjacency means concatenation of
graph edges. At subsequent widths, join two previously retained
windows by identifying their $k-2$ common edges, using the
previous horizontal adjacency for this join. The resulting
width-$k$ windows are horizontally adjacent when the last
$k-1$ edges of the first equal the first $k-1$ edges of the
second. Require that neither $p$ nor $f$ increases by more
than one between successive edges. At all widths a window
can stand above another when its output word equals the
other's input word. Repeatedly discard windows missing any
of the four neighbors, left, right, above or below. Every
window on a true cycle survives, using consecutive shifts by
one horizontally and by $d$ vertically. The retained counts
from \textit{lite.cpp} are
\[
 4134,\quad10610,\quad23671,\quad56034,\quad137577,\quad
 356292,\quad867952.
\]

At width seven exactly $17$ windows have middle output two.
There are $474$ ways to place a retained window directly above
one of these. From each pair extend seven steps left and seven
steps right, requiring horizontal adjacency in both rows and
vertical matching at each step. Only $23$ pairs admit both
extensions. There are $3229$ ways to add a third window above
such a pair. None admits both extensions with the three rows
matched throughout. The search uses the same recursion on
either side. At depth zero accept, and at positive depth try
all horizontally adjacent windows in the chosen direction
and recurse on every vertically matching tuple. An actual
output two at $i$ would supply precisely such extensions on
rows centered at $i-2d,i-d,i$. The argument also permits
overlap or coincidence of these rows modulo $P$. Thus output
two is impossible. The maximum equals one by positivity of
the mean and integrality.
\end{proof}

\section{Bounds from the two shifts}\label{two:bounds}

\begin{theorem}[Computer-assisted]\label{two:main}
For every eligible cycle with $\gcd(d,P,30)=1$ and $a\le2$,
\[
                              \mu\le1/10 .
\]
\end{theorem}

We prove this by successive exclusions of rectangles in the
$(\mu,J)$-plane. First we bound $J$ and reduce to $\mu<1/5$.
Then maxima on selected arrows reduce the problem to
$1.06<J<2$. The final exclusions use strips with up to four rows.
All terminating decimals in these arguments denote exact rationals.

\subsection{History graphs}

\begin{theorem}[Computer-assisted]\label{two:th:fifth}
For an eligible cycle with $\gcd(d,P,30)=1$ and $a\le2$,
\[
 \mu<\frac15.
\]
If $\mu>1/10$, then $1<J<13/4$. Moreover
\[
 \frac{19}{100}\le\mu<\frac15
 \quad\Longrightarrow\quad
 J\in(1,1.03)\ \cup\ (2.97,3.05).
\]
\end{theorem}
\begin{proof}
It suffices to consider $\mu>1/10$. Lift with $d$ coprime to $30$.
By Proposition~\ref{gap:J} and Corollary~\ref{two:cor:signal30} we have $J>1$
and $\mu<3/10$. We use a separate reference value for every possible
horizontal or vertical state when taking an extremum of $Z$.

\medskip\noindent
\textit{Exclusions before taking extrema.}
Use the original $4134$ edges of Proposition~\ref{two:prop:no-two}
with the same numbering. Recover $U$ at short
cuts from \eqref{two:cut}, whose last sum is the sum
of the entries of the boundary list in that graph. Add
$p-f$ on each step. The generator checks the terminal value
and that adding $U$ to the labels preserves the original
edge numbering. Every edge used below has $U\le14$.

The three column obstructions are $D$ in \eqref{two:low},
edge $82$, and membership in $\{100,1489\}$, as established above.
The $97$ edge exclusions of Corollary~\ref{two:cor:signal30} are
checked again in \textit{old\_words.py}. By
Proposition~\ref{two:prop:no-two}, discard every edge with $p=2$
or $f=2$.

There are $204$ additional signal words listed in
\textit{words.txt}, with $\mathtt{a},\mathtt{b},\mathtt{0},\mathtt{1}$
denoting $-2,-1,0,1$. The following test of each word $w$
is independent of the other word exclusions. From $w$, recursively
list all arrows $s\to t$ where $s$ is the output of an edge
path with input $t$, and both signals increase by at most
one per step. Mark each arrow with the three column tests
at all offsets that hold for every realizing path. Retain the
strongly connected component containing $w$. Any occurrence
of $w$ would give a closed walk within it by shifts of $-d$.
In $178$ cases there is no internal arrow. In the other $26$
cases the internal arrows have a common forbidden column.
Thus none of these words occurs.

Store the longest suffix of the edge history that is a proper
prefix of an excluded edge word, and independently the analogous
suffix for the output history. Reject any completed exclusion.
Starting with empty histories and closing under these updates
gives $43346$ arrows on $12813$ horizontal vertices. A true
periodic walk always lifts to this graph since both histories
have bounded length.

\medskip\noindent
\textit{Remembering longer histories.}
A graph arrow carries the current edge, its input and output
histories, and column marks for its recent past, including
the current move. The arrow $a\to b$ horizontally also gives
a vertical arrow $c\to e$ from its input history to its
output history. The value associated to $c$ is $Z_{i-d}$,
and to $e$ it is $Z_i$. Histories on the two signals use
identical rules, so they still match across rows.

Initially each history contains just one letter. Fix a base
length $K$. To extend, take consecutive arrows $v,w$ whose
current letters obey both increment restrictions. Use the
current edge of $w$. Append its current letters to the
two histories of $v$, respectively. On each history separately,
while its length exceeds $K$ and its mean is below $1/10$,
delete the oldest letter. Split the shared horizontal vertex
by the pair of histories of $v$ and the terminal vertex by
the pair of histories of $w$, both before extension. Shift
the column marks of $v$ back by one offset and append the
current marks of $w$. Every true walk induces a walk after
this operation.

At every length remove arrows joining distinct strongly
connected components horizontally or vertically and remove
vertical components whose internal arrows all have a common
forbidden column mark. Repeat until stable. This is valid
since both directions give closed walks. Combine identical
arrows by intersecting their column marks. Here identity
requires the same endpoints in both graphs and the same
current edge in the history graph. Starting at length $K$,
make up to three passes merging horizontal vertices with
identical lists of outgoing targets, vertical endpoints and
current edges, combining identical arrows after each pass.
Merging preserves the image of every true walk. Intersecting
marks keeps only statements valid for all preimages.

\[
\begin{array}{rr|rrr}
K&\text{steps including initialization}&
 \text{horizontal vertices}&\text{vertical vertices}&\text{arrows}\\\hline
7&7&269876&2436&707559\\
5&13&128733&5331&372648
\end{array}
\]

\medskip\noindent
\textit{The reference values and the maximum.}
Fix a rectangle of parameters $(\mu,J)$ and a sign $\eta=\pm1$.
Write $m=\eta\mu$, $j=\eta J$, $F=\eta f$, $D=\eta U$.
Choose \emph{any} real vector $h_0$ indexed by the disjoint
union of horizontal and vertical vertices. For every occurrence
of an arrow at $i$, associate the four vertices $a,b,c,e$
respectively with the sites $i,i+1,i-d,i$.
Let $M$ be the largest value of $\eta Z_t-h_0(v)$ over all
these incidences $(v,t)$ on a true cycle. For $z_t=\eta Z_t-M$
we have $z_t\le h_0(v)$ everywhere with equality somewhere.

Starting with $h=h_0$, maintain upper bounds on $z_t$ for
every occurrence of $v$. An upper endpoint $[x]$ retains
whether equality is allowed on the parameter rectangle.
A strict bound precedes the weak bound at the same value.
The sum of bounds is strict if either is strict.
By \eqref{two:walk}, at an arrow $w$ put
\[
 t(w)=\min\{h(a),\,h(e),\,h(b)+[m-F],\,h(c)+[j-D]\}.
\]
This is an upper bound on $z_i$. For each vertex take the
following maxima over all arrows with that vertex in the
indicated role.
\[
\begin{array}{c|c|c}
\text{role}&\text{associated site}&\text{quantity maximized}\\ \hline
a&i&t(w)\\
b&i+1&t(w)+[F-m]\\
c&i-d&t(w)+[D-j]\\
e&i&t(w)
\end{array}
\]
At each horizontal vertex replace $h$ by the minimum of
its old value and the first two maxima. Use the last two
maxima at each vertical vertex. Each incidence has both
representations, by periodicity in the two directions. Thus
the new bounds are valid. If every resulting endpoint lies
strictly below the corresponding weak value of $h_0$, the
defining maximum of $M$ is impossible.

The choice of $h_0$ is useful when some states can stay at
the same level for many iterations starting from zero. Here
is the exact rule used in \textit{primitive.cpp}. For the
intercept test take $h_0=0$. For each other test start a
preliminary calculation at zero. Move every open endpoint
inwards by $1/100$ and make every endpoint closed. Apply the
update $160$ times or to stationarity. Round each resulting
entry to the nearest tenth, breaking ties downwards, to obtain
$h_0$. These entries need satisfy no inequalities. The proof
starts afresh at $h_0$ with the \emph{original} endpoints.
The code represents an upper bound $c/1000$ by $2c$ for
a weak inequality and by $2c-1$ for a strict one.

\Needspace{6\baselineskip}
\medskip\noindent
\textit{Checks and endpoints.}
The first graph with sign $-1$ gives strict decrease in
$41$ passes for $1/10<\mu<3/10$ and $3.25\le J\le15$.
This proves $J<3.25$ since $J=\overline U\le14$.

On the second graph the following table gives the numbers
of passes for $1/5<\mu<3/10$. A plus sign uses $Z$ and a
minus sign uses $-Z$. The last upper endpoint is rounded
outwards.
\[
\begin{array}{c|rr@{\qquad}c|rr}
J&\eta&\text{passes}&J&\eta&\text{passes}\\\hline
(1,1.2]&+&8 &[2.2,2.3]&+&3\\
{}[1.2,1.4]&+&8 &[2.3,2.5]&+&6\\
{}[1.4,1.6]&+&5 &[2.5,2.8]&+&4\\
{}[1.6,2]&-&4 &[2.8,3)&+&4\\
{}[2,2.1]&-&4 &[3,3.1]&+&7\\
{}[2.1,2.2]&-&4 &[3.1,3.4]&+&4
\end{array}
\]
For $\mu=1/5$, the identity $J+d/5=n-T_{d+1}\in\mathbb Z$
and $5\nmid d$ exclude integral $J$. With $1<J<3.25$, this
leaves exactly the nine points below. All pass with sign $+1$.
\[
\begin{array}{c|rrrrrrrrr}
5J&6&7&8&9&11&12&13&14&16\\\hline
\text{passes}&11&6&6&20&7&9&4&6&6
\end{array}
\]
This proves the strict bound.

\Needspace{12\baselineskip}
For the final localization subdivide the following ranges
at each consecutive pair of endpoints. All intervals of $J$
are closed. The entries in the last column correspond to
the subintervals in order.
\[
\begin{array}{c|c|l|l}
\mu&\eta&\text{endpoints of }J&\text{passes}\\\hline
{}[.19,.2)&+&1.03,1.05,1.1,1.2&6,16,28\\
{}[.19,.2]&+&1.2,1.4,1.6&11,6\\
{}[.19,.2]&-&1.6,2,2.1,2.2&5,6,9\\
{}[.19,.2]&+&2.2,2.3,2.5,2.8&5,7,4\\
{}[.19,.2)&+&2.8,2.9,2.95,2.97&4,3,4\\
{}[.19,.2)&+&3.05,3.1,3.3&91,9
\end{array}
\]
These cover $[1.03,2.97]\cup[3.05,3.3]$ for every
$0.19\le\mu<0.2$, as required.
\end{proof}

\subsection{Graphs for longer histories}\label{two:graphs}
We retain the notation of the preceding proof. Thus an arrow
$w_i=(a_i,b_i,c_i,e_i)$ with labels $f_i,U_i$ satisfies
\begin{equation}\label{two:match}
 b_i=a_{i+1},\qquad e_{i-d}=c_i .
\end{equation}
We use two forward graphs F and G with $13$ steps, including
initialization, and a reverse graph R with $13$ steps and $K=5$.
For R reverse the horizontal endpoints and increment tests,
identify current letters with the same $(p,f,U)$, and use up to
eight rounds of outgoing then incoming merges at each step.
Restore the original direction at the end. The histories now look
forward in time.

A fourth graph D uses pairs of edges. The script \textit{laglabels.py} starts from the filtered
round arcs in the proof of Proposition~\ref{two:prop:no-two}.
Discard every arc with an input or output two. Repeat input
feasibility testing and trimming five times. In splitting and
compressing, include $U_i$ in the edge labels, using the
short-cut formula at the beginning of each arc and the increment
$p_i-f_i$ thereafter. This leaves $3848$ edges on $1247$ vertices.

Form pairs $(u,v)$ at
$i,i+d$ with $f(u)=p(v)$. Use paired horizontal endpoints,
vertical endpoints $u,v$, and labels $f,U$ from $u$. A pair one row
earlier ends in $u$, which verifies the vertical convention. Trim to
components as above. One may also use the mark $D$ on $u$.
The counts for the paired graph are the same with or without this
additional test.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Graph & Horizontal vertices & Vertical vertices & Arrows\\
\midrule
Forward, $K=5$ (F)&128733&5331&372648\\
Forward, $K=7$ (G)&359222&7711&961999\\
Reverse (R)&96417&6330&266416\\
Paired (D)&184828&3837&472109\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Selected maxima}

Choose a sign $\eta=\pm1$, a set $S$ of arrows met by every cycle
under consideration and a common level $r$. Write $w_i$ for the arrow
at time $i$. Put
\[
 z_i=\eta Z_i-\max_{j:\,w_j\in S}\eta Z_j+r .
\]
Then $z_i\le r$ on $S$ with equality somewhere. There is no initial
bound off $S$.

Use upper endpoints $[\,\cdot\,]$ on a parameter rectangle, retaining
strictness. For an arrow $w$ use the four step bounds
\[
 A_w=[\eta(\mu-f)],\quad B_w=[\eta(f-\mu)],\quad
 C_w=[\eta(J-U)],\quad D_w=[\eta(U-J)] .
\]
An arrow cap $K_w$ starts at $r$ on $S$ and $+\infty$ elsewhere.
Vertex bounds $H$ start at $+\infty$. One pass forms
\begin{equation}\label{two:arrowupdate}
 t_w=\min\{K_w,H(a),H(e),H(b)+A_w,H(c)+C_w\}.
\end{equation}
For each role $a,b,c,e$ take the maximum, respectively, of
$t_w,t_w+B_w,t_w+D_w,t_w$ over the arrows in that role. Replace
each vertex bound by the minimum of its old value and its two role
maxima. Equation \eqref{two:walk} proves \eqref{two:arrowupdate}, and each actual
incidence has both representations. Thus all updates are valid.

\medskip\noindent
\textit{Synchronized rows.}
After up to $72$ passes, stopping a batch at stationarity, freeze
$t$. For arrows $h,i,j$ in consecutive rows, with
$e_h=c_i$ and $e_i=c_j$, let
\[
 Q(i,j)=\min(t_i,t_j+D_j),\qquad
 Q(h,i,j)=\min(t_i,t_h+C_i,t_j+D_j).
\]
Both expressions bound the value at the center $i$. For a tuple $v$
with center $i$, let $w$ range over the tuples obtained by a simultaneous
horizontal step in the indicated direction, maintaining all vertical
matches. If $k$ is the center of $w$, set $X^+=A_i$, $X^-=B_k$.
Inductively define $Q_0^\pm=Q$ and
\[
 Q_{\ell}^\pm(v)=\min\left\{Q(v),\,\max_w
      \big(Q_{\ell-1}^\pm(w)+X^\pm\big)\right\},\qquad
 Q_*=\min(Q_L^-,Q_L^+).
\]
An empty maximum represents impossibility. A true tuple has both
extensions, so induction gives valid bounds. Lower $K_i$ separately
by taking its minimum with each of
\[
 \max_j Q_*(i,j),\qquad \max_h\big(Q_*(h,i)+C_i\big),
 \qquad \max_{h,j}Q_*(h,i,j).
\]
One may skip a triple if either of its pair bounds already suffices.
All caps are retained for the next batch. Once every selected $t_w$
is strictly below $r$, a maximizing occurrence is impossible.

\begin{proposition}[Computer-assisted]\label{two:region}
Under the hypotheses of Theorem~\ref{two:main}, if $\mu>1/10$ then
\begin{equation}\label{two:reduced}
 1/10<\mu<3/20,\qquad 1.06<J<2 .
\end{equation}
\end{proposition}
\begin{proof}
By Theorem~\ref{two:th:fifth} we have $1/10<\mu<1/5$ and
$1<J<13/4$. We describe the checks and then their coverage.

\medskip\noindent
\textit{The intervals below three.}
Use base length $7$ and $13$ history steps, giving $359222$
horizontal vertices, $7711$ vertical vertices and $961999$ arrows.
Select sites by membership of $e$ in a fixed subset of the vertical
vertices. The two complements are listed in \textit{selected7.txt}.
The checker finds the longest horizontal path of unselected arrows,
of length $g$, by iterating reachable sets from all vertices. Thus
selected sites exist. Subtract the maximum of $Z$ on them.
Initialize selected vertical bounds to zero and all others to $g+1$.
These are valid because every site follows a selected one within
$g+1$ horizontal steps and one step increases $Z$ by at most one. After $100$ passes,
count the selected arrows with weak bound zero.
\[
\begin{array}{ccrrrr}
\mu & J &\text{selected vertices}&g&\text{possible maxima}&
 \text{internal}\\ \hline
(0.10,0.20)&[2.9,3]&6894&12&30&14\\
{}[0.12,0.20)&[2.7,3]&7521&7&19&12
\end{array}
\]
Every such arrow has $U=3$ and $c$ selected. For $J<3$ this raises
$Z$ at a selected site by \eqref{two:walk}, a contradiction. For $J=3$
the whole column is maximal. Its arrows lie within one strongly
connected component of the vertical graph of possible maxima.
The last column counts arrows internal to these components.
In each component the internal arrows share a forbidden column
mark, again impossible. This proves both interval claims.

\medskip\noindent
\textit{Vertex tests.}
For $0.17\le\mu<0.2$, $1<J\le1.03$ use D with positive sign
and the reference vector construction of Theorem~\ref{two:th:fifth}.
After $36$ passes every vertex lies strictly below its initial
bound.

For $0.15\le\mu<0.2$ on $[2.4,2.6]$ and $[2.6,2.7]$ use the
same vertex reference test on F, with positive
sign. It gives strict decrease in $59$ and $6$ passes, respectively.

\medskip\noindent
\textit{Pairs and triples.}
An upper bound $c/1000$ has integer code $2c$ if weak, $2c-1$ if
strict. Negate an upper code for the opposite quantity to obtain
a lower code. The sum of upper codes $v,w$ is
$v+w+\mathbf1_{\{v,w\ {\rm both\ odd}\}}$, with $+\infty$ absorbing.
In particular $-1$ is already a strict drop from zero. No rounding
of a parameter rectangle is required.

The following checks use all arrows, $r=0$, and sign $+$ except on
R, where the sign is $-$. The table gives the initial floor code $M$,
the horizontal radius $L$, the number of vertex batches and the final
largest code after all cuts. Write $I_1=[0.16,0.19)$, $I_2=[0.15,0.16)$ and
$I_3=(0.10,0.12)$.
\begin{center}
\small
\begin{tabular}{clcrrrr}
\toprule
Graph&$\mu$&$J$&$M$&$L$&Batches&Peak\\
\midrule
F&$I_1$&$(1,1.1]$&$-4000$&10&28&$-1$\\
F&$I_1$&$[1.1,1.2]$&$-4000$&10&11&$-2$\\
F&$I_1$&$[1.2,1.4]$&$-4000$&10&12&$-162$\\
F&$I_1$&$[2.2,2.4]$&$-3200$&7&18&$-300$\\
F&$I_2$&$(1,1.1]$&$-4000$&10&27&$-1$\\
F&$I_2$&$[1.1,1.2]$&$-3200$&8&36&$-2$\\
F&$I_2$&$[1.2,1.4]$&$-3200$&8&32&$-102$\\
F&$I_2$&$[2.2,2.3]$&$-3100$&6&24&$-400$\\
F&$I_2$&$[2.3,2.4]$&$-3100$&6&13&$-202$\\
R&$[0.15,0.19)$&$[1.4,2.2]$&$-3400$&6&24&$-200$\\
\midrule
D&$(0.10,0.125]$&$(1,1.06]$&$-5400$&9&46&$-1$\\
D&$[0.125,0.15]$&$(1,1.06]$&$-5400$&9&16&$-1$\\
G&$(0.10,0.15)$&$[2,2.1]$&$-5200$&10&39&$-1$\\
G&$(0.10,0.15)$&$[2.1,2.2]$&$-4100$&10&36&$-1$\\
G&$(0.10,0.15)$&$[2.2,2.3]$&$-3600$&10&31&$-3$\\
G&$(0.10,0.15)$&$[2.3,2.4]$&$-3600$&10&17&$-1$\\
G&$(0.10,0.15)$&$[2.4,2.5]$&$-3600$&10&11&$-3$\\
G&$(0.10,0.15)$&$[2.5,2.6]$&$-3600$&10&5&$-3$\\
G&$(0.10,0.15)$&$[2.6,2.7]$&$-1600$&6&26&$-103$\\
G&$I_3$&$[2.7,2.8]$&$-2000$&6&19&$-3$\\
G&$I_3$&$[2.8,2.9]$&$-2000$&6&10&$-3$\\
\bottomrule
\end{tabular}
\end{center}

On D use only pairs and require the increment bound on both signals
of each lag edge in adjacent columns. This follows from
$f_i-f_{i-1}=1-\#\{j:j+q_j=i\}$ and translation. On R and on the
last two F rows start triples after two pair-only rounds. Other rows
use both tests immediately. For speed, skip pairs for $t_i<M$ and
triples for $t_i\le M$. Raise their respective outer maxima to at
least $M-2$ and $M$. In the recursion a branch adding code $x$
need only improve the current maximum $b$ if its child exceeds
$b-x-2$. Thus raising smaller child bounds to that threshold is safe.
The floor schedules and an extra test on G are given below.

In the strip calculations each rectangle starts afresh. In graph D
the floor stays fixed. For R and the last two F rows in the table,
lower the floor by $500$ after a round with fewer than $100$
improvements. For the other F rows and for G the threshold is $40$.
The final argument of each strip check specifies the stopping value
for these adjustments. All such cutoffs are optional for correctness.

\medskip\noindent
\textit{A maximum above three.}
Work on the whole rectangle $0.10<\mu<0.20$, $3<J\le13/4$ with
F and $\eta=1$. Use zero-based arrow numbers throughout. Omit the
$1254$ arrows in \textit{omit.txt} from the maximum, retaining
$371394$. The checker verifies that none omitted has $f=-2$.
The omitted arrows remain available in every walk and every update.

To see that a selected arrow must occur, suppose the walk uses
only omitted arrows. Retain those internal to strongly connected
components of the omitted vertical graph. The check in
\textit{upper.cpp} gives $686$ tall arrows and $123$ short arrows,
all the latter at height three. No component contains both types.
There is a short input since the walk consists of rounds.
Every short input therefore has height three, and any column
containing one consists entirely of such inputs. On that column
$q_1=-2+p_3\le-1$ at the first tall move in local coordinates.
Consequently $f_0\le-1$ at every launch there. Since the omitted
arrows have $f\ge-1$, we have $f_0=p_0=-1$ throughout the column.
The next short height is three, so $T=4$. This propagates the
launch column by five and covers all times since $5\nmid d$.
This contradicts the presence of tall moves.

Take $r=-11$, with code $-22000$.

Use $25$ vertex batches separated by $24$ pair and triple rounds of
radius $8$. Start the floor at $-23500$. From the second round
onward, subtract $1000$ after a round with fewer than $1300$ total
improvements, counting a pair and a triple improvement separately.
The resulting counts are
\[
\begin{array}{c|rrrrrr}
\text{Batch}&1&5&10&15&20&25\\ \hline
\text{Passes to date}&33&144&267&408&511&607\\
\text{Possible selected maxima}&2585&512&269&71&38&20
\end{array}
\]

\medskip\noindent
\textit{Checking a rectangle at equality.}
For each remaining candidate at the origin, use columns $-12$ through
$12$ and rows $-3$ through $3$. At a site $(s,t)$ add upper step
bounds for $z_0-z_{s+td}$ along the center row to column $s$ and
then within that column to row $t$. Add the frozen arrow bound at the
site. A result below $r$ precludes equality at the origin.
Grow the central column in row order $0,1,-1,2,-2,3,-3$. After
each addition test whether the current rows can extend together
twelve steps in each direction. Every true maximizing occurrence
passes each partial test. Sixteen candidates fail, leaving arrows
$342829,342830,342832,342834$, all with horizontal source $118411$.

\medskip\noindent
\textit{The forced tail.}
Start with that source and $q_0'=-11$. Given the current vertex,
an incoming arrow $w$ is possible at step $k$ only if
\[
 q_k'=q_{k-1}'-f(w)+1/10,\qquad t_w>q_k' .
\]
Here $t_w$ is read as an endpoint in real units. Indeed $z_0=q_0'$
and $z_{-k}=z_{1-k}-f(w)+\mu>q_k'$ by induction.
The checker finds exactly one incoming arrow each time. In backward
order the three initial arrows are $342823,342849,342584$.
They are followed by
\[
342561,\ 342553,\ 342531,\ 342523,\ 342516,\ 342512,\
368756,\ 348866,\ 343915,\ 342585 .
\]
After steps $3$ and $13$ the vertex and threshold are identical,
namely $(118323,-11.7)$. The same necessary test forces the ten-arrow
block forever. Its sum of outputs is one. Each repetition therefore
increases $z$ in the backward direction by $10\mu-1>0$, contradicting
periodicity.

\medskip

\noindent
\textit{An extra check for G.}
For the first two G intervals apply the rectangle test just described
with $r=0$ after batches numbered $1$ modulo $5$ and after batch $39$,
whenever the number of equality candidates is at most $18$ on
$[2,2.1]$ or at most $6$ on $[2.1,2.2]$. Its proof uses only
the step bounds of the current box. If equality fails, retain a
strict cap with code $-1$ there. Use seven rows and radius $12$, increasing to eleven
rows and radius $16$ on $[2,2.1]$ once at most four candidates remain.
A search stopped at its work limit leaves that candidate in place.

On $[2,2.1]$ the tests at batches $11,16,21$ reduce the count from
$12$ to $5$, then $3$, then $2$. The two survive batches $26,31,36$.
Batch $39$ excludes both in $58\,560\,191$ horizontal calls, below
the limit of $80\,000\,000$. On $[2.1,2.2]$ batch $26$ removes
three of five candidates and batch $36$ excludes the last two.

\medskip\noindent
\textit{Coverage.}
The forced tail excludes $J>3$. The two selected-vertex checks
on G exclude $2.9\le J\le3$ and give $\mu<0.12$ for $2.7\le J\le3$.
The last two rows for G in the longer table thus also exclude
$2.7\le J<2.9$.

It remains to consider $1<J<2.7$. If $\mu\ge0.19$,
Theorem~\ref{two:th:fifth} leaves only $1<J<1.03$ in this range.
The vertex test on D excludes that interval, so $\mu<0.19$.
For $0.15\le\mu<0.19$ the first ten rows of the longer table
cover $(1,2.4]$ in $J$, and the two vertex tests on F cover
$[2.4,2.7]$. Now $0.10<\mu<0.15$. Graph D excludes $1<J\le1.06$
and the first seven rows for G exclude $2\le J\le2.7$.
\end{proof}

\section{Strips of unrestricted length}\label{two:strip}

We finish the proof of Theorem~\ref{two:main}. Only the rectangle
\eqref{two:reduced} remains. The tests in the preceding section
look a fixed distance to the right and left. Here the number
of rows is fixed, and each row can transmit bounds through an
arbitrary number of horizontal steps. We use the forward graph G
of Subsection~\ref{two:graphs} with $961\,999$ arrows.

\textit{Strip graphs.}
The left, right, lower and upper vertices of an arrow are
$a,b,c,e$, respectively. Put $G_1=G$ and $w^1_i=w_i$. Suppose time $i$ uses the arrow $w^k_i$ of
$G_k$ and \eqref{two:match} holds at level $k$. An arrow of $G_{k+1}$ is a
pair $(X,Y)$ of arrows of $G_k$ such that the upper vertex of $X$ is
the lower vertex of $Y$. It inherits $f,U$ from $Y$. Its left and right
vertices are the pairs of left and of right vertices of $X$ and $Y$.
Its lower vertex is $X$ and its upper vertex is $Y$. Let time $i$ use
\[
 w^{k+1}_i=(w^k_{i-d},w^k_i).
\]
Then \eqref{two:match} holds at level $k+1$. For the second equation, both
sides are $w^k_{i-d}$. Thus an arrow of $G_k$ describes $k$ consecutive
rows at one column, and a horizontal walk in $G_k$ is a strip of $k$
rows. Figure~\ref{strip:fig} shows the first lift. There is no bound on the strip length.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
 \foreach \s/\y in {0/0,1/1.6}{
  \foreach \j in {0,1,2}{
   \pgfmathtruncatemacro{\tint}{6+8*\j}
   \node[draw,minimum width=24mm,minimum height=7.5mm,fill=black!\tint] (V\s\j) at (3.8*\j,\y) {};
  }
  \draw[->] (V\s0) -- (V\s1);
  \draw[->] (V\s1) -- (V\s2);
 }
 \node at (V00) {$w_{i-d}$};
 \node at (V01) {$w_{i+1-d}$};
 \node at (V02) {$w_{i+2-d}$};
 \node at (V10) {$w_i$};
 \node at (V11) {$w_{i+1}$};
 \node at (V12) {$w_{i+2}$};
 \foreach \j in {0,1,2}{
  \draw[->] (V0\j) -- (V1\j);
 }
 \node[left=3pt of V10] {$Y$};
 \node[left=3pt of V00] {$X$};
\end{tikzpicture}
\caption{A two-row strip. Each shaded column is a pair $(X,Y)$.
Horizontal arrows match $b$ to $a$ and vertical arrows match $e$
to $c$. The indices may coincide modulo the period.}\label{strip:fig}
\end{figure}

\medskip\noindent
\textit{Bounds.}
Let $z_i=Z_i-C$ for a constant $C$ chosen below. For a box of parameters
$(\mu,J)$ and an arrow $w$ let $A_w,B_w,C_w,D_w$ be the upper endpoints
of $\mu-f$, $f-\mu$, $J-U$ and $U-J$ on the box, with strictness
recorded as above. For each level keep a finite list of
stored arrows. A stored arrow $w$ has a number $t_w$ with
\[
 z_i\le t_w\quad\text{whenever }w^k_i=w .
\]
A time $i$ is \emph{stored} at level $k$ if $w^k_i$ is in the list. For
the other times maintain the following bounds at the indicated
vertices. A value of $-\infty$ means that the case does not occur.
\begin{align*}
 \alpha(x)&\ge z_i &&\text{if } a_i=x \text{ and } i \text{ is not stored},\\
 \beta(x)&\ge z_{i+1} &&\text{if } b_i=x \text{ and } i \text{ is not stored},\\
 \gamma(v)&\ge z_{i-d} &&\text{if } c_i=v \text{ and } i \text{ is not stored},\\
 \delta(v)&\ge z_i &&\text{if } e_i=v \text{ and } i \text{ is not stored}.
\end{align*}

\begin{lemma}[Passes]\label{two:pass}
Let $H(x)$ and $V(v)$ bound $z_i$ at all times with $a_i=x$ and
$e_i=v$, respectively. Then $t_w$ may be replaced by
\[
 \min\{t_w,\ H(a_w),\ V(e_w),\ H(b_w)+A_w,\ V(c_w)+C_w\},
\]
and afterwards $H$ and $V$ by their minimum with
\begin{align*}
 &\min\bigl\{\max(\alpha(x),\max_{a_w=x}t_w),\
        \max(\beta(x),\max_{b_w=x}(t_w+B_w))\bigr\},\\
 &\min\bigl\{\max(\delta(v),\max_{e_w=v}t_w),\
        \max(\gamma(v),\max_{c_w=v}(t_w+D_w))\bigr\}.
\end{align*}
\end{lemma}
\begin{proof}
By \eqref{two:walk} and \eqref{two:match}, $z_i=z_{i+1}+\mu-f_i$ with
$a_{i+1}=b_i$, and $z_i=z_{i-d}+J-U_i$ with $e_{i-d}=c_i$. This gives
the first claim. For $H$ consider a time with $a_i=x$ and ask whether
$i$ is stored, and then whether $i-1$ is stored. For $V$ consider a
time with $e_i=v$ and ask the same for $i$ and $i+d$. Each question
gives a valid upper bound.
\end{proof}

\begin{lemma}[Next level]\label{two:lift}
For stored $X,Y$ of $G_k$ with $e_X=c_Y$ put
$Q(X,Y)=\min(t_Y,t_X+C_Y)$. Store any set of these pairs at level
$k+1$ with $t_{(X,Y)}=Q(X,Y)$, and call the other pairs discarded. The
following numbers are valid at level $k+1$, where empty maxima are
$-\infty$.
\begin{align*}
 \alpha'(x,y)&=\max\Bigl\{\alpha(y),\ \max_{a_Y=y}\min(t_Y,\alpha(x)+C_Y),\
   \max_{\text{disc.}}Q(X,Y)\Bigr\},\\
 \beta'(x,y)&=\max\Bigl\{\beta(y),\ \min\bigl(\max_{b_Y=y}(t_Y+B_Y),\,
   \max(\beta(x)+\max_{a_Y=y}C_Y,\alpha(y))\bigr),\
   \max_{\text{disc.}}(Q(X,Y)+B_Y)\Bigr\},\\
 \gamma'(X)&=\max\Bigl\{\min(t_X,\gamma(e_X)),\
   \max_{\text{disc.}}\min(t_X,Q(X,Y)+D_Y)\Bigr\},\\
 \delta'(Y)&=\max\Bigl\{\min(t_Y,\delta(c_Y)+C_Y),\
   \max_{\text{disc.}}Q(X,Y)\Bigr\}.
\end{align*}
Here the discarded pairs are those with left vertices $(x,y)$, with
right vertices $(x,y)$, with first part $X$, and with second part $Y$,
respectively.
\end{lemma}
\begin{proof}
There are three ways a time $i$ can be absent at level $k+1$.
First, $i$ can already be absent at level $k$. Second, $i$ can
be stored there while $i-d$ is absent. Third, both can be
stored with their pair discarded. These are the three terms of
$\alpha'$. In the second kind $z_{i-d}\le\alpha(x)$, hence
$z_i\le\alpha(x)+C_Y$ with $Y=w^k_i$. For $\beta'$ the first and third
kinds are direct. In the second kind $z_{i+1}\le t_Y+B_Y$ and
$z_{i+1-d}\le\beta(x)$. In particular this case may be
omitted if $\beta(x)=-\infty$. If $i+1$ is stored at level $k$, its arrow
starts at $y$ and $z_{i+1}\le\beta(x)+C_{w^k_{i+1}}$. Otherwise
$z_{i+1}\le\alpha(y)$. For $\gamma'(X)$ the time $i-d$ uses the stored
arrow $X$, so only the first and third kinds occur. For $\delta'(Y)$ the
time $i$ uses the stored arrow $Y$, so only the second and third occur.
\end{proof}

A stored arrow may be removed later. Its number then enters the
maxima $\alpha(a_w)$, $\beta(b_w)$, $\gamma(c_w)$, $\delta(e_w)$ as
$t_w$, $t_w+B_w$, $t_w+D_w$, $t_w$. Pairs containing it are removed at
the next level in the same way. Levels exchange information in both
directions. The bound $V(X)$ of the next level and $t_X$ concern
the same occurrences by \eqref{two:match}, so we may take their
minimum for both. Also $t_{(X,Y)}$ may be lowered to $Q(X,Y)$. All these operations preserve validity.

\subsection{Comparison with a ten-move word}
The last change is to center the primitive at an extremum which
depends on the current arrow. A fixed allowance outside a chosen
set lets us treat the boundary $\mu=1/10$ without shrinking the
test rectangles indefinitely.

\begin{lemma}[Allowance]\label{two:allow}
Let $S$ be any set of arrows of $G$ and $b\ge0$. Put $K_w=0$ for $w\in S$
and $K_w=b$ otherwise. For every cycle there is a constant $C$ such
that $z_i=Z_i-C$ satisfies $z_i\le K_{w_i}$ for all $i$, with equality
for some $i$. Hence one may start with $t_w=K_w$ at level one, and if
valid bounds satisfy $t_w<K_w$ for all $w$, no cycle has parameters in
the box.
\end{lemma}
\begin{proof}
Take $C=\max_i(Z_i-K_{w_i})$, which exists since the cycle is finite.
\end{proof}

We take for $S$ the arrows that lie on two-sided infinite walks in $G$
with $p$ equal to the repetition of $(-1,0,1,0,0,1,0,0,0,0)$ and
$f_i=p_{i+3}$. To find them, label arrows by all compatible phases
modulo ten and repeatedly remove those without an incoming or an
outgoing neighbor of the required phase. Ten arrows remain.
The choice of $S$ affects only whether the method succeeds.

With $b=0$ one takes the maximum over all positions. A positive
allowance is used in just one box, near $J=17/10$.

\subsection{The final exclusions}

\textit{Procedure.}
At level one all arrows are stored. At level $k\ge2$ we use
a floor $M_k$ to select strips for storage. In integer codes set
$o(w)=0$ at level one, and recursively
$o(X,Y)=\max(0,D_Y+o(X))$. Discard a strip $w$ when
$t_w+o(w)<M_k$. Here the sums for choosing strips are ordinary
integer sums. The choice can be arbitrary by Lemma~\ref{two:lift},
since discarded strips still contribute to the four bounds. A round relaxes levels
$1,2,\dots$ in turn by Lemma \ref{two:pass}, creating a level by Lemma
\ref{two:lift} when it is first needed, and then passes the bounds down.
The test $t_w<K_w$ is made at level one only. Floors, numbers of
passes and the division into boxes affect the running time and whether
a box closes. The verification files give the floors and pass
limits for each box. The correctness of the bounds holds for any
such choices.

We use the same integer codes as before, with strict lower
endpoint $\mu>1/10$ in every box that touches it.

\begin{proposition}[Computer-assisted]\label{two:boxes}
No eligible cycle with $\gcd(d,P,30)=1$ and $a\le2$ has $(\mu,J)$ in one
of the following $34$ boxes. Their union contains
$0.100<\mu\le0.150$, $1.06\le J\le2$.
\end{proposition}

\begin{proof}
For each box the check lowers every level-one arrow bound strictly
below its initial value. Lemma~\ref{two:allow} therefore excludes
the box. The parameters and sizes are as follows.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{llrrrcllrrr}
\toprule
$\mu$&$J$&$b$&$k$&$N$&&$\mu$&$J$&$b$&$k$&$N$\\
\midrule
$[0.125,0.150]$&$[1.060,1.280]$&0&3&9&&$(0.100,0.106]$&$[1.170,1.225]$&0&3&2\\
$[0.125,0.150]$&$[1.280,1.500]$&0&3&1&&$(0.100,0.106]$&$[1.225,1.280]$&0&3&2\\
$[0.125,0.150]$&$[1.500,1.720]$&0&3&2&&$(0.100,0.106]$&$[1.280,1.335]$&0&3&2\\
$[0.125,0.150]$&$[1.720,1.940]$&0&3&2&&$(0.100,0.106]$&$[1.335,1.390]$&0&3&2\\
$[0.125,0.150]$&$[1.940,2.000]$&0&3&2&&$(0.100,0.106]$&$[1.390,1.445]$&0&3&4\\
$[0.106,0.125]$&$[1.060,1.170]$&0&3&2&&$(0.100,0.106]$&$[1.445,1.500]$&0&3&2\\
$[0.106,0.125]$&$[1.170,1.280]$&0&3&2&&$(0.100,0.106]$&$[1.500,1.555]$&0&3&2\\
$[0.106,0.125]$&$[1.280,1.390]$&0&3&2&&$(0.100,0.106]$&$[1.555,1.610]$&0&3&2\\
$[0.106,0.125]$&$[1.390,1.500]$&0&3&2&&$(0.100,0.106]$&$[1.610,1.665]$&0&3&1\\
$[0.106,0.125]$&$[1.500,1.610]$&0&3&1&&$(0.100,0.106]$&$[1.665,1.692]$&0&3&2\\
$[0.106,0.125]$&$[1.610,1.720]$&0&3&2&&$(0.100,0.103]$&$[1.692,1.720]$&1.3&4&3\\
$[0.106,0.125]$&$[1.720,1.830]$&0&3&1&&$(0.100,0.106]$&$[1.720,1.775]$&0&3&2\\
$[0.106,0.125]$&$[1.830,1.940]$&0&3&2&&$(0.100,0.106]$&$[1.775,1.830]$&0&3&1\\
$[0.106,0.125]$&$[1.940,2.000]$&0&3&2&&$(0.100,0.106]$&$[1.830,1.885]$&0&3&2\\
$[0.103,0.106]$&$[1.692,1.720]$&0&3&2&&$(0.100,0.106]$&$[1.885,1.940]$&0&3&2\\
$(0.100,0.106]$&$[1.060,1.115]$&0&3&2&&$(0.100,0.106]$&$[1.940,1.995]$&0&3&2\\
$(0.100,0.106]$&$[1.115,1.170]$&0&3&2&&$(0.100,0.106]$&$[1.995,2.000]$&0&3&1\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Here $b$ is the allowance, $k$ the largest number of rows and $N$ the
number of rounds in the accompanying verification logs. The check
occasionally discards more strips during the first round, which can
change $N$. The box meeting $(1/10,17/10)$ on its lower edge uses
four rows. For that box the successive numbers of arrows still able
to attain equality are $8,1,0$. The other boxes use three rows. The listed intervals
include every common side needed to cover the stated region.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{two:main}]
Suppose $\mu>1/10$. Proposition~\ref{two:region} places $(\mu,J)$
in \eqref{two:reduced}, which is covered by the exclusions in
Proposition~\ref{two:boxes}. This is impossible.
\end{proof}

\addtocontents{toc}{\protect\OutlineGroup{The bounds at depth three}%
  {The $2/5$ and $1/3$ bounds hold. In the coprime case, the mean is strictly below $1/4$ and the $1/10$ bound remains open.}}
\section{An explicit intercept bound without an alphabet restriction}

The uniform error in Theorem~\ref{gap:th:uniform} suffices for limit
points. To bound the parameter range for individual cycles we
need a numerical constant. The following bound applies to either
parity and does not restrict the depth.

\begin{theorem}[Computer-assisted]\label{global:J}
On every eligible cycle with $\mu>1/10$ one has $J<32/5$.
\end{theorem}
\begin{proof}
Here the lift need only be sufficiently large. It may be even,
since no column argument or coprimality assumption is used in
this section. Write $A_i=R_i$ for the crossing area of Lemma~\ref{gap:lem:cuts}. Choose a periodic primitive $F$ with increment
$f_i-\mu$. Put
\[
 A_i=\sum_{j<i}(j+q_j-i)_++\sum_{j\ge i}(i-j-q_j)_+,
 \qquad X_i=F_i+A_i .
\]
Then $X$ has increment $q_i-\mu$, and $F_{i-d}=F_i+U_i-J$.
At short cuts $s$ put $B_s=X_s-2(y_s)_+$, normalizing $F$
so that the least such $B_s$ is zero. At a launch $s$ of height
$y$ the short-cut identity yields
\begin{equation}\label{eq:gb-in}
 F_{s-d+k}=B_s+3y-J+\sum_{j=0}^{k-1}p_j-k\mu.
\end{equation}

In a launch with $T$ tall moves put $g=-p_0$, $R=T-y$,
$Y=T-g$ and $n'=T+1$. Write $O=\sum(q_j)_+$, $H=\sum(-q_j)_+$
in local coordinates, and $w=2R+1-O$. Here $\delta_j=(u_j-r_j)_+$ is the loss at a tall move.
We use Lemma~\ref{even:lem:surplus} on a full run and
on the unprocessed suffix, where $\sum(q_j)_+\le\sum b_j$. They give $w\ge0$
and $w\ge 2R_0-O_0$ on every processed prefix, where the subscript
denotes prefix totals. Also
\[
 w\ge R-\#\{\delta_j>0\}-\#\{u_j=r_j\ge2\}
 \ge\sum_j(\delta_j-2)_+.
\]
Indeed each equality $u_j=r_j\ge2$ immediately precedes a
distinct loss of at least two. Consequently a loss of size at
least two without such a predecessor adds at least one more
to the last lower bound. Recall that a donor $q_j\ge v\ge2$
forces a loss at least two at the first subsequent visit to
level $v-1$, and a loss $e>0$ above level one forces a loss
at least $2e+2$ at the next lower level. Indeed, after the loss at level $r\ge2$
the level is $r+e-1$. At least $e$ further moves precede the
first visit to $r-1$. The $d+r+e$ original selections, the
new pile and at least $e$ further new piles qualify at this visit.
Here every new pile in a tall run is large enough, by
Theorem~\ref{even:th:high} on the lifted cycle.

\medskip\noindent
\textit{Paying for negative intervals from later rounds.}
Fix a site $t$ with $f_t>0$ in a round ending just before
the short cut $b$. Write $L=b-t$ and
$D=\sum_{j\ge b}(t-j-q_j)_+$. We claim
\begin{equation}\label{eq:gb-credit}
 B_b-D\ge0\quad(D=0),\qquad B_b-D\ge L-5\quad(D>0).
\end{equation}
For $D>0$ follow complete rounds from $b$ through the last
contributing round. In a round starting at $t+k$, let $h_j=(-q_j)_+$
and put
\[
 C=2y_++O-2Y_+-\sum_j\min(h_j,j).
\]
Here $y,Y$ are the starting and ending heights. A nonlaunch has
$C\le0$. On a launch $u_j\le j-g$ for $j\ge1$. If $g\ge y$,
there is no loss, $O=0$, and
$C\le2y-\lfloor y^2/4\rfloor\le\min(n',4)$.
If $g<y$, the first $g_+$ tall moves give
\[
 C\le1+2g-\lfloor g_+^2/4\rfloor\le\min(n',5).
\]
Both estimates use $\sum_{j=1}^a\min(j,a-j)=\lfloor a^2/4\rfloor$.
Replacing $j$ by $k+j$ in the minimum only decreases $C$, and
decreases it by at least $k$ in the last round since one
$h_j>k+j$. The resulting expression less $\mu n'$ is exactly
the increment of $B$ plus the round's contribution to $D$.
The lengths before the last round sum to $k-L$ for its starting
offset $k$. Summing and using nonnegativity of the final $B$
proves \eqref{eq:gb-credit}.

\medskip\noindent
\textit{Lower bounds at positive sites.}
Return to the round of $t$, starting at $s$. It launches with
$g<y$. Put $c=y-g\ge1$, so $Y=c+R$, and write
\[
 E=\sum_{s\le j<t}\min((q_j)_+,t-j).
\]
From the increments of $X$, subtract the crossing area $A_t$.
The negative terms from $[t,b)$ cost at most their full negative
sum. Earlier positive donors in this round leave exactly $E$
after subtracting their crossings. Hence
\begin{equation}\label{eq:gb-site}
 F_t\ge B_b-D+2c-1+w+E+\mu L .
\end{equation}
Let $m$ be the number of positive intervals covering $t$ before
cancellation. Then $E\ge m(m-1)/2$ and $m\ge f_t+\mathbf1_{D>0}$.
A covering donor of size $v$ implies $L\ge1$ plus all losses
from that donor onward, since its level is at least $v$ and
$t$ lies at most $v-1$ moves later. Thus $m\ge2,3,4$ implies
respectively $L\ge3,9,23$, by the losses $2,6,14$. For
$m\ge3$ we have $w\ge4$, and for $m\ge4$ we have $w\ge12$.

Number the tall positions by $i=j-g$ where $j$ is their usual
local offset. Positions with $i\le0$ have no positive donor
or loss. If $g<0$, prepend missing descending levels starting
at $c$, with zero donors. We thus have $Y$ positions starting
at level $c$, with $u\le i$. For $c=1$ there is just one.
For $c=2$, the first position has no loss, the second has
loss at most one. Any donor of size at least two requires at
least two earlier positive losses, including a loss at level
one of size at least two with no preceding equality at level
two before the first such donor. In the presence of such a donor, $w\ge1$, and $E\ge3$
if $m\ge2$ in this case.

It follows from \eqref{eq:gb-credit} and \eqref{eq:gb-site} that
\[
 \begin{array}{c|rrrr}
 \text{condition}&f_t\ge2&f_t\ge3&f_t\ge4&
 f_t=f_{t+1}=2\\\hline
 \text{strict lower bound for }10F_t&63&109&210&86
 \end{array}
\]
For the first entry, $m=2$ implies $D=0$ and
$2c-1+w+E\ge6$. For $m\ge3$ we have $c\ge2$ and $L-5>0$.
For the last entry with $m=2$, a covering donor of size at
least three already suffices by $w\ge4,L\ge9$. Otherwise
$q_{t-1}=q_t=2$. There is a loss above level one at or after
$t-1$. Indeed if the first level is two, the first move must
incur a loss, and if larger, a descent increases the selection
by at least one, forcing such a loss by level two. The next
lower level then incurs loss at least four, so $L\ge6$ and
$w\ge2$. Using $E\ge3$ for $c=2$ gives the entry.

\medskip\noindent
\textit{The minimum of the primitive.}
Suppose $J\ge32/5$ and take $t$ minimizing $F$. Then
$f_t=1$ by the increment bound and $0<\mu\le1/2$.
We prove $F_t>53/10$. If $D>0$, then $m\ge2$. For $L\ge4$
the bounds just proved for $2c-1+w+E$ give the result.
For $L=3$, equality $2c-1+w+E=6$ would require
$c=3,w=0,E=1$. The two covering donors force a loss of
two at level one at $t$ and the remaining levels are two and
one without further loss. Here $q_{t-1}=2$ supplies its last unit at $t$, and $q_t=1$.
A positive donor at $t+1$ would force another loss at $t+2$.
Thus the last two moves supply at most one positive unit in total. Hence $O\le1+2+1=4$, counting
$E$ before $t$, two units at $t$ and at most one thereafter. This contradicts
$O=2R+1\ge5$.

Assume now $D=0$. If $Y\le3$, then $O\le3$ by the initial
levels just described. Equation \eqref{eq:gb-in} at $b$ gives
$F_{b-d}=B_b+3Y-J\ge F_t\ge B_b+2Y-O+\mu L$, impossible.
For $Y\ge4$, if $2c-1+w+E\ge5$, the only issue is equality
with $L\le2$. In that case $O-E=2Y-5\ge3$. Three units in
the last two positions would require a covering donor of size
at least two, which forces $L\ge3$.

The only remaining possibility is $c=2$. In fact $w\ge2$ whenever
$c=2$ and a donor of size at least two occurs. To see this, suppose $w=1$.
The surplus $S=\sum(q_j-1)_+$ satisfies $S\le R-B$ where
$B$ counts positive losses, and $w\ge R-2B$, by the same
tall suffix counts. Thus $2R=O\le Y+S\le2+R+(R+1)/2$,
so $R\le5$. The first loss of one, the later loss of at
least two that reaches level two, and the forced loss of at
least two after the donor exhaust this budget. There can
only be one donor of size two, since a second such donor after the
forced loss would require a further loss. Then $O\le Y+1=8<10$. Hence when
$2c-1+w+E<5$ all donors have size at most one, giving
$w\ge R-1$ and forcing $Y=4$, $O=L=4$, $E=0$.
Consequently $F_t>B_b+44/10$. We need only consider $B_b<9/10$.
By \eqref{eq:gb-in} at $b$, the first two incoming letters have
sum greater than $-1$. Indeed $F_{b-d+2}\ge F_t$.
The first letter is nonpositive, since a positive one would
give $B_{\rm next}\le B_b+1+2g-\mu n'<0$ on this new round.
Hence it is zero and the second is nonnegative.

The small enumeration in \textit{global\_bound.py} below for
$y=4,g=0,B_b<9/10$ gives eight words. Those with second letter
nonnegative all begin $(0,0,1,2,2)$ or $(0,0,1,2,3)$.
In the first case \eqref{eq:gb-in} at offset three gives
$F_{b-d+3}<9/10+12-32/5+1-3/10=72/10$, contradicting the
lower bound $86/10$. In the second case the bound at offset
four is $9/10+12-32/5+3-4/10=91/10<109/10$. This proves
$F_t>53/10$ at the minimum.

\medskip\noindent
\textit{The minimum over short cuts.}
Choose $s$ with $B_s=0$. It launches since a nonlaunch strictly
decreases $B$. If $g\ge y$, applying \eqref{eq:gb-in} at $k=y$
and using $\sum_{j=0}^{y-1}p_j\le-y(y+1)/2$ gives
$J<3y-53/10-y(y+1)/2$, impossible. Otherwise
\[
 H+w+\mu n'\le1+2g,\qquad H\ge g_+(g_+-1)/2.
\]
Thus $0\le g\le5$, $H\le10$ and $w\le3$. Every loss is
at most five, so no donor reaches three. A positive donor at
level at least five would force $u\ge3$ within two descending
steps still at level at least three. Thus on the initial descent
through level five the offsets $u=m-d$ are nonpositive and
strictly increasing, so
$H\ge (y-5)_+((y-5)_++1)/2$. Hence $y\le9$.

For completeness the enumeration chooses each $u_j$ in order
and assigns $p_{K_j}=u_j-j+K_j$. It enforces the increment
bound between assigned positions. A branch is cut when
$10(H_{\min}+w_{\min})+n'_{\min}\ge10(1+2g)+b_0$.
Here $b_0=0$ for the minimum and $b_0=9$ for the earlier
eight-word test, where $H+w\le1$ and the same loss and donor
caps still apply. Before move $j$, $H_{\min}$ adds the
mandatory deficits through $g$ to the negative sum so far,
$n'_{\min}=y+1+R_0$, and $w_{\min}$ is the maximum of zero,
$2R_0-O_0$ and the sum of $(\delta_i-2)_+$ so far. At return
use the actual $w$. For each word at the minimum apply
\eqref{eq:gb-in} at all offsets $0\le k<n'$, using the
strict lower bounds for $10F$ proved above. The largest
remaining strict upper endpoints for $10J$ are
\[
\begin{array}{c|rrrrrrrrr}
 y&1&2&3&4&5&6&7&8&9\\\hline
 \text{words}&1&6&23&68&97&63&13&0&0\\
 \text{endpoint}&-24&5&34&55&64&63&28&-&-
\end{array}
\]
Every endpoint contradicts $J\ge32/5$, proving the result.
\end{proof}

\section{The two-fifths and one-third bounds at depth three}\label{sec:twofifths}
For the new case $a=3$ assume $\mu>0$. Work with an eligible cycle with at
least one of $d,P$ odd. We may lift the cutoff by a multiple of
$P$ using Lemma~\ref{gap:lem:lift} so that it is sufficiently
large and odd, preserving $p,f,\mu,J$. As in the proof of
Corollary~\ref{gap:cor:test}, avoid divisibility by any of $3,5$
that do not divide $\gcd(d,P)$. We use the notation of
Lemma~\ref{gap:lem:cuts}. In particular, the output is $f$ and
the input is $p$. By Proposition~\ref{gap:J}, $J>1$.

The implication~\eqref{two:low} rules out a full column of short
sites of height at most one. We will use this fact to exclude
short words in the input and output.

\subsection{The two-fifths bound}
\begin{theorem}[Computer-assisted]\label{thm:twofifths}
Suppose an eligible cycle has $\mu>0$, $a\le3$ and at least one of
$d,P$ odd. Let $N_j=\#\{0\le i<P:|p_i|=j\}$. Then
\[
               10P\mu+11N_2+34N_3\le4P.
\]
In particular $\mu<2/5$ at depth three, including when
$15\mid\gcd(d,P)$.
\end{theorem}
\begin{proof}
For $a\le2$ use Theorem~\ref{two:th:twosignal}, since $N_3=0$ and $16N_2\ge11N_2$.
Lift to a large odd cutoff as above. At depth three,
$Y_*\le7$ and $q_i\le2$ by the height calculations in
Lemma~\ref{two:depth3}. Those calculations use only positive
mean and the depth for these two bounds. Hence $p,f\in[-3,2]$,
and the reset formula bounds the number of tall moves per round by ten.

The verifier \textit{proof.cpp} generates the rounds with these new limits. At a short site,
$-3\le x\le0$, $-3\le y\le7$, and $x<0$ requires $y\le1+x$.
Read $p_0\le y+1$ and then the inputs $p_{K_j}$ in the order of
the round permutation, checking rises of at most one against all
assigned letters. Discard a partial round at level $r_j$ if
$p_0+j+r_j-1>7$, since at least $r_j$ tall moves remain.
Use the first return to a short site and require $q_j\le2$.
There are $66\,766$ rounds after rejecting those whose internal
output falls below $-3$. Later rounds can only decrease this output.

At a short cut $i$ record the multiset of positive values
$i-j-q_j$ for $j\ge i$. Its size is at most five, since at
$i-1$ there are at most two positive crossings and $f_{i-1}\ge-3$.
Given a terminal multiset $u$ and a round of length $n$, subtract
$\#\{v\in u:v\ge n-j\}$ from the internal output at local offset $j$.
The initial multiset consists of the positive $v-n$ from $u$ and the
positive $-j-q_j$ in the round. Generate backwards from empty
multisets at all terminal pairs, imposing the size and output bounds.
Starting sufficiently far ahead on a true path gives the exact
multisets after the maximum negative reach. Omitted contributions
can only shorten the multisets and raise outputs, which remain at
most two. Removing dead ends leaves $188$ states and $2\,279\,936$ arcs.

Call a two-move round of height one $C$ or $B$ when both its
signals are $01$ or $00$, respectively. We exclude $C^6$ and
$BC^5$. The key is to keep two extra letters on the left.
Start with all $28$ words
\[
  u v\,0b\,(01)^5,\qquad b\in\{0,1\},\quad
  -3\le u,v\le2,\quad -1\le v\le u+1 .
\]
For each word $w$ take all length-$14$ path windows with output $w$,
allowing partial rounds at either end and checking the rise bound
on the input. Add each input word to the set and iterate to closure.
Mark an input word bad if any such match fails to have a short
site of height at most one at offset ten, numbered from zero.
The $6\,716$ words give $13\,381$ distinct input-output pairs.
None of the $1\,659$ bad words belongs to the $161$ words admitting
a match as output.

On a true path each input occurs as output one translate earlier.
Thus neither motif can occur, since either would yield a whole
column of low short sites at offset ten by periodicity.
The implication~\eqref{two:low} propagates this property two
columns to the right, covering all positions for odd $d$ and
contradicting positive mean.

Give a round the sum of the letter weights
\[
 10f-4+11\mathbf1_{|f|=2}+34\mathbf1_{|f|=3}+v(p)-v(f),
 \qquad (v(-3),\ldots,v(2))=(-31,-22,0,0,-10,-20).
\]
A memory in $\{0,\ldots,5\}$ increments on $C$, resets to one on
$B$ and to zero otherwise. Reject an increment to six. This removes
precisely the two motifs, so each admissible periodic path has a
periodic lift. Keep only the largest weight for a given pair of
endpoints and memory action. On the resulting $80\,459$ arrows
start $H_0=0$ and update simultaneously by
\[
 H_{k+1}(t)=\max\bigl(\{H_k(t)\}\cup
      \{H_k(s)+w(e):e\colon s\to t\}\bigr).
\]
The checker obtains $H_8=H_7$ and $\max H_7=183$. Summing the
arrow inequalities around a period cancels the potential and the
$v$ terms, proving the claim.
\end{proof}

\subsection{A labeled graph for two more bounds}\label{sec:graph}
At depth three we impose all the restrictions derived in
Lemma~\ref{two:depth3}. In addition to $Y_*\le7$ and
$-3\le p,f\le2$, losses occur only at level one and a displacement
of two only at level two. Twos in either signal are at distance
at least five.

The program \textit{fg.cpp} lists the rounds of length at most
eleven, since $p_0+T\le7$. The short pairs are $x=0$ with
$-3\le y\le7$, or $-3\le x<0$ with $-3\le y\le x+1$, as before. Impose the preceding restrictions on the input within
the round and apply the recurrences. At a short cut $i$ store
the multiset of positive $i-j-q_j$ for $j\ge i$. Its size is
at most five since $f_{i-1}\ge-3$ and at most two positive
intervals cover a site. Assemble rounds backwards with these
multisets as described in the proof of Theorem~\ref{thm:twofifths}.
The short-cut formula gives $U_i=x_i+y_i$ plus the sum of this
multiset. Use $U_{i+1}-U_i=p_i-f_i$ within a round.

There are $62\,375$ bare rounds and $2\,138\,775$ assembled
arcs, of which $2\,078\,465$ remain after removing dead ends.
Delete an arc if its input does not occur in the output of any
path of the current graph, allowing partial rounds at either end.
The test in \textit{fac.inc} uses internal factors and concatenations
of a suffix, zero or more whole rounds and a prefix.
A true occurrence always has a matching output $d$ moves earlier.
With trimming after each pass the counts are
\[
 1\,694\,151,\quad1\,617\,030,\quad1\,609\,230,\quad
 1\,606\,545,\quad1\,606\,237,\quad1\,606\,237 .
\]
Split arcs into moves, sharing identical suffixes ending at the
same vertex. The terminal $U$ and the remaining pairs $(p,f)$
determine $U$ throughout such a suffix. Each move carries $p,f,U$
and its short height, with $9$ denoting a tall site. Alternately
merge vertices with identical labeled predecessor lists and
identical labeled successor lists, retaining the other endpoints.
Every true path maps to a path after a merge. The resulting graph
\textit{h72} has $33\,542$ vertices and $106\,003$ arrows.

\Needspace{9\baselineskip}
\subsection{The one-third bound}\label{sec:depththreebound}

\begin{theorem}[Computer-assisted]\label{thm:depththreebound}
Suppose an eligible cycle has $\mu>0$, $a\le3$ and
$\gcd(d,P,10)=1$. Write $N_j=\#\{0\le i<P:|p_i|=j\}$. Then
\[
             3P\mu+2N_2+10N_3\le P .
\]
In particular at depth three, $\mu\le 1/3-10/(3P)$.
\end{theorem}

\begin{proof}
For $a\le2$ apply Theorem~\ref{two:th:twosignal}. For $a=3$ use the labeled graph with $33\,542$ vertices and
$106\,003$ arrows. The checker \textit{third.cpp} takes this graph
as input. The lift can be chosen with $d$ odd and $5\nmid d$.
The periodic primitive identities give
\[
 Z_{i-d}-Z_i=U_i-J.
\]
Summing on each column at spacing $d$ shows that its mean of $U$
is exactly $J$.

Call an arrow special if it is short of height three, $p=f=-1$
and $U=3$. We first exclude a whole column of special arrows.
Such a column gives $J=3$. Start with all three special arrows,
extend the paths to the left by one move, enforcing the rise
bound on both signals, and trim vertically. That is, delete a path
if its input word is absent among the output words, or its output
word is absent among the input words. Repeat the deletions to
stability. All actual vertical translates survive by periodicity.
For further left extensions it suffices to remember the first
arrow and both words. After each of five extensions with trimming
the respective counts of these records are
$3,4,8,8,6$. Of the six final records four begin with a special
arrow and two begin with $U>3$. Since the column five moves to
the left also has mean three, all of its sites are special.
Propagation by five now covers every column, contradicting
$\mu>0$. A whole column of low short sites, of height at most
one, is also impossible by the implication~\eqref{two:low}
and oddness of $d$.

We next exclude 38 signal words. Given an output word, take all
paths with that output, imposing the rise bound and the spacing
of at least five between occurrences of $2$ on the input. The
spacing follows from Lemma~\ref{two:depth3}. Add the input words and iterate to
closure, then trim the paths vertically as above. If the starting
word occurs, every translate by a multiple of $d$ occurs in
this calculation. Thirty of the words listed in the checker
admit no path at the first step. For the remaining eight write
$B=00$, $C=01$, $A=(-1,0,1,1,1)$, $D=(-1,0,1,1,0)$ and
$E=(-1,0,0,1,1)$. In the first two rows prefix the indicated word
by each possible pair $uv$ with $-3\le u,v\le2$ and $-1\le v\le u+1$.
The last column gives a common site of the surviving paths,
with offsets numbered from zero in the extended word.
\[
\begin{array}{c|r@{\quad}r@{\quad}r|l}
 \text{Word}&\text{Signals}&\text{Paths}&\text{After trim}&\text{Obstruction}\\ \hline
 C^6          &2645& 7132&18&\text{low at }4\\
 BC^5         &2681& 7562&41&\text{low at }4\\
 C^4BC^2      &3176& 8273&18&\text{low at }4\\
 BC^3BC^2     &3176& 8273&18&\text{low at }4\\
 BC^4BC       &4498&12814&18&\text{low at }4\\
 A^4          &3392& 5148& 3&\text{special at }5\\
 DA^3         &5260&10248& 3&\text{special at }5\\
 EA^3         &3384& 5112& 1&\text{special at }0
\end{array}
\]
Each obstruction contradicts one of the column exclusions.

On the horizontal graph remember the longest suffix of the input
so far which is a proper prefix of an excluded word, allowing the
empty word. Reject completed words. Starting at every vertex
with empty memory and closing under the updates gives
$432\,923$ vertices and $1\,265\,553$ arrows. Every actual cycle
lifts to a periodic path since the memory is determined by a bounded
past. Give an arrow of input $p$ and output $f$ the weight
\[
 \begin{gathered}
 w=3f-1+v(p)-v(f)+2\mathbf1_{\{|f|=2\}}+10\mathbf1_{\{f=-3\}},
 \\
 (v(-3),\ldots,v(2))=(-8,-4,0,0,-2,-5).
 \end{gathered}
\]
Starting at zero, update $H(t)\gets\max(H(t),H(s)+w)$ in place
on each arrow $s\to t$. After 26 passes the maximum is 60 and
the checker verifies $H(t)\ge H(s)+w$ on every arrow.
Summing around the lifted path cancels both $H$ and the $v$
terms, since the signals are translates. This proves the theorem.
\end{proof}

\Needspace{9\baselineskip}
\section{Two intercept inequalities at depth three}\label{sec:coprime}
\begin{theorem}[Computer-assisted]\label{thm:coprime}
Suppose an eligible cycle has $a=3$, $\gcd(d,P,30)=1$ and $\mu>0$. Then
\[
 \boxed{80\mu+J\le23,\qquad 80\mu+9J\le47.}
\]
In particular $\mu<11/40$. If $\mu>1/10$, then $1<J<19/5$.
\end{theorem}
\begin{proof}
Use the graph of Subsection~\ref{sec:graph} and choose the lift
coprime to $30$. We add a third impossible column to the low and
special columns in Subsection~\ref{sec:depththreebound}.
Mark the four short arrows of height two with $p=f=0$ and $U=2$.
Three successive extensions to the left with vertical trimming
leave $3,1,1$ records respectively, the last beginning with a
marked arrow. Thus an entire column of marks propagates three
places to the left. Since $3\nmid d$, this forces $f=0$
everywhere, a contradiction.

\medskip\noindent
\emph{Why reversing the search helps.}
A word in one signal occurs in both. Starting with an output word
and listing possible inputs follows shifts by $-d$. Starting with
an input and listing possible outputs follows shifts by $d$.
The two searches can differ greatly before trimming. For the word
\[
                     1(001)^8
\]
use the second direction. Closure on \textit{h72} gives $720$ words
and $2\,683$ paths. After trimming, every path has the height-two
mark at offset one. This rules out the word at any period.

\medskip\noindent
\emph{The remaining exclusions.}
For the other 207 words in \textit{zbase} use the first direction,
including the two-letter extensions for $C^6$ and $BC^5$ as in
Subsection~\ref{sec:depththreebound}. Here $C=01$ and $B=00$.
The same test proves three further lists of 84, 65 and 9 words,
respectively, now rejecting an incoming word containing any
substring in the proved base list. The file alphabet
$\mathtt{c},\mathtt{b},\mathtt{a},0,1,2$ denotes $-3,-2,-1,0,1,2$.
The program \textit{words.cpp} checks each closure and the
empty set or a common forbidden column after trimming. Counting
the lists separately permits repetitions.

Remember the longest suffix of the signal so far that is a proper
prefix of a forbidden word, rejecting a completed word. Apply
the base list to $p$ and then to $f$, followed by the list
\textit{zz.words} to $p$. At each stage take horizontal strongly
connected components and merge equal labeled continuation or
predecessor lists. The three sizes are respectively
\[
 (41\,343,213\,413),\quad(43\,106,233\,183),\quad
 (43\,460,238\,163)
\]
in vertices and arrows. Each rejection and quotient preserves a
periodic image of every true path.

\medskip\noindent
\emph{Remembering the next letters.}
An arrow carries the ordered pair $(c,e)$ of input and output
histories. Start with single letters. Reverse the horizontal direction.
At a vertex split by the pair of preceding histories, append the
current letters and impose both signal rise bounds in the original
direction. Whenever a history has more than two letters and mean
below $1/10$, remove the oldest appended letter, repeating until
neither condition requires another deletion. This means that the
retained part is the suffix in the direction of traversal.
Keep a bit for each of the three column marks at each offset,
independently of any truncation. Take the intersection of the
marks if equal arrows are combined.

At every stage delete edges between distinct strongly connected
components in the horizontal graph or the vertical graph $c\to e$.
Delete a vertical component with a common mark at a common offset.
Iterate these tests to stability and merge horizontal vertices as
above. A true period gives a closed walk in each direction since
the input history at $i$ equals the output history at $i-d$.
Its translates would have the same forbidden column if a common
mark were present. Thus these tests are necessary. Use eight letters
including initialization, and restore the original horizontal
direction. The graph has $114\,343$ horizontal vertices, $541$
histories and $332\,501$ arrows. Apply \textit{vz6.words} and
\textit{vz7.words} successively to $p$, preserving the histories.
This leaves $114\,049$ horizontal vertices and $332\,418$ arrows.

\medskip\noindent
\emph{Two integer certificates.}
For $j=5,45$ use respectively the 541 integers in \textit{v5} and
\textit{v45} as a function $v$ of the history. Give a horizontal
arrow $s\to t$ the weight
\[
 w=100(400f+jU-100-3j)+v(c)-v(e).
\]
The potential iteration of Subsection~\ref{sec:depththreebound}
starting at zero gives the following exact checks in
\textit{projcheck.cpp}.
\begin{center}
\begin{tabular}{rcrr}
\toprule
$j$ & Passes with changes & $\max H$ & Required slack\\
\midrule
5 & 49 & $248\,183$ & $0$\\
45 & 56 & $369\,767$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The verifier checks $H(t)-H(s)-w\ge0$ on every arrow.
Both potential differences telescope over a period. Since
$\sum U_i=PJ$, this yields $400\mu+jJ\le100+3j$.
Dividing by five gives both inequalities. The strict bound on
$\mu$ uses $J>1$.

\medskip\noindent
\emph{The intercept cutoff.}
Assume $\mu>1/10$. The second inequality just proved gives
$J<(47-8)/9=13/3<32/5$. Suppose $19/5\le J\le32/5$.
Construct histories directly from \textit{h72}, now in the forward
direction, with the same three marks, the same memory rule and eight
letters. This gives $166\,521$ horizontal vertices, $501$ histories
and $657\,621$ arrows.

Use $z_i=\min Z-Z_i$, so $\max z_i=0$. For an arrow $s\to t$
with input and output histories $(c,e)$ the four values at
$s,t,c,e$ are
\[
 z_i,\quad z_i+\mu-f_i,\quad z_i+J-U_i,\quad z_i .
\]
Give all arrows upper bound zero and start the vertex bounds at
infinity. For each arrow lower its bound to the minimum of its
old bound and the four vertex bounds translated to its starting
level. In each translation take the upper endpoint of the added
quantity over the parameter rectangle. At each vertex take the
maximum supported value separately on the two sides, then the
minimum of these two maxima and the previous bound. Both sides
are required on a true path, so all bounds remain valid.
The code for an upper endpoint $k/1000$ is $2k$ when weak and
$2k-1$ when strict. When adding two codes add one extra unit if
both are odd. The lower endpoint convention follows by negation.

For $1/10<\mu\le11/40$ and the indicated $J$ interval,
\textit{solve.cpp} leaves no arrow with upper bound zero in at
most 150 passes. This contradicts $\max z_i=0$.
\end{proof}

\section{A strict quarter bound at depth three}\label{three:quarter}
The first inequality of Theorem~\ref{thm:coprime} reaches $1/4$
at $J=3$. We first exclude equality there by a correction depending
on the period. We then use an upper bound that varies with $3-J$
to treat the last interval below three.

\begin{theorem}[Computer-assisted]\label{main}
Every eligible cycle with $a=3$ and $\gcd(d,P,30)=1$ satisfies
\[
                    \boxed{\ \mu<1/4\ } .
\]
For $\mu>0$ we also have the following period corrections.
\begin{equation}\label{ineq}
 80\mu+J\le23-\frac{154}{P},\qquad
 80\mu+9J\le47-\frac{15}{P}.
\end{equation}
\end{theorem}

\begin{proof}[Proof of the period corrections]
We may suppose $\mu>0$.
We use the graph of Theorem~\ref{thm:coprime} with $114\,049$ horizontal
vertices, $541$ vertical labels and $332\,418$ arrows. Every true cycle
has arrows $w_i=(s_i,t_i,c_i,e_i)$ carrying $p_i,f_i,U_i$, with
$t_i=s_{i+1}$ and $e_{i-d}=c_i$. The periodic primitive $Z$ satisfies
\begin{equation}\label{z}
 Z_{i+1}-Z_i=f_i-\mu,\qquad Z_{i-d}-Z_i=U_i-J .
\end{equation}
In particular $\sum f_i=P\mu$ and $\sum U_i=PJ$. We also use $J>1$.

For $j=5,45$ use the horizontal potential $H_j$ and vertical potential
$v_j$ of Theorem~\ref{thm:coprime}. On an arrow $w=(s,t,c,e)$ the integer
\[
 r_j(w)=H_j(t)-H_j(s)-100(400f+jU-100-3j)-v_j(c)+v_j(e)
\]
is nonnegative. Summing over the period cancels both potential
differences, so
\[
 \sum_i r_5(w_i)=500P(23-80\mu-J),\qquad
 \sum_i r_{45}(w_i)=500P(47-80\mu-9J).
\]
Each sum is a multiple of $500$, since both $P\mu$ and $PJ$ are integers.

For one choice of $j$ set $b_0=r_j$. For an arrow $w$ let $\mathcal N(w)$
consist of four sets, its horizontal predecessors and successors and its
vertical predecessors and successors. The vertical arrows run from $c$
to $e$. Set
\[
 b_{k+1}(w)=\max\left(b_k(w),\ \max_{A\in\mathcal N(w)}\min_{v\in A}b_k(v)\right),
 \qquad \min\varnothing=+\infty.
\]
If $w$ occurs on the cycle then $b_k(w)\le\max_i r_j(w_i)$ for all $k$.
Indeed the arrows at offsets $-1,1,-d,d$ supply the four witnesses in
the induction step. This uses no distinctness of the four positions.

The program \textit{slack.cpp} reconstructs $H_j$ and performs 100
simultaneous iterations. The minimum of $b_{100}$ on arrows with
$p=-3$ is $76\,845$ for $j=5$ and $7\,142$ for $j=45$.
Depth three forces at least one such arrow. Rounding the two lower
bounds on the sums up to multiples of $500$ gives $77\,000$ and
$7\,500$, proving \eqref{ineq}.
\end{proof}

\subsection{Bounds on one and two rows}
Suppose now that $\mu\ge1/4$. From \eqref{ineq} we obtain
\begin{equation}\label{region}
 1<J<3,\qquad 0\le\mu-\tfrac14\le (3-J)/80 .
\end{equation}
The strict upper bound on $J$ is essential at $\mu=1/4$.
For a sign $\sigma\in\{1,-1\}$ and a specified allowance $K(w)$ define
\[
 z_i=\sigma Z_i-\max_\ell\{\sigma Z_\ell-K(w_\ell)\}.
\]
Then $z_i\le K(w_i)$ with equality somewhere. We seek valid upper
bounds $T(w)$ for $z_i$ whenever $w_i=w$. Start at $T=K$. Once
$T(w)<K(w)$ on every arrow, the region under test is excluded.

For an arrow use $A,B,C,D$ for upper bounds, respectively, on
$\sigma(\mu-f),\sigma(f-\mu),\sigma(J-U),\sigma(U-J)$.
These are the increments from $i+1$ to $i$, from $i$ to $i+1$,
from $i-d$ to $i$, and from $i$ to $i-d$ in \eqref{z}.

\noindent
\emph{A pass.}
Maintain vertex bounds $h(s_i)$ and $v(e_i)$ for $z_i$, initially
infinite. Replace $T(w)$ by the minimum of its current value and
\[
       h(s),\quad h(t)+A,\quad v(e),\quad v(c)+C .
\]
At a horizontal vertex $x$, lower $h(x)$ using both
$\max_{s=x}T$ and $\max_{t=x}(T+B)$. At a vertical vertex $y$, lower
$v(y)$ using both $\max_{e=y}T$ and $\max_{c=y}(T+D)$.
All four maxima include bounds for omitted arrows as described below.
These operations preserve validity by \eqref{z} and the two matching
conditions. Any finite number of passes suffices for a valid bound.

\medskip\noindent
\emph{Two rows.}
The arrow at $i$ in the second graph is $(X,Y)=(w_{i-d},w_i)$ with
$e_X=c_Y$. Its left and right vertices are $(s_X,s_Y)$ and $(t_X,t_Y)$.
Its vertical labels are $X,Y$. It carries the data of $Y$.
The matching conditions hold again, since the upper label at $i-d$
is the lower label at $i$. Initialize its bound using
\[
                    Q(X,Y)=\min(T(Y), T(X)+C_Y).
\]
The second graph's vertical bound at label $Y$ may start at $T(Y)$.
Conversely, that vertical bound always gives a bound on $T(Y)$ in the
first graph. This allows information to pass in both directions.

\medskip\noindent
\emph{Omitted pairs.}
The checker retains all one-row arrows. For a pair omitted with bound
$q$, it records the following contributions to the four vertex maxima.
\begin{center}
\begin{tabular}{lll}
\toprule
Vertex & Index & Contribution\\
\midrule
Left & $(s_X,s_Y)$ & $q$\\
Right & $(t_X,t_Y)$ & $q+B_Y$\\
Lower & $X$ & $q+D_Y$\\
Upper & $Y$ & $q$\\
\bottomrule
\end{tabular}
\end{center}
At the lower vertex we may also take the minimum with $T(X)$.
The empty maximum is $-\infty$. Contributions persist when bounds
are lowered. Only horizontal vertices incident with a stored pair
need to be represented. No new pair is added after the initial lift.

The test for initial storage is $Q+O_Y\ge M$ in raw integer codes,
where $O_Y=\max(0,D_Y)$. It is a choice of storage, with no inference
about feasibility. For each $Y$, list possible $X$ in decreasing
order of $T(X)$. The first omitted pair supplies the largest omitted
$Q$ for this $Y$. For fixed $X$ group $Y$ by $U_Y$ and $c_Y=e_X$.
If $(T(X)+C_Y)+O_Y<M$, the entire group is omitted. Otherwise the
omitted members have $T(Y)+O_Y<M$. Only the largest $T(Y)$ in the
appropriate group is needed. This follows from monotonicity of the
coded additions. The horizontal contributions are computed directly
at each represented vertex. When a stored pair is removed later its
current bound is recorded by the same four rules.

\subsection{The thirteen rectangles}
In these rectangles the upper endpoint $k/1000$ has code $2k$ if weak,
$2k-1$ if strict. Code a lower endpoint by negating the upper code
of its negative. In particular $2001$ as a lower endpoint means
$J>1$, and $503$ as an upper endpoint means $\mu<0.252$.
For upper bounds add the two codes, increasing their sum by one
when both are odd. This records strictness whenever either term
is strict. The four steps use the respective upper endpoints over
the rectangle, including the sign $\sigma$.

Use $K=0$ throughout. The lower code for $\mu$ is $500$, so the
line $\mu=1/4$ is included. In the table $u$ is the upper code for
$\mu$, and $l,r$ are the endpoint codes for $J$. A dash in the
floor column means that one row suffices. The last two columns
give the number of initially stored pairs and the number of one-row
arrows still capable of equality at the end of the first round.
\begin{center}
\small
\begin{tabular}{rrrrcrrr}
\toprule
 & $u$ & $l$ & $r$ & $\sigma$ & $M$ & Pairs & Remaining\\
\midrule
1&550&2001&2200&$+$&$-3300$&3\,996\,019&7\\
2&548&2200&2400&$+$&$-3000$&3\,209\,822&10\\
3&546&2400&2600&$+$&$-3000$&3\,206\,877&10\\
4&544&2600&2800&$+$&---&0&0\\
5&540&2800&3000&$-$&---&0&0\\
6&538&3000&4000&$-$&$-4500$&4\,179\,461&0\\
7&526&4000&4400&$-$&$-4400$&2\,092\,339&5\\
8&520&4400&4800&$-$&$-5300$&3\,920\,162&0\\
9&516&4800&5200&$-$&$-5900$&5\,444\,786&1\\
10&510&5200&5600&$-$&$-6000$&5\,345\,902&4\\
11&506&5600&5800&$-$&$-5900$&3\,686\,035&7\\
12&503&5800&5900&$-$&$-6300$&4\,738\,166&6\\
13&502&5900&5950&$-$&$-6200$&4\,100\,670&6\\
\bottomrule
\end{tabular}
\end{center}

These rectangles contain the part of \eqref{region} with
$1<J\le119/40$. Indeed, at the left endpoint $J_0$ of each
interval the upper constraint is $\mu\le(23-J_0)/80$, and the
constraint decreases with $J$. Each listed upper endpoint covers
that value. For the only strict upper endpoint, in row 12, we have
$(23-2.9)/80=0.25125<0.252$.

Each round starts with at most 350 one-row passes. If needed we
form or update the two-row bounds, perform at most 160 further
passes and return the vertical bounds to the first graph.
At the first lift there are two preliminary blocks of at most 6 and
15 passes. After each block the checker may remove pairs using
the rule for omitted pairs above with the current bound in place of $Q$.
A pass limit retains valid bounds regardless of convergence.
In every rectangle the equality count reaches zero by the second
round. The exact checks are in \textit{check.cpp} and
\textit{check\_regions.py}.

\subsection{The last interval}
Put $\delta=3-J$. The part still to check is contained in
\[
 0<\delta\le1/40,\qquad
 0\le\mu-1/4\le\delta/80.
\]
Take $\sigma=-1$. Set $K(w)=0$ for $U_w<3$ and $K(w)=1/2$ for
$U_w\ge3$. In this interval the four upper steps can be taken as
\[
 A=f-\tfrac14,\quad B=\tfrac14-f+\delta/80,\quad
 C=U-3+\delta,\quad D=3-U-\delta .
\]
Keeping the same $\delta$ in both vertical steps preserves their
cancellation. The horizontal allowance for $\mu-1/4$ now decreases
to zero with $\delta$.

\medskip\noindent
\emph{Ordered bounds.}
Represent $k/4+s\delta/80$, for integers $k,s$ with $|s|\le399$,
by the even code $2(799k+s)$. Use the preceding odd code for a
strict upper bound. This order is valid throughout the region
because $\delta>0$ and
\[
                  \tfrac14-799\delta/80\ge1/3200>0.
\]
For addition, first add constants and slopes, keeping strictness
if either summand is strict. If the slope exceeds $399$, the raw
code carries one unit to $k$ and subtracts $799$ from the slope.
This increases the bound by $1/4-799\delta/80$. If the slope is
below $-399$, replace it by $-399$ at the same combined $k$ and
make the bound strict. This also rounds upward, since $\delta>0$.
The resulting addition is nondecreasing for fixed second summand.
Indeed the raw sum is nondecreasing, and a negative overflow
replaces an initial segment at a given $k$ by the lowest strict
code there. The preceding block cannot exceed this code.
As before the floor comparison is only a storage rule.

The final check uses $M=-19\,176$, the code for $-3$. It starts
with $6\,794\,695$ pairs. The possible equality counts after the
one-row and two-row steps are $44,3$ in the first round and
$3,0$ in the second. Thus no maximum is possible. This excludes the
last region and completes the proof of Theorem~\ref{main}.\hfill$\square$

\addtocontents{toc}{\protect\OutlineGroup{Arbitrary depth and remaining cases}%
  {Exceptional rounds, short heights and runs of nonlaunches restrict any counterexample to four cases.}}
\section{Two exceptional rounds without a depth restriction}\label{sec:tworounds}

A round starts at a short move and ends just before the next one.
Call the following rounds exceptional, specifying the entire input
word $p$ in local coordinates, with $T$ tall moves after the short move.
\[
\begin{array}{c|cc|c|c}
 &y&T&p&q\\ \hline
 C&1&1&(0,1)&(0,1)\\
 A&3&4&(-1,0,1,1,1)&(0,-1,1,1,1)
\end{array}
\]
Count exceptional rounds whose output word agrees with their input by
$L$, and the others by $M$. Let $B$ count nonlaunches.

\begin{theorem}[Computer-assisted]\label{thm:tworounds}
For every eligible cycle of positive mean,
\[
                     3P\mu+B+M\le P+L .
\]
There is no restriction on the period, depth or common divisors.
\end{theorem}

\begin{proof}
Lift to a large cutoff by Lemma~\ref{gap:lem:lift}. Use
\[
\begin{gathered}
 V(z)=2z_++2(z-1)_++2(-z-1)_+,\qquad G(z)=3z+V(z),\\
 \phi(y)=
 \begin{cases}
  0&y\le2,\\
  2,3,6,8&y=3,4,5,6\text{ respectively},\\
  9y-53&y\ge7 .
 \end{cases}
\end{gathered}
\]
Write $Y$ for the terminal short height of a round, $b=p_0$,
$Q=\sum_{j=0}^Tq_j$, and
$E=\sum_{j=0}^T(-j-q_j)_+$. Let $\eta=\mathbf1_{E>0}$.
Define the score
\[
 S=3Q-(T+1)+\sum_{j=0}^T\bigl(V(q_j)-V(p_j)\bigr)
            +\phi(y)-\phi(Y).
\]
On a launch use the corrected score
\[
 S^*=S-(2+\mathbf1_{y=5})\eta+\mathbf1_{\{Y=5,\ q_T\le0\}},
\]
and put $S^*=S$ on a nonlaunch. We first show
\begin{equation}\label{eq:comparecharges}
                 3P\mu-P+2M\le\sum_{\rm rounds} S^* .
\end{equation}

Compute the internal output $f^0$ on a round from its own
displacements only. No positive interval crosses a short cut.
Thus $\sum f^0=Q+E$ on that round. For a launch,
\[
                 \sum V(f^0_j)\le\sum V(q_j)-2E.
\]
Indeed the positive count is bounded by the sum of positive lengths,
and at most $\sum(q_j-1)_+$ units above one are possible since a
positive interval starts at its own site. For negative intervals
the same argument applies to their distinct last sites, one move
before their donors. Each such interval has internal length
$\min(j,-q_j)\ge1$, since $q_0=0$ on a launch. Its discarded length
therefore reduces the bound on units above one by exactly that length.
Cancellations only decrease both bounds. On a nonlaunch the sole
internal output is zero and $V(q_0)=2E-2\eta$.

Passing from $f^0$ to $f$ subtracts a total of $\sum E$ units,
counting all translates on the periodic extension. Each subtraction
decreases $G$ by at least one. If $\eta=1$, the last site of the
preceding round receives a subtraction. Its internal output is
nonnegative, so the first subtraction saves at least two extra
units, or at least four if that output is positive. Different short
cuts use different sites modulo $P$. Combining these estimates with
$\sum(V(f_i)-V(p_i))=0$ proves the comparison with a deduction of
$2\eta$ on each launch and no deduction on nonlaunches.

Two further savings give \eqref{eq:comparecharges}. First, at a
launch of height five with $\eta=1$, the preceding round is itself
a launch, since a nonlaunch gives $Y=b\le1$. If its final displacement
is positive, at least one more unit is available. Otherwise its
indicator for $Y=5$ in $S^*$ covers the extra deduction. Second, each
exceptional round has $f^0=p$ and ends in $1$. If it is counted by
$M$, a negative interval from a later round reaches it and therefore
hits its last site. This saves at least two more units even if two
have already been used. The next height is one or three, so there is
no conflict with the height-five deduction.

It remains to prove that $S^*\le0$ outside the two exceptional
rounds, each of which has $S^*=1$. A nonlaunch has $S^*\le-1$,
as $q_0\le0$ and $G(q_0)\le0$. On a launch let $r_j$ be the level,
$u_j$ the selection count minus $d$, and $\delta_j=(u_j-r_j)_+$.
Then $R=\sum\delta_j=T-y$, $Y=T+b$ and
\[
 K_j=r_j+\max\{i<j:r_i\le r_j\},\quad
 u_j=j-K_j+p_{K_j},\quad q_j=\min(r_j,u_j),\quad
 r_{j+1}=r_j+\delta_j-1 .
\]
Here $r_0=0$, $r_1=y$ and $K$ permutes $1,\ldots,T$.
Writing $D(z)=V(z)-z$ and
$W(q)=4q_++2(q-1)_+-2\mathbf1_{q<0}$ gives
\begin{equation}\label{eq:rawcharge}
 S=-1-V(b)+\phi(y)-\phi(Y)
 +\sum_{j=1}^T\bigl(W(q_j)-D(p_{K_j})-1-\delta_j\bigr).
\end{equation}
Indeed $G(q)=q+W(q)$ and $Q=\sum_{j=1}^Tp_j-R$.

For a suffix of tall moves starting at level $r$ with remaining
loss $R'$, we have
$\sum(q_j)_+\le2R'+1$ and $\sum(q_j-1)_+\le R'$.
The counts of Lemma~\ref{even:lem:surplus} apply to a suffix since all donor assignments
go to later moves in the same run. More explicitly, put
$s=\sum(q_j-1)_+$ and count moves with $1\le u<r_j$ by $d'$,
those with $u>r_j$ by $b'$, and those with $u=r_j\ge2$ by $i'$.
The lower-level assignments give $s+d'\le R'$ and $s\le R'$.
Each equality counted by $i'$ immediately forces a distinct loss
of at least two, giving $b'+i'\le R'$. At most one further positive
move has $u=r_j=1$. The suffix has length $r+R'$, so its sum
in \eqref{eq:rawcharge} is bounded by $4-r+8R'$.

Set $g=(-b)_+$. Since $u_j\le j+b$, if $g\ge y$ then
$T=y$, $Y\le0$ and $q_j\le0$ throughout. The first $y-1$ moves
are strictly negative and $p_i\le i-y$ for $1\le i<y$. Thus
$S^*\le -1-V(b)+\phi(y)-y-3\binom y2<0$.
Otherwise put
\[
 F=-1-V(b)+\phi(y)-\phi(Y)+\mathbf1_{Y=5}+4-y+8R .
\]
Then $S^*\le F-3\binom g2$, since each $i<g$ with $i\ge1$
gives $D(p_i)\ge3(g-i)-2$ and a strictly negative $q_i$.
Using $\phi(Y)\ge9Y-53$ gives
\[
 S^*\le -T+4+\phi(y)-9y+53
         -9b-V(b)-3\binom g2 .
\]
The last three terms together are at most 14, by the quadratic in
$g$, at most 9 when $y=2$, and at most zero for $y=1$. Hence
$S^*>0$ requires $T\le47$ and, for $y\ge7$, $T\le17$.
It suffices to take $1\le y\le17$, $y\le T\le47$ and
$1-y\le b\le y+1$.

The checker \textit{two\_rounds.py} retains the 752 triples with
$F>3\binom g2$. It branches on the successive losses $e=\delta_j$
up to the remaining loss, requiring $r_j+e\le b+j$ when $e>0$.
Above level one a positive loss forces a later loss of at least
$2e+2$ as in the proof of Theorem~\ref{global:J}. For a positive loss,
$q_j=r_j$ and $p_{K_j}=r_j+e+K_j-j$. At zero loss put
$c=K_j-j$ and $t=\min(r_j,b+j)$. To maximize $W(q)-D(q+c)$
over the integers $q\le t$, it suffices to compare
\[
  \min(-1,t,-c),\qquad 0\ \ (t\ge0),\qquad t\ \ (t\ge1).
\]
Indeed $D(0)=0$ and $D(z)=3|z|-2$ for $z\ne0$. On the negative
integers $W$ is constant, so we minimize $|q+c|$. On the positive
integers each unit increase in $q$ adds six to $W$ and at most
three to $D$. The negative candidate is needed even when $t>0$.
For example, when $c=3$ and $t=1$, the scores at $q=-3,0,1$
are $-2,-7,-6$, respectively.
After a zero loss followed by another tall move, $K_{j+1}<K_j$,
so $u_{j+1}\ge u_j+1$ by
the input rise bound. The checker tightens the previous maximum
accordingly when the next loss becomes known.

Discard partial level paths when these upper bounds plus the suffix
bound preclude a positive score. Twelve complete loss sequences
remain. Enumerate their inputs in time order, imposing the rise
bound and the specified losses. It suffices to take
$p_i\ge-\lfloor(F+1)/3\rfloor$ since any $D(p_i)\ge F$
precludes positivity. This leaves $20\,691$ words before the final
score test. Only the two displayed exceptional rounds give positive
scores, both one. Thus $\sum S^*\le L+M-B$.
Equation~\eqref{eq:comparecharges} proves the claim.
\end{proof}

\subsection{The same 38 words at arbitrary depth}\label{sec:bridge}

Let $\mathcal W$ be the 38 input words in the proof of
Theorem~\ref{thm:depththreebound}. At larger depths we do not
assume these words are excluded. Instead, let $R_{\mathcal W}$
count the rounds containing the last letter of at least one
occurrence in the periodic input. Count each round at most once,
even if several words end in it.

\begin{theorem}[Computer-assisted]\label{thm:bridge}
Every eligible cycle of positive mean satisfies
\[
                  3P\mu\le P+4R_{\mathcal W}.
\]
In particular, any violation of the one-third bound, at any
depth, requires one of these 38 words.
\end{theorem}

\begin{proof}
Use the score $S$ of Section~\ref{sec:tworounds}. Let $v$ be the
indicator that the final displacement in the preceding round
is positive. On launches set $S'=S-(2+2v)\eta$, and on
nonlaunches set $S'=S$. The boundary comparison in the proof
of Theorem~\ref{thm:tworounds}, now using the full extra saving
on the preceding positive site without any further deductions,
gives $3P\mu-P\le\sum S'$.

Retain only rounds with $S>-6$. For launches with $g<y$ use the
preceding enumeration, omitting the height-five correction and
adding six units to the starting bound. Then
\[
 S+6\le -T+9+\phi(y)-9y+53-9b-V(b)-3\binom g2 .
\]
Hence $T\le52$ and $y\le22$. For $g\ge y$, the previous
nonpositive-run estimate leaves only $y=T=1$ and $b=-1,-2$.
The program \textit{bridge.py} therefore uses
$\min(-2,1-y)\le b\le y+1$, replacing $g$ by $\min(g,y)$
in the initial triangular deduction. When assigning actual
inputs it prunes by adding the best possible term at each
unassigned index in \eqref{eq:rawcharge}. The $1\,422$ initial
triples leave 52 level paths and 949 launch words.
On a nonlaunch $S\le-1-V(b)$, so it suffices to include
$-3\le b\le1$ with this upper bound, identifying all nonpositive
short heights with zero.

Remember the current short height with this identification,
the bit $v$, and the longest input suffix among the proper
prefixes of words in $\mathcal W$ and the individual letters.
Start with empty suffix at each retained height and both bit
values. Read each round in time order, checking the rise bound.
Give it the weight $S'$ or its stated upper bound, less four
if any letter completes a word of $\mathcal W$. All retained
heights are at most seven and the retained alphabet is $[-3,3]$.
On the resulting $326$ vertices and $39\,168$ arrows the in-place
update from zero gives five improving passes and then a stable potential
$0\le H\le6$ with $H(t)-H(s)$ at least the weight of each arrow
$s\to t$.

Every omitted round has $S'\le-6$, so it can reset the suffix
to empty at its end. Use potential zero at heights above seven.
A reset can miss a word spanning the cut but cannot create an
occurrence. Thus the actual corrected score less four per
marked round is bounded by the potential increment in all cases.
If there is no reset, the bounded suffix memory gives a periodic
lift as before. Summing proves the claim.
\end{proof}

\section{A necessary intercept interval at arbitrary depth}\label{sec:beta}

\begin{theorem}[Computer-assisted]\label{thm:beta}
For any eligible cycle with $d$ or $P$ odd and $\mu>2/5$,
\[
                  1<J<2-2\mu<6/5.
\]
\end{theorem}
\begin{proof}
Lift to a sufficiently large odd cutoff. Proposition~\ref{gap:J}
gives $J>1$. Take a periodic primitive $F$ with increment $f_i-\mu$.
As in the proof of Theorem~\ref{global:J} put
\[
 A_i=\sum_{j<i}(j+q_j-i)_++\sum_{j\ge i}(i-j-q_j)_+,
 \qquad X_i=F_i+A_i .
\]
Then $X$ has increment $q_i-\mu$ and $F_{i-d}=F_i+U_i-J$.
At short cuts define $B_i=X_i-\beta(y_i)$, choosing the constant in
$F$ so that $\min B=0$. Use the following values.
\[
 \begin{array}{c|rrrrr}
  y & y\le1&2&3&4&y\ge5\\ \hline
 10\beta(y)&20&22&36&50&20y-28
 \end{array}
\]
In particular $X_i-2(y_i)_+\ge-3$ at all short cuts.
At a launch $s$ of height $y$ the short-cut formula gives
\begin{equation}\label{eq:betap}
 F_{s-d+k}=B_s+\beta(y)+y-J+\sum_{j=0}^{k-1}p_j-k\mu ,
\end{equation}
with $p$ in local coordinates.

\medskip\noindent\emph{Positive outputs.}
We use the estimates in the proof of Theorem~\ref{global:J}, recalling the details
needed for the change of normalization. For a positive output at $t$
in a round from $s$ to just before $b$, put $L=b-t$,
$g=-p_0$, $c=y-g$, $R=b-s-1-y$, $Y=c+R=y_b$,
$O=\sum_{s\le j<b}(q_j)_+$ and $w=2R+1-O$. Write
\[
 E=\sum_{s\le j<t}\min((q_j)_+,t-j),
 \quad D=\sum_{j\ge b}(t-j-q_j)_+,
 \quad m=\#\{j\le t:j+q_j>t\}.
\]
Here $c\ge1$, $L\le Y$ since a positive donor has offset $j>g$, $w\ge0$ and $m\ge f_t+\mathbf1_{D>0}$.
The positive-site and negative-crossing estimates there give
\begin{align*}
 F_t&\ge X_b-2Y-D+2c-1+w+E+\mu L,\\
 X_b-2Y-D&\ge
 \begin{cases}
  B_b+\beta(Y)-2Y & D=0,\\
  L-5-3 & D>0 .
 \end{cases}
\end{align*}
The subtraction of three in the second line accounts for the possible
minimum of $X-2y_+$. When $m\ge2$ we have $L\ge3$ and
$2c-1+w+E\ge6$. When $m\ge3$ we have $L\ge9$, $c\ge2$,
$w\ge4$, $E\ge3$. Thus $m\ge3$ implies $F_t>106/10$.
For $m=2$, the case $D>0$ gives $F_t>22/10$. When $D=0$, a donor
of size at least two forces $Y\ge5$ by the ensuing loss of at least
two, so $F_t>6-28/10+12/10=44/10$.

For $m=1$ one has $D=0$. If $c\ge3$ then $F_t>24/10$.
When $c=2$ and $Y=2$ the bound is $F_t>16/10$.
For $c=2,Y=3$, if $w=0$ all three positive units are single donors,
so $E+L\ge3$ and $F_t>18/10$. If $w\ge1$ then $F_t>20/10$.
For $c=2,Y\ge4$ we have $w\ge1$. Indeed this follows from
$O\le Y$ for unit donors and from the first loss before a larger
donor as in Theorem~\ref{global:J}. If $w=L=1$ then $E\ge1$, since $O=2R\ge4$
and the last move supplies at most one. Hence $F_t>16/10$ here too.
The case $c=1$ has just one possible positive position, the final
tall move, with $Y=1$. Then $F_t=B_b+1+\mu$, since no future
negative crossing reaches $t$. We have proved
\begin{equation}\label{eq:betaF}
 10F_t>
 \begin{cases}
 106& f_t\ge3,\\
 44& f_t=2,\\
 14& f_t\le1 .
 \end{cases}
\end{equation}
The last bound holds everywhere because a minimum of $F$ has
positive output. Moreover, $0<f_t$ and $10F_t<16$ force
$t+1$ to be short of height one with $F_t=B_{t+1}+1+\mu$.

\medskip\noindent\emph{The minimum.}
Take $s$ with $B_s=0$. A nonlaunch strictly decreases $B$.
If $g\ge y$ then $u_j\le j-g$ through the descent,
so $R=0$, $Y\le0$ and $\sum q_j\le-y(y-1)/2$.
Again $B$ strictly decreases. Otherwise put $n'=b-s$,
$H=\sum_{s\le j<b}(-q_j)_+$ and $\delta(z)=2z-\beta(z)$ for $z>0$.
Nondecrease requires
\[
 \frac{2n'}5 < 1+2g-w-H+\delta(Y)-\delta(y),
 \qquad H\ge g_+(g_+-1)/2 .
\]
The last estimate uses $u_j\le j-g$. Since $0\le\delta\le3$
and $\delta\ge2.8$ at heights at least four, this gives
$-1\le g\le4$. Indeed $g\ge5$ implies $y\ge6$ and a right
side at most $1.2$. For $y\ge4$ the right side is at most
$4.2$, hence $n'\le10$ and $y\le9$. For $y=1,2,3$, using
$g<y$ gives upper bounds $4,4.2,4.6$, hence $n'\le11$.

The program \textit{beta/verify.py} enumerates these triples
$(y,g,n')$, setting $p_0=-g$ and choosing each $u_j$ in order.
It requires $u_j\le n'-j$, checks rises among assigned inputs
$p_{K_j}=u_j-j+K_j$, and bounds the accumulated negative mass by
\[
 H<2R+1+\beta(y)-\beta(Y)-2n'/5 .
\]
The first return test and $\sum q_j+\beta(y)-\beta(Y)>2n'/5$
leave nine rounds, with counts $1,0,2,2,3,1,0,0,0$ by height.
At each offset $0\le k<n'$ apply \eqref{eq:betap} and
\eqref{eq:betaF} to the output $p_k$. Since $J>1$, only the
height-one launch with input $(0,1)$ survives.

At this launch $F_{s-d+1}=3-J-\mu<1.6$ and $f_{s-d+1}=1$.
The positive-site estimate gives a height-one launch at $s+2-d$
with $B_{s+2-d}=2-2\mu-J\ge0$. Equality would make the set of
minimizing cuts invariant under translation by $2-d$. At each
minimum $s$, both $s$ and $s+2$ are low short sites. Inductively
$s+2k$ is low for every $k\ge0$ at all these minima, since
$s+2k-d=(s+2-d)+2(k-1)$ and the two-row implication applies.
The minima include both parities because $d$ is odd.
This would exclude all tall moves, proving strictness.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Two translated steps above one third}\label{sec:beta3}

\begin{theorem}[Computer-assisted]\label{thm:beta3}
For every eligible cycle of mean $\mu>1/3$,
\[
                         2J\le8-5\mu<19/3 .
\]
This holds at arbitrary depth and without a parity restriction.
\end{theorem}
\begin{proof}
Use the notation and positive-output estimates of
Section~\ref{sec:beta} with a new normalization
\[
 \begin{array}{c|rrrrr}
 y&y\le1&2&3&4&y\ge5\\ \hline
 10\beta(y)&20&22&36&46&20y-31 .
 \end{array}
\]
Now $X-2y_+\ge-3.4$ on short cuts. In the case $D>0$ we
therefore use $X_b-2Y-D\ge L-5-3.4$.

\medskip\noindent\emph{Output estimates.}
The following strict lower bounds apply at the first letter of
each specified output pattern.
\[
\begin{array}{c|rrrrr}
\text{Condition}&\text{any site}& f_t=2 & f_t\ge3 & 22 & 111\\\hline
10F_t>&13&42&99&68&16
\end{array}
\]
Here are details, including the near-equality cases needed below.
For $m\ge3$ we have $L\ge9$, $Y\ge L$, $2c-1+w+E\ge10$,
giving $F_t>9.9$. For $m=2$, we have $L\ge3$ and
$2c-1+w+E\ge6$, with a stronger bound of seven when $L=3$.
Indeed equality at six with $L=3$ is excluded in the proof
of the minimum-of-the-primitive estimate in the proof of Theorem~\ref{global:J},
using only the local donor counts. Thus for $D>0$ we get
$F_t>2.6$. For $D=0$ we have $Y\ge5$ by the forced loss, so
$F_t>6-3.1+4/3>4.2$.
For $22$ with $m=2$, a covering donor of size at least three
gives $L\ge9$, $w\ge4$. Otherwise the two donors of size two
give $L\ge6$, $w\ge2$ and $2c-1+w+E\ge8$ by the consecutive
twos estimate there, giving $F_t>6.8$ in both cases.

For $m=1$ and $f_t>0$, we have $D=0$. If $c=1$ then
$F_t\ge1+\mu$, and $L=1$. If $c\ge3$ then
$F_t\ge1.6+\mu L$. For $c=2$ and $Y=2$ we get $F_t\ge1.2+\mu$.
When $c=2$, $Y=3$, we have $F_t\ge0.6+w+E+\mu L$.
If $w=0$ all three positive units are single donors and
$E+L\ge3$. For $c=2$, $Y\ge4$, we have $w\ge1$,
and a donor of size at least two gives $w\ge2$ by
the $c=2$ argument in the proof of Theorem~\ref{global:J}.
Thus $w=1$ requires $2R=O\le Y$, i.e. $Y=4$ and four unit
donors, giving $E+L\ge4$ and $F_t\ge0.6+E+\mu L$.
For $w\ge2$ we have $F_t\ge1.6+\mu L$.
Since a minimum of $F$ has positive output, this proves the
general lower bound.

For $111$ we have $L\ge3$, giving $F_t\ge0.6+3\mu$.
In fact, if $F_t\le4.6-7\mu$, then $F_t<1.6+3\mu$.
Since $3\le L\le Y$, the preceding estimates force
\begin{equation}\label{eq:near111}
       c=2,\qquad (Y,w)=(3,0)\ \text{or}\ (4,1),
       \qquad E=0,\qquad L=Y .
\end{equation}
For the last conclusion, the only possible positive donors
are at the final $Y$ tall positions since $u_j\le j-g$.
All these positions supply single units in the two cases.
The first is at $t$ because $E=0$. If $F_t\le2.6-2\mu$,
the case $Y=4$ is impossible since $0.6+4\mu>2.6-2\mu$.

\medskip\noindent\emph{Two short-cut tests.}
For $h=0,1$ consider a short cut $s$ with $B_s\le h/3$.
For $h=1$ require also $y=3$. With $h=0$ a nonlaunch
strictly decreases $B$. For $g\ge y$ the nonpositive descent
bound $\sum q_j\le-y(y-1)/2$ gives $B_b<0$ in either test.
Otherwise the estimates of Section~\ref{sec:beta} give
\[
 \frac{n'-h}3 <1+2g-w-H+\delta(Y)-\delta(y),
 \qquad H\ge g_+(g_+-1)/2,\qquad\delta(z)=2z-\beta(z)
 \quad(z>0).
\]
We have $0\le\delta\le3.4$, with $\delta\ge3.1$ at heights
at least four. Hence $-1\le g\le4$, using $g<y$.
For $y\ge4$ the right side is at most $4.3$.
At $y=1,2,3$ it is at most $4.4,4.6,5$ respectively.
Thus $y\le12$, $n'\le15$ suffice.

The program \textit{beta/beta3.py} uses the preceding enumeration
with $H<2R+1+\beta(y)-\beta(Y)-(n'-h)/3$, requiring
$\sum q_j+\beta(y)-\beta(Y)>(n'-h)/3$.
For $h=0$ it finds 23 rounds with counts $2,2,7,4,6,2$
at heights one through six and none above six.
For $h=1$ it finds ten rounds at height three.
Use the table at each letter of the input with
\eqref{eq:betap}. For $h=0$, $J\ge5/2$, or for $h=1$,
$J\ge3$, the only surviving round starts at height three
and has input $(-1,0,1,1,1)$. It ends at height three,
has total displacement two and increases $B$ by $2-5\mu$.

\medskip\noindent\emph{Translation.}
If $J<5/2$ the claim follows from $\mu\le1/2$.
Otherwise take $B_s=0$. The first test forces the displayed
round, hence $\mu\le2/5$. We may therefore assume $J\ge3$.
At $t=s-d+2$ we have $111$ and
$F_t=5.6-J-2\mu\le2.6-2\mu\le4.6-7\mu$, since $\mu\le2/5$.
Equation~\eqref{eq:near111} gives $Y=3$ at $b=t+3$.
The last three moves of that round have levels $2,1,1$,
since $R=1$ and the first level-one visit imposes the sole
loss. Indeed a loss above one would force another loss.
Thus $K_T=T$ in local coordinates, giving $p_{b-1}=1$
in global coordinates. Also $A_b=0$, since no negative
interval reaches the final site. Consequently
\[
 B_b=F_t+3-3\mu-3.6=5-5\mu-J<1/3 .
\]

Apply the second test at $b$. This time the translated output
at $t'=b-d+2$ has $111$ preceded by $(1,-1,0)$, because
$p_{b-1}=1$. We have
$F_{t'}=5.6+B_b-J-2\mu\le 4.6-7\mu$.
Thus \eqref{eq:near111} applies again.
The first positive position of this terminal string in local
coordinates is $j=g+1=y-1$. If $y\ge4$, then $t'-3$
lies in the same round before any positive donor, contradicting
$f_{t'-3}=1$. If $y=2$, the launch is at $t'-1$.
The unit at $t'$ is uncancelled, and the launch has displacement
zero. Thus no negative interval from this launch or later reaches
$t'-2$, whose output at the end of the previous
round, is nonnegative, again impossible.
Thus $y=3$, and $t'-2=b-d$ is a launch.
At a round's last site the internal output is at most one,
since a covering donor of size at least two forces a later loss
and cannot reach this site. Therefore $f_{t'-3}=1$ gives
$A_{b-d}=0$. Using \eqref{eq:betap} once more yields
\[
 0\le B_{b-d}=B_b+3-J=8-5\mu-2J ,
\]
as claimed.
\end{proof}

\begin{corollary}
For an eligible cycle of arbitrary depth, if $\mu=2/5$ and $J\ge5/2$, then
$J=3$ and $5\mid\gcd(d,P)$.
\end{corollary}
\begin{proof}
At a minimum the first test in Theorem~\ref{thm:beta3}
forces the round $A$ of Section~\ref{sec:tworounds}.
Its increment $2-5\mu$ is zero, so the next short cut is
also a minimum. Repeating around the period shows every
round is $A$. The displacements have no crossings between
rounds, and $p=f$ is the repetition of $(-1,0,1,1,1)$.
Its least period is five. Both $d$ and $P$ are periods.
At the short cut $U=3$, and $p=f$ makes $U$ constant.
\end{proof}

\section{How the short heights bound the depth}\label{heights}
The preceding estimates impose bounds on the intercept. We next
use the locations at which the output is smallest. This argument
does not require a lower bound on the positive mean.

Let the cycle be eligible with $\mu>0$ and let $Y$ be an upper
bound on its short heights. Work on a sufficiently large lift
by Lemma~\ref{gap:lem:lift}. Recall the notation of
Lemma~\ref{gap:lem:cuts} and \eqref{two:round}.
The words $p,f$ increase by at most one per step.
The same holds for $y$, which increases by one on tall moves and
resets to $p_i$ on a short move. We have $u_i\le y_i+1$, with equality
at short sites, and
\[
 x_{i+1}=\max(x_i,u_i)-1,\qquad
 r_{i+1}=r_i-1+\delta_i\quad(r_i>0),\qquad
 \delta_i=(u_i-r_i)_+.
\]
A positive $\delta_i$ at a tall site is a loss. We call either a launch or a
positive loss a jump. At a jump $r_{i+1}=u_i-1\ge1$.
There are short sites by periodicity of $y$. Therefore
$-a\le y_i\le Y$, and $r_i\le Y$ by the update at jumps.
Write
\[
 D_i=i-p_i,\qquad K_i=r_i+\max\{v<i:r_v\le r_i\},\qquad
 u_i=i-D_{K_i}.
\]
At a short site $K_i$ is simply the preceding short time.
Both $D_i$ and $i+r_i$ are nondecreasing. In particular
$K_i\le i+r_i-1$.

The crossing count computed with $u$ instead of $q$ is $1+f$.
Indeed the multisets $\{i+q_i,i+1+x_{i+1}\}$ and
$\{i+u_i,i+x_i\}$ agree. Taking indicators of lying above a
fixed cut and summing telescopes the two terms involving $x$.
A short site has $f_i\le0$, since $q_j\le x_j$ and $x$ decreases
by at most one per move, so a positive interval cannot cover it.

\begin{lemma}\label{minimum}
Suppose $a\ge3$ and let $f_0=-a$ after choosing the origin.
Call $i>0$ a contributor if $i+u_i\le0$, and let $n$ be the
last contributor. Among all integer $i\le n$, exactly
$b=n-a+1$ have $i+u_i>0$. Call these sites misses.
If $n$ is short, then $n=a-1$ and $p_{a-2}=-a$.
Starting at any minimum, repeated translation by $a-2-d$
whenever $n$ is short must eventually reach a minimum with $n$ tall.
\end{lemma}
\begin{proof}
The crossing identity gives $a-1$ contributors in excess of the
misses at $i\le0$, proving existence and the count.
If $n$ is short then $u_n=y_n+1\ge1-a$, so $n=a-1$.
Now $y_n=-a$ forces the preceding move to be short and
$p_{a-2}=-a$. Call this the first kind of minimum.
In the other case call the minimum of the second kind.

If the translations never stop, their finite orbit modulo $P$
consists of minima of the first kind. At each such minimum
the outputs through relative position $a-1$ are nonpositive by
the increment bound, and position $a-1$ is short with nonpositive
height. Induct over all members of the orbit simultaneously.
At offset $k\ge a-1$ the input is the output at offset
$k-a+2$ of the translated member. Thus a short site of
nonpositive height is followed by another such site, again
with nonpositive output. This contradicts the positive mean.
\end{proof}

\Needspace{9\baselineskip}
\subsection{A bound at arbitrary height}
\begin{theorem}\label{general}
If $Y\ge3$ bounds the short heights of an eligible cycle of
positive mean, then $2a\le7(Y-1)$.
\end{theorem}
\begin{proof}
It suffices to consider $a\ge3$. Choose a minimum of the second
kind by Lemma~\ref{minimum}. Let $t$ be the last jump strictly
before $n$ in its round. Put $h=u_t-1$ and $j=n-t$. The levels
from $t+1$ through $n$ descend to $r_n=h+1-j$. Thus $t$ is a
miss, and the previous site of level at most $r_n$ is at most $t$.
Consequently
\[
 2n\le D_{K_n}\le K_n+a\le t+h+1-j+a,\qquad
 b\ge1,\qquad b+2j\le h+2,\qquad a=t+j+1-b.\tag{H1}
\]
In particular $b+j\le h+1$. If $t\le h+1$ then
$a\le h+j+1\le (3Y+3)/2$, which suffices.
If there is no contributor strictly between $t/2$ and $t$,
then $t\le2b$ by counting misses up to and including $t$,
giving $a\le Y+2$.

Take the first contributor $m$ in $(t/2,t)$, so
$m\le\lfloor t/2\rfloor+b$.
For any $m<i\le t$ with $u_i>0$ one has
\[
 D_{K_i}<t<2m\le D_{K_m}.
\]
Hence $r_i$ is strictly smaller than every level on $[m,i)$.
Indeed a $v$ in this interval with $r_v\le r_i$ would give
$K_i\ge v+r_i\ge m+r_m>K_m$. Applying the conclusion at $t$
shows that $[m,t)$ is tall. As $u_m<0$, take the last jump $k$
before $m$ in its round. If $k$ was a loss, $y_k\ge1$, so
$t-m\le Y-2$. This yields $t\le2b+2Y-4$ and
$a\le3Y-2$ by (H1).

It remains that $k$ was a launch. Put $L=t-k$. For all $i\le k$
we have $K_i<k$, since $i+r_i\le k+r_k=k$.
Also $K_t\ge k$, so all contributors through $k$ have
$2i\le D_k\le D_{K_t}=t-h-1$. This last bound is nonnegative
by our earlier case split. If at least $c$ misses occur
in $(k,t]$, it follows that
\[
 b\ge k-(t-h-1)/2+c,\qquad
 a\le 2L-h+b+j-2c.\tag{H2}
\]
With no intervening loss $L\le Y+1$, so $c=1$ already gives
$a\le2Y+1$.

Suppose now that there are losses in $(k,t)$, all after $m$.
Write $R$ for their total and $E$ for the last one's size.
Their levels are strictly decreasing by the property at $m$.
Each of their indices $i$ has $K_i=k+r_i$, since the descent
from $k$ through $m$ is uninterrupted. The same formula holds
at $t$. For consecutive losses $i<i'$ of decreasing level,
\[
 u_{i'}\ge u_i+i'-i,\qquad i'-i\ge\delta_i+1,\qquad
 \delta_{i'}\ge2\delta_i+2.
\]
In particular $R\le2E$. If $t$ is a loss too, then $R\le\delta_t$.
Writing $H=y_k$, the level recurrence gives
$L=H+1+R-r_t\le Y+h$, since $\delta_t=h+1-r_t$ and $r_t\ge1$.
Moreover $Y\ge2h+1$, since $y_t\ge h$ and the next short
site is at least $h+1$ moves later. Using $c=2$ in (H2)
gives $a\le2Y+2h-3\le3Y-4$.

Finally suppose $t$ is a launch, so $h=y_t$, $L=H+1+R$.
At the first intervening loss of level $\rho$ and size $e$,
the height is at least $\rho+e-1$ and $\rho+R$ moves remain
until $t$. Hence $R\le h-2$. The last loss, at $v$, has level
one. Otherwise the next visit to level one would have
$K=k+1<K_v$ and would incur another loss.
Thus $t-v=E+1$. Let $M$ count misses strictly between $v$ and $t$.
We may take $c=2+M$ in (H2). If $M=E$ then
$a\le2Y-1+2R-2E\le3Y-3$. Otherwise let $i$ be the last
contributor strictly between $v$ and $t$. Since the levels
descend from $v+1$ through $t$,
\[
  2i\le a+K_i\le a+v+t-i,\qquad
  3M\ge3(t-1-i)\ge E+b-j-3.
\]
Combining (H2) with $6M\ge3M\ge E+b-j-3$ and then using (H1) gives
\[
 3a\le 6L-3h+2b+4j-9-E
       \le6L-h-5-E
       \le6Y+1+\tfrac{11}2R-h
       \le\tfrac{21}2Y-10 .
\]
For integral $Y$, $6a\le21Y-20$ gives $2a\le7(Y-1)$. One may always
replace a nonintegral upper bound by its integer part.
The earlier cases satisfy the same result for $Y\ge3$.
\end{proof}

\subsection{Short heights at most three}
\begin{theorem}[Computer-assisted]\label{th:heightthree}
On an eligible cycle of positive mean where every short height
is at most three, the translated counts are at least $-2$.
There is no parity condition.
\end{theorem}
\begin{proof}
As usual lift to a sufficiently large cutoff. No loss occurs
above level one, since such a loss requires height at least
two and at least three further tall moves counting the loss
itself. A displacement of two or more would force a loss at
least two at the next visit to level one, giving terminal
height at least five. Thus $q,p,f\le1$. In a launch
of height $h$ at $s$, the first $h$ tall moves satisfy
\[
 u_{s+j}=2j-h-1+p_{s+h+1-j}\quad(1\le j\le h).
\]
At offset $h$ a loss of two would require $h=3$ and
$p_{s+1}=1$, so $p_s\ge0$ and the terminal height
would exceed three. Thus the only possible loss is one at
offset $h$, followed by one more tall move with $u=p$
at its own site.

Assume $a\ge3$ and take a minimum of the second kind as
in Lemma~\ref{minimum}. Then $n$ is tall. Let $s$ denote its launch and $h$ the launch height. We count the indices with $i+u_i>0$
through $n$. The launch itself counts since $s+u_s=s+h+1\ge n$,
so $n\ge a$. If $n$ is the extra move after a loss, then
$n\le a$ by $u_n=p_n$, but the loss also counts.
Hence $n=s+j$ with $1\le j\le h$ and
$n\le a+h+1-2j$, so $j\le2$ and $s\ge1$.
The short time $v$ before $s$ supplies another count.
If it is a nonlaunch, $v=s-1$ and $u_v\ge p_v=h$.
If it launches without loss then $v+u_v=s$. If it launches
with loss, the loss at $s-2$ counts. Thus $n\ge a+1$,
$j=1$, $h\ge2$ and $v$ must launch.
Now $s\ge a\ge3$, so if the preceding launch has a loss
then both $v$ and the loss count since $v+u_v=s-1$.
If $v>0$, applying the same argument to the previous short
time before $v$ gives yet another count.

When $n=a+1$ it follows that $v\le0$, with no preceding
loss in its round. Hence $a=s\le4$. When $n=a+2$, we have
$h=3$, $s=a+1$ and the preceding launch has height at least
two since its terminal height is three. Without a loss, its
last tall move at $s-1=a$ has $u\ge1-a$, so it counts as
well. This still gives $v\le0$ whether there is a loss or not.
Thus $a+1=s\le5$. This proves $a\le4$.

\Needspace{4\baselineskip}
\medskip\noindent
\textit{Finite check.}
The program \textit{height3.py} constructs the graph of
Theorem~\ref{two:th:twosignal} with the following changes.
The input and output alphabet is $[-a,1]$, short heights
range from $-a$ through three, and $x=-r<0$ requires
$r\le a$ and $y\le1-r$ by the updates. The maximum round
length is five, every displacement is at most one, and
the list of outstanding negative contributions at a short
boundary has length at most $a+1$, since at most one positive
donor covers the preceding cut. Starting the backwards construction at a
boundary with no outstanding contributions suffices. One can
first truncate the future of an actual cycle at a later short
input. This only increases the intermediate outputs, which
remain at most one. The list at the original boundary becomes
exact once the truncation is farther than the bounded negative
reach. Use six passes of trimming
and testing feasibility of the incoming words by the output
graph. The label of an edge records
the input $p$, output $f$, and initial height if short.

Apply the potential iteration of that theorem with weights
$\mathbf1_{f=-a}-\mathbf1_{p=-a}$. The iteration stabilizes.
The weights sum to zero around the actual cycle by translation.
Thus we retain only edges satisfying the potential inequality
with equality and lying within strongly connected components.
When $a=3$, perform an additional test successively for
$k=2,3,4,5$. A length-$k$ path starting with a specified edge
must exist whose input is the output of some path of that length.
Test also with input and output exchanged, and for paths
ending in the specified edge. Discard edges failing any test
and edges outside cyclic components, repeating to stability at
each $k$. All tests are necessary by translation and periodicity.
There remain $1181$ edges for $a=4$ and $511$ for $a=3$.

The checker verifies the following alternatives at each minimum.
\begin{itemize}
\item At a negative short height, offsets $1$ through $a-1$
are short of nonpositive height and $p_{a-2}=-a$.
\item Otherwise $a=3$ and the site launches at height three.
Here $p_0=0$, $p_1\in\{-1,-2\}$, $p_2=-2$,
$p_7=-3$ and $f_{-1}\ge-1$.
\end{itemize}
For $a=4$ the first alternative alone is impossible by the simultaneous induction of Lemma~\ref{minimum}. For $a=3$, a site of the first
kind maps to a minimum at offset $1-d$. This minimum must
itself be of the first kind since its preceding output is
$p_0\le-2$, as verified by the list of labels in the check.
Thus the same induction excludes even one site of the first
kind.

The nonempty minimum set is now invariant under translation
by $7-d$. Consequently the set of possible input blocks on
any fixed interval relative to a minimum equals the set of
output blocks seven sites earlier relative to a minimum.
Start with the possible initial vertices of minimum edges and
all words of length seven satisfying just the constraints at
offsets zero, one and two above. Move left seven steps, taking
all paths ending at a retained vertex whose output belongs to
the current word set. Keep their initial vertices and input
words for the next step. By the translation property this
cannot remove an actual path, even if the two sets are stored
independently. The numbers of vertices and words after the
three steps are $(6,15)$, $(14,10)$ and $(0,0)$. This
contradiction completes the proof.
\end{proof}

\subsection{Short heights from four through eight}
\begin{theorem}[Computer-assisted]\label{finite}
On an eligible cycle of positive mean, for any integer $Y$ from
four to eight bounding the short heights, one has $a\le2Y-5$.
\end{theorem}
\begin{proof}
A loss of size $e$ at level $r\ge2$ forces a loss at least $2e+2$
at the first subsequent visit to level $r-1$. Indeed the later
$K$ is strictly smaller, because all intervening levels exceed
$r-1$, and the time difference is at least $e+1$.
At the first loss the height is at least $r+e-1$. Its round
therefore ends at height at least
$(r+e-1)+(r+e+2e+2)\ge9$. This excludes losses above level one.
A displacement of at least three also forces a loss above level
one, at the first subsequent visit to level two. For this use
the same comparison of the two $K$ indices.
Thus $q,f,p\le2$. When $Y=4$ even $q\ge2$ is impossible,
since it requires height at least one and forces a loss of at
least two at level one, giving terminal height at least five.
Use $Q=1$ for $Y=4$ and $Q=2$ otherwise.

\medskip\noindent
\emph{The local checks.}
Test each $a$ from $2Y-4$ to $\lfloor7(Y-1)/2\rfloor$.
For convenience the checker includes one further depth at each
height. At every position in $[-W,W]$ it keeps a short indicator
and an indicator for a boundary, meaning a short site or a tall
site of level one. The ranges of $p,f,y,u$ are respectively
$[-a,Q],[-a,Q],[-a,Y],[1-a-Y,Y+1]$. The last lower bound
uses $K_i\le i+r_i-1$. Each integer variable is represented by
its comparisons with successive integer thresholds. Impose
the increment bounds, $u\le y+1$, the short conditions
$u=y+1$, $p\le u$, and the height updates.

A boundary with $u\le1$ is followed by a short site.
At a boundary $i$ with $u_i=h+1\ge2$, the next $h$ sites
are tall, only the last is a boundary, and
\[
 u_{i+j}=2j-h-1+p_{i+h+1-j}\quad(1\le j\le h).
\]
This follows from $K_{i+j}=i+h+1-j$. Before $j=h$
the selection is at most the level $h+1-j$.
Every $Y$ consecutive positions contain a boundary. For this
constraint the checker uses blocks starting at $i$ with $i+Y\le W$.
The checks use these conditions only where the relevant sites
lie in the window. At each cut $i$ with the following full
range available, use a Boolean counter to impose
\[
 f_i=\#\{-Y\le j\le a+Y-1:j+u_{i+j}>0\}-(a+Y).
\]
This is the crossing formula for $1+f_i$ with both tails removed.
The central cut is constrained by $f_0=-a$. It is of the second
kind exactly when some $a\le j\le a+Y-1$ has $j+u_j\le0$,
by Lemma~\ref{minimum} and (H1).

\medskip\noindent
\emph{Excluding pairs.}
For a finite set $B$ of pairs $(k,v)$, say that a minimum
at $i$ has a match in $B$ if $f_{i+k}=v$ for some $(k,v)\in B$.
For each batch in the file \textit{batches.json}, the verifier
proves that a match at zero forces a minimum of the first kind
and a match in the \emph{same} batch on the input at $a-2$.
That is, $p_{a-2+k}=v$ for some $(k,v)\in B$.
By Lemma~\ref{minimum} the input there is $-a$. A match could
thus be followed indefinitely under translation by $a-2-d$,
contradicting the lemma. All pairs in the batch may now be
forbidden at every minimum in either word.
After the listed batches, one final test excludes a minimum of
the second kind. Such a minimum must exist, so the depth is
impossible. Empty batch lists need only the final test.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$Y$ & Tested $a$ & Batches & Pairs & Refutations & Conclusion\\
\midrule
4 & $4$--$11$ & 9 & 135 & 17 & $a\le3$\\
5 & $6$--$15$ & 8 & 425 & 18 & $a\le5$\\
6 & $8$--$18$ & 4 & 357 & 15 & $a\le7$\\
7 & $10$--$22$ & 5 & 732 & 18 & $a\le9$\\
8 & $12$--$25$ & 4 & 629 & 18 & $a\le11$\\
\bottomrule
\end{tabular}
\end{center}
For a nonempty list $W=3a+Y+5$, otherwise $W=a+Y+7$.
Every true periodic row restricts to a valid window, including
when distinct positions in the window coincide modulo the
period. The tests do not assume that such positions are distinct
on the original cycle.

\medskip\noindent
\emph{Checking the refutations.}
The script \textit{verify.sh} runs \textit{depth.py} and a separate
C++ checker. Each required implication is tested by refuting
its negation. For the batch test, one auxiliary literal per pair
selects a witness to a match, with at least one selected.
Conditionally on the first kind, every possible predecessor
match is forbidden. A satisfiability solver supplies a list of derived clauses. The checker \textit{rup.cpp} accepts a new clause only
if the previous clauses together with the negations of all its
literals yield a contradiction by unit propagation. It ignores
deletions and requires a contradiction from the accumulated clauses.
Thus a solver verdict on its own cannot justify an exclusion.
\end{proof}

\section{Five returns near the minimum}\label{sec:diag}
\begin{theorem}[Computer-assisted]\label{thm:diag}
Under the hypotheses of Theorem~\ref{thm:beta},
\[
  0<J-1\le\tfrac45(1-2\mu).
\]
There is no restriction on the depth or the largest short height.
\end{theorem}
\begin{proof}
Return to the original normalization of Theorem~\ref{thm:beta}.
Put $\eta=1-2\mu$, $\varepsilon=J-1$ and
$\alpha=\eta-\varepsilon$. Thus $0<\varepsilon<\eta<1/5$.

\medskip\noindent
\emph{The next round at low values of $B$.}
We first prove that a height-one launch $s$ with $B_s<1/5$
has incoming pair $(0,1)$ and returns to height one in two moves.
The proof of Theorem~\ref{thm:beta} bounds $F_{s-d}=2+B_s-\varepsilon<2.2$,
so $p_0\le1$ by the positive-site bound. Also
$F_{s-d+1}=F_{s-d}+p_0-\mu<2.8$, so $p_1\le1$.
Thus the round has one tall move and $q_1=p_1$.
If $p_1\le0$, then $X_{s+2}<2$, impossible at a short cut.
Hence $p_1=1$ and $p_0\ge0$.

If $p_0=1$, the next launch $b=s+2$ has height two and
$B_b=B_s+\eta-1/5<1/5$. We claim its incoming word must be
$(-1,0,1)$. Write $p$ now in the coordinates of $b$.
Since $F_{b-d}<3.4$ and $F_{b-d+1}<4$, again $p_0,p_1\le1$.
Here the first two tall selections are $u_1=p_2-1\le1$ and
$u_2=1+p_1$. If $p_1\le0$ there is no loss and
$X_{b+3}=X_b+p_1+p_2-3\mu$. The bound $X_{b+3}\ge2$ forces
$p_1=0,p_2=1$, and then $X_{b+3}<2.2$ forces $p_0=-1$.

If $p_1=1$ then $p_0\ge0$ and the total loss $R$ is at
least one. The terminal height is $Y=2+R+p_0$.
Using $X_b<2.4$, $O\le2R+1$ and $\beta(Y)\ge2Y-3$ gives
\[
 0\le B_{b+3+R}<2.4-\mu(3+R)-2p_0.
\]
Thus $p_0=0$ and $R\le2$. Now
$F_{b-d+2}<3.4+1-2\mu<4.4$, so $p_2\le1$ and $q_1\le0$.
After the first loss of one at level one, any further loss
has size at most one, so all later donors are at most one.
Consequently $O\le1+R$ and
$X_{b+3+R}<2.4+1+R-\mu(3+R)<\beta(2+R)$
for $R=1,2$, a contradiction. This proves the claim.

In particular $t=s-d$ has output triple $(1,1,-1)$ and $F_t<2.2$.
Use the positive-site estimates of Section~\ref{sec:beta} for the
round containing $t$. They give $m=1$, $D=0$, $c\le2$, and
$L\ge2$ since $t+1$ is tall. The cases $c=1$ and $c=Y=2$
have at most one positive unit, so $c=2$, $Y\ge3$.
For $Y\ge4$ one has $w\ge1$ and
\[
 F_t\ge\beta(Y)-2Y+3+w+E+\mu L\ge w+E+\mu L.
\]
It would follow that $w=1,E=0,L=2$. Then $O=2R\ge4$,
impossible with no earlier positive donor and at most one unit
at each of the last two sites. A donor of size two or more
would force at least two losses counted with multiplicity.
For $Y=3$ the bound is $F_t\ge0.6+w+E+\mu L$,
forcing $w=E=0$. All three positive units are single donors
on the last three sites, so they start at $t$.
The output $-1$ at $t+2$ needs two negative crossings.
Both also reach $t+3$, since $t+3$ launches with displacement
zero. Thus $f_{t+3}\le-2$ and
$F_{t+4}\le F_t-1-4\mu<1.4$, a contradiction.
This finishes the proof of the height-one assertion.

\medskip\noindent
\emph{The diagonal of returns.}
Suppose $5\alpha<\eta$. Take a short cut $s_0$ minimizing $B$
and put $s_j=s_0+j(2-d)$ for $1\le j\le5$.
At each $s_j$ we have a height-one launch with $B_{s_j}=j\alpha$.
Indeed this holds at $s_0$ by Section~\ref{sec:beta}.
From $s_{j-1}$ the height-one assertion gives
\[
 f_{s_j-1}=1,\qquad
 F_{s_j-1}=2+(j-1)\alpha-\varepsilon-\mu
          =1+\mu+j\alpha<2-\mu<1.6.
\]
The positive-site estimate gives the next assertion.
For $1\le j\le5$ the preceding round has a final tall move with
level one, height zero and $u=1$. Indeed no earlier tall move
of that round has nonnegative height, and no positive donor
crosses the starting short site. In particular the output one
on this last move is uncancelled. If the preceding round had
just that one tall move, its launch would have height one,
its displacements would be $(0,1)$, and its initial $B$
would be $j\alpha-\eta<0$. Thus both sites immediately
preceding $s_j$ are tall.

\medskip\noindent
\emph{The finite obstruction.}
Use five rows centered at $s_1,\ldots,s_5$ and retain positions
$-W,\ldots,0$ in each row, with $W=17$. At the center impose
$r=0,y=1,p=0,u=2$. At $-1$ impose $r=u=1$ and at $-2$
impose $r\ge1$. For $1\le k\le W$ one has
\[
 0\le r_{-k}\le k,\qquad -k-1\le y_{-k},p_{-k},u_{-k}\le k .
\]
For the upper bounds use $r_0=0$ and
$r_{i+1}=(\max(r_i,u_i)-1)_+$, giving $u_{-k}\le k$.
At a short site $y=u-1$, and between two short sites $y$ rises
by one per step, so $y_{-k}\le k-1$. The input satisfies
$p_i\le y_i+1$ by applying the rise bound after the last
short reset. The lower bounds for $y,p$ follow from their
rise bounds and the central values. For $u$ write
$D_i=i-p_i$ and $K_i=r_i+\max\{v<i:r_v\le r_i\}$ as in
\eqref{two:round}. Then $u_i=i-D_{K_i}$, also at short sites.
For $i=-k$ one has $K_i\le i+r_i-1\le-1$, so
$D_{K_i}\le D_{-1}\le0$.

Impose the level and height updates, the input rise bound,
$u_i,p_i\le y_i+1$ and equality for $u$ at short sites.
At a tall site $i$ impose the selection formula whenever the
preceding site defining $K_i$ is visible. Otherwise
$K_i\le-W-1+r_i$, and monotonicity of $D$ gives
$u_i\ge i-D_{-W-1+r_i}$, using a visible index.

For each row after the first, let $C_k$ count earlier indices
$i<-W$ with $i+u_i>-k$. No index at or after zero contributes
a negative crossing at any of the cuts $-k$.
Indeed the crossing count using $u$ is $1+f$ by the leader
identity proved in Section~\ref{heights}. At $-1$ the last tall site
and the preceding launch give the only positive crossings. Earlier
tall offsets $u$ in that round are nonpositive, so no loss delays
the return and the launch interval reaches $-1$. A positive $u$
interval from before the launch ends at or before the launch.
As $f_{-1}=1$, this leaves no negative crossing there.
The same crossing count thus gives
\[
 f_{-k}=C_k+\#\{1\le j\le W:u_{-j}>j-k\}-k.
\]
Set $f_{-1}=1$ and, for $2\le k\le W$, set $f_{-k}$ equal
to $p_{2-k}$ in the preceding row. This is exactly the
translation $s_j-s_{j-1}=2-d$. The $C_k$ are nonnegative,
nondecreasing in $k$, and at most $2W+1$ by the displayed
formula and the input bounds. If a short site occurs strictly
to the left of $-k$ inside the window, then $C_k=0$ by
the level recurrence.

The program \textit{diagonal.py} uses consecutive threshold
comparisons for each integer variable, tests each possible
preceding level in the selection formula, and implements
the displayed counts by Boolean counters.
The resulting formula has $18\,395$ variables and $351\,633$
clauses. The solver generates a refutation. A separate program,
\textit{rup.cpp}, checks it by reverse unit propagation as described
in the proof of Theorem~\ref{finite}.
Thus no five such windows exist, even when the original sites
coincide modulo the period. This proves $5\alpha\ge\eta$
and the claimed bound.
\end{proof}

\Needspace{9\baselineskip}
\section{An obstruction from runs of nonlaunches}\label{sec:ordinary}

Assume the hypotheses of Theorem~\ref{thm:beta}. Write
$\epsilon=J-1$, $\eta=1-2\mu$, so $0<\epsilon<\eta<1/5$.
Call a site regular if it is short of height at most one, or the
first tall move of a height-one launch. Write $M$ for the maximum
of $F$ over the other sites. This set is nonempty. Otherwise each tall move would be the sole
tall move of a height-one launch. A positive output, which exists
since $\mu>0$, must then occur at such a move $i$. No earlier
positive donor reaches $i$, so $q_i=1$ and $u_i=p_i\ge1$
by \eqref{two:round}. Hence $f_{i-d}>0$. Repetition gives a
full column of tall moves and, one step earlier, a full column
of low short moves. This contradicts \eqref{two:low}.

\begin{theorem}\label{thm:ordinary}
There is a maximal run of an odd number $m\ge3$ of consecutive
nonlaunches, with last site $r$, such that
\[
                   F_r>M+4\mu-1/5>M+7/5 .
\]
It is preceded by a height-one launch and followed by another.
Some site $r-d-n$ with $2\le n\le m$ ends a run of at least two
nonlaunches and satisfies $F_{r-d-n}\ge F_r-J+n\mu$.
\end{theorem}

\begin{proof}
Take $k$ outside the regular class with $F_k=M$ and put
$T_i=F_{i-d}-M$. We first have $T_k>0$.
Indeed a short $k$ has height at least two. If $k$ is tall and
$f_{k-1}>0$ then $y_k\ge1$. In either case
$U_k\ge x_k+y_k\ge2$ and $T_k=U_k-J>0$.
If $k$ is tall and $f_{k-1}\le0$, then $F_{k-1}>M$, so $k-1$
must be the first tall move of a height-one launch. The extra
tall move at $k$ requires $p_{k-1}\ge2$, giving $y_k\ge2$ by
the rise bound and again $T_k>0$.

Let $[l,k]$ be the maximal interval ending at $k$ on which $T>0$.
It has a left endpoint since $T$ takes the value zero.
All corresponding sites in the preceding row are regular. Thus
on this interval $p_i\le1$ and positive letters are isolated.
Furthermore $p_{l-1}=1$ and $l-d$ is short of height one.
In fact $T_l>T_{l-1}$ forces a positive output just before
$l-d$. A first tall move cannot follow such an output.
At a return of height one, the preceding tall move has height zero
and contributes at most one, with no earlier positive donor.
Consequently $T_l\le1-\mu$ and $p_l\le0$.
The same reasoning at any $i$ with $T_i>0$ gives $p_{i-1}\le1$.
This excludes the extra tall case above.

Suppose that no odd run, including a singleton, has the asserted height of $F_r$.
We claim that every short $s\in[l,k]$ satisfies the bounds
\begin{align*}
 T_s&\le\tfrac45(y_s-1) &&(y_s\ge2),\\
 T_s&\le 2\mu-1/5 &&(y_s=1,\ s-d\text{ tall}).
\end{align*}
At the first short $s$ one has $y_s\ge s-l+1$, since
$p_{l-1}=1$ and there have been no intervening short moves.
The isolated positives and $p_l\le0$ give
$T_s<0.5+0.1y_s$. If $y_s=1$ then $s=l$, with $s-d$ short.

Consider two consecutive short sites $s,b\in[l,k]$, with heights
$y,Y$. For $y\ge2$ put $t=b-s-1$. The first visit to level one
gives $Y\ge 2y-2+p_s+p_{s+1}$, and $t=Y-p_s$.
The $t-1$ letters after $p_{s+1}$ sum to at most
$t/2-\tfrac12\mathbf1_{t\text{ odd}}$. Hence
\[
 T_b-T_s-\tfrac45(Y-y)
 <0.2p_s+0.3p_{s+1}-0.6y+1-\tfrac12\mathbf1_{t\text{ odd}} .
\]
This is nonpositive except possibly when $y=2$, $p_s=0$,
$p_{s+1}=1$ and $t$ is even. Then $Y=t\ge4$ so the substitution
of the lower bound for $Y$ loses at least $0.7$, which suffices.
Thus $T_b\le0.8(Y-1)$ and $Y\ge2$.

A nonlaunch cannot give $Y\ge2$. If it gives $Y=1$, then $p_s=1$
so $b-d$ is short. For $y=1$ we have $b=s+2$, $Y=1+p_s$.
If $s-d$ is tall then $p_{s+1}\le0$ since $s+1-d$ is regular.
The claimed bound at $s$ gives $T_b\le2\mu-1/5+1-2\mu=0.8$
when $Y=2$, and $T_b<0$ for $Y\le1$.

It remains to treat $y=1$ with $s-d$ short. Then $Y\le1$.
The only case requiring a bound is $Y=1$ with $b-d$ tall.
Here $r=s-d$ ends a run of nonlaunches and $r+1$ launches.
Hence $p_s=Y-1=0$ and $p_{s+1}=f_{r+1}\le0$, so
$T_b\le T_s-2\mu$. For an odd run the assumed bound at $r$ gives
$T_b\le2\mu-1/5$. For a run of even length $m$, all outputs from
$r-m$ through $r$ are nonpositive, including the one preceding
the run since the run starts at nonpositive height.
Thus $T>0$ back to $s-m$, and $r-m$ is regular and tall.
In the current row, working back from $s$, each preceding round
must start at height one. A nonlaunch would require a positive
input to return to height one, and a higher launch was excluded
by the preceding induction step. To apply this argument at the
left end, note that the first short site in $[l,k]$ of the entire
induction, if it has height one, equals $l$. Hence the even
number of positions gives a height-one launch at $s-m$.
It satisfies the second inductive bound since $r-m$ is tall,
whereas $T_{s-m}\ge T_s+m\mu>2\mu$. This contradiction
proves both claims.

If $k$ is short these bounds contradict $T_k\ge y_k-J$.
If $k$ is tall with no short site in $[l,k]$, then
$y_k\ge k-l+1$ and the same isolated-letter estimate gives
$T_k<0.5+0.1y_k$, contradicting $T_k\ge y_k-\epsilon$.
Otherwise let $s$ be the last short site, $j=k-s$ and $y=y_s$.
Since $p_{s+1}\le1$ a height-one launch cannot be responsible.
Also $j\ge2$ since $f_{k-1}>0$.
Now $x_k+y_k\ge p_s+\max(y,j)$, by descent and $x_k\ge1$.
Consequently
\[
 p_s+\max(y,j)-J\le T_k
 <0.8(y-1)+p_s+0.1j-\tfrac12\mathbf1_{j\text{ odd}},
\]
using the isolated positives after $s$. This is impossible if
$\max(y,j)\ge4$ or $j=3$. For $j=2$ a positive first tall
displacement requires $p_{s+y}\ge y$, whence $p_{s+2}\ge2$
by the rise bound. This contradicts $T_k>0$ and regularity at $k-d$.

We have found an odd run ending at $r$ as claimed. We record a
useful observation for any terminal nonlaunch $v$ with
$F_v>M+4/5$. Its following site is a launch, so $y_v=0$ and
$p_v=1$. The cut formula gives $U_v\ge0$ because $q_v=x_v$.
At $j=v-d$ we have $f_j=1$, hence $F_{j-1}>M$ since
$f_{j-1}=p_{v-1}\le0$ and $4/5-J+\mu>0$.
The latter input is nonpositive because $v$ is a nonlaunch.
Thus $j-1$ is regular, and $j$ is tall. If $j-1$ were tall,
it would be the first tall move of a height-one launch.
Continuing to $j$ would give $q_{j-1}=1$. Since $f_j=1$,
no negative contribution could reach $j-1$, a contradiction.
Thus $j-1$ launches at height one, $q_{j-1}=0$ and $q_j=1$.
In particular $f_{j-2}\ge0$. A singleton run at $v$ would
have $F_{v-1}>M$, so the preceding tall move would be the first
of a height-one launch. Its return to height zero requires
$p_{v-2}=-1$, contradicting $f_{j-2}\ge0$.

For the run ending at $r$, the preceding tall move is regular
since all outputs in the run and immediately preceding it are
nonpositive. Thus the run is preceded by a height-one launch.
Write $j=r-d$. We have $f_{j-m-1}=p_{r-m-1}<0$, and through
$j-1$ the intervening outputs are nonpositive. Thus
$F_{j-n}\ge F_r-J+n\mu$ for $1\le n\le m+1$.
All these sites are regular. If there were no nonlaunch from
$j-m$ through $j-2$, then the odd length $m$ and the launch at
$j-1$ would force height-one launches at $j-m,j-m+2,\ldots,j-1$.
Each tall displacement in this block is at least $-1$ by the
rise bound on inputs, since each subsequent launch has input
at least zero except possibly the last. At the last launch
$p_j\ge1$ gives $p_{j-1}\ge0$. Hence no negative displacement
could reach $j-m-1$, contradicting its negative output.
Taking the last nonlaunch in that interval gives $r-d-n$ as
claimed. Its $F$ value exceeds $M+4/5$, so its run is not a
singleton by the observation just proved.
\end{proof}

\subsection{Shortening the gap before a positive output}
The next argument excludes the shortest remaining odd run.
Keep $M$ and the definition of regular sites from
Section~\ref{sec:ordinary}. Put $\Delta=J-2\mu$. By
Theorem~\ref{thm:diag},
\[
 0<\Delta=(J-1)+(1-2\mu)<9/25 .
\]
We will use $U_i\ge x_i+y_i$ at tall sites and
$U_i\ge\max(y_i,-1)$ at short sites, both from Lemma~\ref{gap:lem:cuts}.

\begin{lemma}\label{shorten}
Suppose that for some $b\ge2$ we have
\[
 f_{k-b}=-1,\qquad f_{k-b+1}=\cdots=f_{k-1}=0,\qquad f_k=1 .
\]
Write $S=F_k-M$.
\begin{enumerate}
\item If $b=2$ then $S\le-1-2\mu$.
\item If $b\ge3$ and $S>-4\mu$, there is another such pattern
with $2\le b'<b$ and $S'\ge S-\Delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion suppose $S>-1-2\mu$. Then $k-2$ is
regular since $F_{k-2}=F_k+1+2\mu>M$. The positive output
at $k$ requires a tall move there. If $k-1$ is short then it
launches, has displacement zero, and the first tall move at
$k$ supplies the unique positive crossing of $k$. No later
negative interval reaches $k$. This precludes $f_{k-2}<0$.

If $k-2$ is short and $k-1$ is tall, the height-one launch
must make an extra tall move. Thus $q_{k-1}=1$.
The only possible positive donor covering $k$ is $k$ itself,
so again no later negative reaches it. This contradicts
$f_{k-1}=0$. Finally, if $k-2$ and $k-1$ are tall, then
$k-2$ is the first tall move after a height-one launch and
$q_{k-2}=1$. Only $k-1$ and $k$ can supply positive crossings
of $k$. At least one does so. If both supply a crossing,
at most one later negative reaches $k$. If only one does,
no later negative reaches $k$, and at most one of $k-1,k$ can
have negative displacement. Thus in both cases at most one
negative interval covers $k-2$, again impossible.

For the second assertion, the sites $k-b$ and $k-b-1$ are
regular. Indeed $F_{k-b}=F_k+1+b\mu>M$. The output immediately
before a regular site is at most one by the proof of Theorem~\ref{thm:ordinary},
so $F_{k-b-1}\ge F_k+(b+1)\mu>M$.

The first site $h$ outside the regular class after $k-b$, if
it occurs by $k-1$, must be short. Otherwise $h-1$ must be a
first tall move from height one, with $p_{h-1}\ge2$ to continue
to $h$. This implies $y_{h-1}\ge1$ and $U_{h-1}\ge2$. But
\[
 F_{h-1-d}\ge F_k+2\mu+2-J>M
\]
by $J<2-2\mu$, contradicting $p_{h-1}\ge2$.

If no such site occurs, $k-1$ must also be short, since a regular
tall site followed by a tall move would have $q_{k-1}=1$
and could not have $f_{k-1}=0$ as in the first assertion.
In this case put $h=k-1$. Thus $h$ launches, $q_h=0$ and
$f_h=0$, so no later negative interval reaches $h$.
Every position from $k-b$ up to but excluding $h$ is regular.

There is a positive input by $k$ at or after $h$. In fact, for
launch height $y$, the first tall selection is
$1-y+p_{h+y}$. If $h=k-1$ it must be positive, so $p_k\ge1$.
If $h\le k-2$ then $y\ge2$ and the selection is nonnegative,
since no negative interval reaches $h$. Thus $p_{h+2}\ge1$
by the rise bound. In both cases a positive input at either
of the first two tall sites gives $U\ge1$, by $x\ge1$ and
$y_i\ge p_i-1$. At the launch itself $U_h\ge1$.

The negative output at $k-b$ must be caused by a negative
displacement at some $i$ with $k-b<i<h$. A negative
displacement there forces $f_{i-1}<0$. To see this, the regular
site $i-1$ can have an internal positive crossing only if it
is the first tall move of a height-one launch. An extra tall
move at $i$ is impossible by regularity. If the first tall
displacement is positive then its input is positive, the
launch input is nonnegative and the site $i$ launches with
displacement zero. Thus no positive interval can cancel the
negative crossing at $i-1$. We conclude that $i=k-b+1$.

If $i$ is tall, then $p_i=q_i<0$ since it is a first tall move
from height one. There is a positive input from $h$ through $k$.
If $i$ is short then it is a nonlaunch. There is a negative
input at $i-1$ or $i-2$. Indeed $q_i<0$ requires $y_i\le-2$
or $x_i<0$. The first condition implies $p_{i-1}<0$, using
the short reset or a preceding regular tall move. The second
requires $i-1$ short with $y_{i-1}<0$, giving $p_{i-2}<0$
by the same argument. The last nonlaunch in this run has
positive input, and occurs strictly before $h$, hence by $k-2$.

In either case take the first positive input $p_u$ after
the identified negative input, and the last negative input
before it within that interval. Their distance $b'$ is at
least two by the rise bound, and at most $b-1$ by the two
ranges just proved. Their values are $-1,1$, with intervening
zeros. This gives the new pattern ending at $u-d$.
Throughout the intervening original output string we have
$F_u=F_k+(k-u)\mu$, since the rise bound gives $u\ge k-b+1$. If $u\le k-2$, positivity of $p_u$ gives
$y_u\ge0$ and thus $U_u\ge0$. If $u=k-1$ or $k$, then $u$ is at $h$ or among the first two tall sites after $h$, so $U_u\ge1$. In either case
\[
 F_{u-d}=F_u+U_u-J\ge F_k+2\mu-J,
\]
using $2\mu\le1$. This proves the shortening assertion.
\end{proof}

\begin{corollary}\label{longodd}
The run in Theorem~\ref{thm:ordinary} has odd length $m\ge7$.
More precisely,
\[
       p_{r-7}=\cdots=p_{r-1}=0,\qquad
       m(J-2\mu)>4\mu+4/5 .
\]
\end{corollary}
\begin{proof}
The input at $r-m-1$ is negative, all subsequent inputs before
$r$ are nonpositive, and $p_r=1$. Use the last negative before
$r$ in this interval. The resulting output pattern ends at $k=r-d$
with $2\le b\le m+1$ and
\[
 S>4\mu-1/5-J>6/25 .
\]
Iterate the lemma until the distance is two or the level
has fallen to at most $-4\mu$. If we reach distance two,
at most $b-2$ steps were used and the final level is at most
$-1-2\mu$. Therefore
\[
 (b-2)\Delta\ge S+1+2\mu>4\mu+4/5-\Delta.
\]
Otherwise at most $b-3$ steps were used and
\[
 (b-3)\Delta\ge S+4\mu>6\mu-1/5-\Delta.
\]
In the second case add $\Delta>1-2\mu$ to the lower bound
for $(b-2)\Delta$. Both cases give
$(b-1)\Delta>4\mu+4/5$.
Since $\Delta<9/25$ and $\mu>2/5$, we have $b\ge8$,
proving the assertions.
\end{proof}

\section{The remaining odd cutoffs}\label{remaining}

The maximum-excess question has an exact answer at every even cutoff,
by Theorem~\ref{even:th:main}, and a finite expression at every cutoff,
by Proposition~\ref{even:prop:det}. For the threshold, the isolated
limit $1/2$ comes from the even cutoffs. The odd cutoffs supply a
nonempty compact set $K$ as in Corollary~\ref{gap:cor:limits}.

The following statement would determine the linear term on each
odd progression and in particular identify $K$.
\begin{equation}\label{end:claim}
 n_1(d)=T_{d+1}+
 \begin{cases}
   2d/5 & 5\mid d,\\
   d/3  & 5\nmid d,\quad 3\mid d,\\
   d/10 & \gcd(d,15)=1
 \end{cases}
 +O(1)\qquad (d\text{ odd}).
\end{equation}
If \eqref{end:claim} holds, the common limit set in
\eqref{intro:link} is precisely $\{1/10,1/3,2/5,1/2\}$, since all
three odd classes are infinite. By Corollary~\ref{gap:cor:test},
a single eligible cycle violating \eqref{gap:eq:test}
would disprove \eqref{end:claim}, by permitting lifts to an
infinite progression of odd cutoffs.

\begin{corollary}\label{end:reduction}
Let $g=\gcd(d,P,15)$ and suppose $d$ or $P$ is odd. Every eligible
cycle violating $\mu\le b_g$ must satisfy all the conditions in
one row of the following table.
\begin{center}
\small
\begin{tabular}{@{}ccll@{}}
\toprule
$g$ & Mean & Depth and short height & Additional restrictions\\
\midrule
$5,15$ & $\mu>2/5$ & $a\ge4,\ Y_*\ge5$ &
$0<J-1\le(4/5)(1-2\mu)$, $m\ge7$\\
$3$ & $\mu>1/3$ & $a\ge4,\ Y_*\ge5$ &
$1<J\le4-5\mu/2$, $R_{\mathcal W}>0$\\
$1$ & $1/10<\mu<1/4$ & $a=3,\ 4\le Y_*\le7$ &
$1<J<19/5$, \eqref{ineq}\\
$1$ & $\mu>1/10$ & $a\ge4,\ Y_*\ge5$ &
$1<J<32/5$\\
\bottomrule
\end{tabular}
\end{center}
Here $m$ is the length of an odd run of consecutive nonlaunches
as in Corollary~\ref{longodd}, and $R_{\mathcal W}$ counts the
rounds in Subsection~\ref{sec:bridge}.
\end{corollary}
\begin{proof}
Theorems~\ref{thm:twofifths} and~\ref{thm:depththreebound}
exclude the first two rows through depth three.
Theorem~\ref{two:main} excludes $g=1$ through depth two.
The height restrictions follow from Lemma~\ref{two:depth3} and
Theorems~\ref{th:heightthree} and~\ref{finite}, the latter with
$Y=4$. For the first row apply Theorem~\ref{thm:diag} and
Corollary~\ref{longodd}. For the second apply
Theorems~\ref{thm:beta3} and~\ref{thm:bridge}. The strict bounds in
the last two rows follow from Proposition~\ref{gap:J} and
Theorems~\ref{global:J}, \ref{thm:coprime} and~\ref{main}.
\end{proof}

In the first row the same run satisfies
\[
 m>\frac{4\mu+4/5}{J-2\mu}
 \ge \frac{5(4\mu+4/5)}{9(1-2\mu)}.
\]
In the third row $\mu<1/4$ holds at every finite period. The inequalities do not exclude
the interior of this interval. The classification of the odd
limit points and the unrestricted inequality \eqref{gap:eq:test}
remain open.

\phantomsection

\end{document}